%% file: erasure.tex
\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=28mm,top=26mm,bottom=27mm]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{194560}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Predicting Liouville signs after erasing prime factors},
pdfauthor={Brice Pouly}]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}

\theoremstyle{definition}
\newtheorem{defn}[thm]{Definition}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\E}{\mathbb E}
\newcommand{\Pp}{\mathbb P}
\newcommand{\N}{\mathbb N}
\newcommand{\D}{\mathbb D}

\newcommand{\Q}{\mathbb Q}
\newcommand{\T}{\mathbb T}

\newcommand{\ind}{\mathbf 1}

\newcommand{\subsect}[1]{\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\arp}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\newcommand{\cP}{\mathcal P}
\newcommand{\cD}{\mathcal D}
\newcommand{\cM}{\mathcal M}
\newcommand{\cA}{\mathcal A}

\newcommand{\cS}{\mathcal S}
\newcommand{\bZ}{\widehat{\Z}}

\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\conj}{\mathcal C}

\newcommand{\cR}{\mathcal R}

\newcommand{\e}{\mathrm e}
\newcommand{\fl}[1]{\lfloor#1\rfloor}
\newcommand{\cE}{\mathcal E}

\newcommand{\cQ}{\mathcal Q}
\newcommand{\cT}{\mathcal T}

\newcommand{\slow}{\mathfrak S}
\newcommand{\ov}[1]{\overline{#1}}

\newcommand{\dd}{\,\mathrm d}

\begin{document}
\begin{center}
{\LARGE\bfseries Predicting Liouville signs\\[3pt]
after erasing prime factors\par}
\vspace{12pt}
{\large Brice Pouly\par}
\vspace{5pt}
{\small Research and writing with substantial assistance from OpenAI language models.\par}
\end{center}

\begin{abstract}
Four observers see the prime factors of $n,n+1,3n+1,3n+2$,
respectively, after a common erasure. They send separate messages
to predict the product of the four Liouville signs. Take $n$ uniform
in $[X,2X]$, write $L=\log X$, and erase the primes in $[2,L]$
and $(L^B,L^A]$ with multiplicity, where $A\ge B\ge2$ are fixed.
We propose that under Dirichlet GRH the optimal success probability
is $(1+(B/A)^4)/2+o(1)$ for any fixed message sizes of at least
two. One bit per site attains this bound unconditionally.
For erasure of all primes up to $L^A$, the advantage over chance
lies between $1/(2A^4)$ and $8/A^4$ in the limit, with the upper
bound conditional as above. We give a finite experiment describing
what the messages can reveal about prime factor counts modulo any
fixed integer on distinct affine forms. The construction uses a
common frequency. The converse assigns the weight of a divisibility
event to its individual primes and uses a quantitative refinement
of Vojdanovski's lifting argument. For the first experiment with
$A>B$, we also allow abstention at a fixed reward between $1/2$
and $1$. Under the same hypothesis on zeros we find the leading
loss due to a finite alphabet and a
positive correction determined by the size of the remaining
cofactor. With weights $1/n$ on $(U,X]$ and
$\log(X/U)/\log\log X\to\infty$, the correction disappears.
We then give the exact limiting value for every sufficiently
large fixed alphabet size common to the four observers.
\end{abstract}

\setcounter{tocdepth}{1}
\makeatletter
\renewcommand*{\l@section}[2]{\addvspace{.35em}\@dottedtocline{1}{0pt}{1.8em}{#1}{#2}}
\makeatother
\tableofcontents
\clearpage
\input{question}
\input{separation}
\input{angles}
\input{simulation}
\input{sizes}
\input{finite}
\input{short}
\input{loss}
\input{long}
\input{spectral}
\input{geometry}
\input{lifting}
\input{return}
\input{residual}
\input{local}
\input{moments}
\appendix
\input{boxes}
\input{pair}
\input{references}

\end{document}

%% file: question.tex
\section{What survives a second erasure?}\label{sec:question}

The Liouville function $\lambda(m)=(-1)^{\Omega(m)}$ records the
parity of the number of prime factors, counted with multiplicity.
Suppose four observers receive the factorizations of
\begin{equation}\label{eq:four}
                     n,\quad n+1,\quad 3n+1,\quad 3n+2,
\end{equation}
one each, with some primes erased. Each sends one bit. How well
can a fifth person predict the product of the four signs?

Take $n$ uniformly in $[X,2X]\cap\Z$ and put $L=\log X$.
If we erase all primes up to $L$, the success probability can
tend to one \cite[Section 1]{Pouly2026Product}. This is possible
even though the product has mean tending to zero. Now erase also
the primes in $(L^2,L^4]$. With probability tending to $1/16$
none of these new primes has been erased at any of the four sites.
We will get the answer right on this event and do as well as
chance on its complement. Our converse says that even large
fixed alphabets cannot improve on this.

\begin{thm}\label{thm:four}
Let $A\ge B\ge2$ be fixed. Erase with multiplicity the primes in
\[
                       [2,L]\ \cup\ (L^B,L^A].
\]
For \eqref{eq:four}, fixed finite alphabets of at least two
letters each, and under the generalized Riemann hypothesis for
Dirichlet $L$-functions, the optimal success probability is
\begin{equation}\label{eq:quartic}
                        \frac{1+(B/A)^4}{2}+o(1).
\end{equation}
The lower bound holds unconditionally with one bit at each site.
If all primes up to $L^A$ are erased instead, the unconditional
lower bound and the upper bound under the same hypothesis are
\begin{equation}\label{eq:whole}
 \frac12+\frac{1}{2A^4}+o(1)
  \ \le\ \Pp(\text{success})_{\mathrm{opt}}
  \ \le\ \frac12+\frac{8}{A^4}+o(1).
\end{equation}
These assertions also hold when $n$ has probability proportional
to $1/n$ on $(U,X]\cap\Z$, $1\le U<X$, $X/U\to\infty$.
\end{thm}

At $A=4$ the first experiment with $B=2$ thus has limiting
value $17/32$. The second has bounds $257/512$ and $17/32$.
The gap in \eqref{eq:whole} concerns the primes between $L$
and $L^2$. A further cancellation estimate at large heights,
stated in Definition~\ref{def:spectral} with $\theta=1$,
would give equality at the lower bound.

Why can one erased prime matter? For every site we construct a
point on the circle. On correcting it by the true sign, we want
the same point at all four sites. A single frequency can align
the phases at almost all small primes in reciprocal weight,
while leaving independent uniform errors when the second
erasure occurs. Since four is even, the common sign introduced
by rounding cancels. To go in the other direction, one needs
cancellation with an arbitrary separate test of each remaining
integer. There are only a bounded number of divisors from the
second range on average. Replacing their count by its mean
would lose the event on which the prediction works.

\subsection{The observations and a finite comparison}

Fix $k\ge1$ and integral forms
\[
 L_j(n)=a_jn+b_j,\qquad a_j>0,\qquad
               a_i b_j\ne a_j b_i\quad(i\ne j).
\]
Use either distribution in Theorem~\ref{thm:four}. Any finitely
many initial values at which some argument is nonpositive can be
omitted. Write
\[
       R=\log L,\quad G=\Z/q\Z,\qquad Z_j=\Omega(L_j(n))\bmod q,
                         \qquad q\ge2
\]
with $q$ fixed, possibly composite. The word \emph{color} refers
to an element of $G$. A prime is usually denoted by $p$.
For a set of primes $\cD_j$ put
\[
     S_j(m)=\prod_{p\in\cD_j}p^{v_p(m)},\qquad E_j(m)=m/S_j(m).
\]
We often abbreviate their values on $L_j(n)$ to $S_j,E_j$.
Site $j$ sends a letter in a fixed finite nonempty alphabet
$\cM_j$, determined by $E_j$ alone. The rules can depend on all
the public parameters, including the interval. The decoder sees
the letters and may also see $n$ modulo a fixed positive integer.
We call these the data of a protocol. No extra bits indicate
which primes have been erased. For maximizing expected gain
we can fix all random seeds in advance.

Take fixed $0<\alpha_j\le1$, $1\le\theta\le2$, $K>2$ and
sets $J_j\subset[\theta,K]$ with boundaries of measure zero.
For now one may take $\theta=2$. Use
\begin{equation}\label{eq:support}
 \cD_j=\{p:p\le L^{\alpha_j}\}\cup\{p:\log p/R\in J_j\},\quad
      \beta_j=\exp\left(-\int_{J_j}\frac{\dd v}v\right).
\end{equation}
Let $H_j$ be the indicator of divisibility of $L_j(n)$ by some
prime in the second set. We say that site $j$ is \emph{hit}
when $H_j=1$ and \emph{survives} otherwise. Endpoint changes of
zero limiting reciprocal weight have no effect on our results.

In the reference experiment $\cE_\beta$, draw $Z$ uniformly
in $G^k$ and $H_j$ independently of $Z$ and one another,
with $\Pp(H_j=0)=\beta_j$. Reveal
\begin{equation}\label{eq:reference}
 (H,Z+D_H),\qquad
   D_h=\{v\in G^k:v_i=v_j\text{ whenever }h_i=h_j=0\}.
\end{equation}
This gives all color differences between surviving sites. If
at most one survives, the coset is all of $G^k$.

We write GRH for Dirichlet GRH throughout and keep the
dependence explicit. See Alp\"oge's announcement and the
compact Lean formalization \cite{Alpoge}. The required
zero statement is also a special case of the recent preprint
\cite[Corollary 1.2]{OAIERH}. Our hypothesis for
the converses in \eqref{eq:support} is GRH together with
$\slow(\theta)$ of Definition~\ref{def:spectral}. At $\theta=2$
GRH alone suffices, as proved in Section~\ref{sec:spectral}.
For smaller $\theta$ the extra hypothesis concerns averages over
characters of a supremum over heights of normalized prime sums.
It is only used to study hits.

\begin{thm}\label{thm:sim}
For \eqref{eq:support}, under the stated hypothesis, the following
comparisons hold. Simulation may use independent randomness.
The error is in total variation for the joint law of the output
and $Z$.
\begin{enumerate}
\item The data of any protocol can be simulated from $\cE_\beta$
with error $o(1)$.
\item For each fixed positive integer $m$ there is a protocol
with $qm$ letters at each site from which one can simulate the
output of $\cE_\beta$ with error at most
$\binom{k}{2}/m+o(1)$.
\item For any homomorphism $C\colon G^k\to G'$ to a finite
abelian group and any fixed alphabets with at least $q$ letters
each, the optimal probability of correctly guessing $C(Z)$ is
\begin{equation}\label{eq:hom}
                  \E_H\frac1{|C(D_H)|}+o(1).
\end{equation}
One protocol with $q$ letters per site attains the lower
bounds for all $C$, with the corresponding decoders. These
lower bounds require no hypothesis on zeros.
\end{enumerate}
The constructions in parts 2 and 3 are common to both
distributions of $n$. Part 2 needs only GRH and part 3's
construction applies to every $J_j\subset[1,K]$ as above.
\end{thm}

For example, $C(z)=\sum_j z_j$ for $q=2$ and $k=4$ gives
\eqref{eq:quartic}. If all four survive, the sum is constant
on each coset in \eqref{eq:reference}. Otherwise it is uniform
there. For $C$ the identity and $r$ survivors, $|D_H|$ is
$q^{k-r+1}$ if $r>0$, and $q^k$ if $r=0$. This gives success
probability
\[
 q^{-k}\left(\frac1q\prod_j(1+(q-1)\beta_j)
            +(1-1/q)\prod_j(1-\beta_j)\right)+o(1).
\]

\subsection{Finite alphabets and the position of the integer}

For a gain $g(z,a)\in[0,1]$ with a fixed finite nonempty set
of actions, write $V(\beta)$ for the value of the reference
experiment. Given a coset, maximize the average gain over that
coset. With $M$ letters per site write $V_M(X)$ for the maximum
expected gain in the arithmetic problem. Theorem~\ref{thm:sim}
gives
\begin{equation}\label{eq:iterated}
 \lim_{M\to\infty}\liminf_{X\to\infty} V_M(X)
  =\lim_{M\to\infty}\limsup_{X\to\infty} V_M(X)=V(\beta).
\end{equation}
The limits in $X$ may be along any sequence of the allowed
windows. No rate is asserted for an alphabet growing with $X$.

For a fixed small alphabet, an observer might have to choose
between reporting a color and reporting how reliable it is.
We will also give a finite-dimensional optimization for the
actual limiting value for \emph{each} choice of finite alphabets
on the dyadic interval and on harmonic windows with
$\log(X/U)=o(R)$ (Theorem~\ref{thm:finite}). Its inputs are
the distributions of the size of the erased part with and
without a hit. The arithmetic constraint is that a letter must
be produced from the same cofactor under both distributions.

For guessing a word or a sum with unit coefficients, we will
in fact handle all window lengths and any fixed alphabet sizes.
Theorems~\ref{thm:word} and~\ref{thm:short} determine how
many letters are needed and what one loses with fewer letters.
For example, take the four forms in \eqref{eq:four} with
$B=2,A=4$ and one bit per site. The optimal success
probabilities for guessing the sum of the four factor counts
modulo two and modulo four are $17/32$ and $17/64$ in the
limit. For the second task it suffices to retain the parity
information and guess a lift.

Consider for instance predicting the product in \eqref{eq:four}
with a gain of $1$ if right and $0$ if wrong, and with the
option of taking $3/4$ by abstaining. Use $B=2$, $A=4$.
In the reference experiment one answers on survival of all
four sites and otherwise abstains. Its value is
$3/4+(1/4)(1/16)=49/64$. With $M$ letters per site on the
dyadic interval, our formula gives
\begin{equation}\label{eq:dyadexample}
       \lim_{X\to\infty}V_M(X)=
              \frac{49}{64}-\frac1{8M}+M^{-4/3+o(1)}
                     \qquad (M\to\infty).
\end{equation}
The positive correction comes from reserving one letter
for small cofactors. On harmonic windows with
$\log(X/U)/R\to\infty$, we obtain instead, for every sufficiently
large even $M$,
\begin{equation}\label{eq:longexample}
       \lim_{X\to\infty}V_M(X)=
              \frac{49}{64}-\frac1{8M}-\frac{3}{8M^2}-\frac{5}{8M^3}.
\end{equation}
In this case a small cofactor could simply come from an integer
low in the window. Theorems~\ref{thm:loss} and~\ref{thm:long}
give the general statements, including the correction when
$\log(X/U)/R$ has a positive finite limit. On the long windows
of \eqref{eq:longexample}, Theorem~\ref{thm:allM} handles all
sufficiently large fixed $M$. For odd $M$ we must add
$-45/(8M^4)+225/(2M^6)+O(M^{-7})$ to the right hand side
of \eqref{eq:longexample} as $M\to\infty$. Nine of the letters
are used in a different way from the rest. These results use
the same arithmetic hypothesis as the converse in
Theorem~\ref{thm:sim}.

\subsection{Arithmetic inputs and organization}

The use of randomized simulations to compare observations goes
back to Blackwell \cite{Blackwell}. We construct both simulations
directly and use the error in the joint law for a specified prior.

The forms in \eqref{eq:four} have occurred in other observation
problems. One can give the decoder the cofactor of $n$ and
a residue, and ask for the parity of the total number of
\emph{small} prime factors of the four forms
\cite[Section 1.1]{RoughParity}. One can also give the
cofactor of $n$ to one observer, the three small-prime parts
of the other forms to a second, and ask how many bits the
second must send to help the first predict $\lambda(n)$
\cite[Theorems 23.1 and 25.1]{Sampled}.
Here each observer receives a cofactor. The decoder sees only
the separate messages, possibly with a residue.

Other comparisons concern prescribed large prime factors
in consecutive integers and separate tests of their labels
\cite{Pouly}, or prediction of the first of four signs given
its three neighbours on a set selected by large prime factors
\cite{Quartic}. For a communication problem with two freely
chosen integer inputs $x,y$ and a single sign $\lambda(x+y)$
see Li \cite{LiSW}.

Vojdanovski's work on ordinary Chowla correlations
\cite{Vhex} treats the cancellation of products of signs.
The inverse theorem proposed in \cite{Pouly2026Elliott} under
GRH gives a necessary condition for a correlation of multiplicative
functions. The product criterion \cite{Pouly2026Product} allows
arbitrary separate tests of cofactors and explains why a common
translation of all colors is invisible. It gives the value for
homomorphisms when only primes up to $L$ are erased. If a
character is invariant under common translation, its product
on primes is identically one. The necessary condition in that
criterion therefore gives no estimate for the loss caused by
a second erasure for this character.

Our main arithmetic contribution is Lemma~\ref{lem:hit}.
A single site hit by a prime from the upper range can be
removed, with its separate test, in a correlation against
arbitrary arrays admitting fixed dilations. To prove this
we assign the weight of the hit to individual primes so that
the weight on the quotient is independent of the chosen prime.
At the resulting scales the prime labels used to lift local
frequencies can be as small as a power of $\log X$ just above
two. We refine the geometry of \cite{Vhex} by bounding, at each
step, the number of groups that can use the same short interval.
This reduces the loss per step to an inverse prime count times
a polynomial in the complexity parameters.

Sections~\ref{sec:separation} and~\ref{sec:angles} construct the
messages. Section~\ref{sec:sim} states the removal lemma and
deduces the comparisons. Sections~\ref{sec:sizes}--\ref{sec:long}
treat fixed alphabets. In particular Section~\ref{sec:finite}
uses an entropy bound to pass from separate arithmetic
observations to a mixture of local rules with independent
inputs. Readers interested in the arithmetic lemma can go
from its statement directly to Section~\ref{sec:spectral}.
Sections~\ref{sec:spectral}--\ref{sec:return} give the prime
estimates and the geometric refinement, and
Sections~\ref{sec:residual}--\ref{sec:moments} prove the lemma.
Appendices~\ref{app:boxes} and~\ref{app:pair} finish the proof
of Theorem~\ref{thm:allM}.

The analytic arguments here and in the cited preprints should
be read as proposed proofs. In particular, formalizations of
ordinary Chowla cancellation do not certify the estimates with
these observations.

%% file: separation.tex
\section{Two ways to separate prime factors}\label{sec:separation}

We give two estimates used throughout. The first concerns
only the erased parts, together with moderately oscillating
functions of position. Its proof is elementary. The second
adds the true colors by using the removal lemma on a new
band of primes. Only its statement in Section~\ref{sec:sim}
is needed here. Its proof uses the first estimate and is
independent of the results on angles and letters.

\subsection{Erased divisors and real position}

Write $\D=\{z\in\C:|z|\le1\}$. For $x\to\infty$, take any
sets of primes $\cD_j\subset[2,(\log x)^K]$ with $K>0$ fixed.
Use $S_j$ for the corresponding erased parts. The profinite
integer $v\in\bZ$ below has Haar probability, meaning uniform
residues at each modulus, consistently under reduction.
Define $S_j(L_j(v))$ by the same prime valuations as for
integers. A zero in a local component occurs on a null set.
Any fixed-period function $w$ extends to $\bZ$.

\begin{lem}\label{lem:haar}
Take the fixed forms of Section~\ref{sec:question},
$I\subset[cx,Cx]$ any interval with $0<c<C$ fixed, and
$|w|\le1$ of fixed period. For each $d$ let
$F_j(t,d)\in\D$ have total variation at most $x^{2/3}$
in $t\in I$. Uniformly in these choices,
\begin{align}
 &\frac1x\sum_{n\in I\cap\Z} w(n)
                 \prod_j F_j(n,S_j(L_j(n)))\notag\\
 &\hspace{13mm}=
       \frac1x\int_I\E_v\left[w(v)
                 \prod_j F_j(t,S_j(L_j(v)))\right]\dd t+o(1).
                                      \label{eq:haar}
\end{align}
For sufficiently large $W$ depending only on the forms and
period, at cost $O_k(1/W)$ we may take all valuations at
$p>W$ independent across sites as well as primes, with
$\Pp(V_{jp}\ge h)=p^{-h}$ for integers $h\ge0$, independently
of the smaller primes and $w$.
\end{lem}

\begin{proof}
For $d$ supported on the erased primes at one site use
\[
    \ind_{S(m)=d}=
         \sum_{\substack{\ell:\ S(\ell)=\ell\\d\ell\mid m}}
                                         \mu_{\rm Mob}(\ell)
\]
with the M\"obius function $\mu_{\rm Mob}$. On both sides
retain only $d\ell\le x^\eta$ at each site, where
$\eta=1/(16k)$. To bound the tails let $y=(\log x)^K$ and
\[
  Z_y(m)=\sum_{\substack{d\ell\mid m\\ p\mid d\ell\Rightarrow p\le y}}
               |\mu_{\rm Mob}(\ell)|(d\ell)^{1/\log y}.
\]
At one site the absolute sum is at most $Z_y$ and the discarded
part at most $x^{-\eta/\log y} Z_y$. For uniform integers on
a prefix and for Haar input, $\E Z_y^k\ll_k(\log y)^{O_k(1)}$.
Indeed expand with nonnegative coefficients and use that the
probability of divisibility by $d$ is at most $1/d$ on a
prefix, with equality for Haar input. In the latter model
a valuation $l\ge0$ gives a local sum at most
$(2l+1)p^{l/\log y}$. Its $k$-th moment is $1+O_k(1/p)$,
by treating $l=1$ with $p^{1/\log y}\le\e$ and summing the
higher terms with $k/\log y\le1/4$. Take the product.
Composing with the fixed forms costs a constant by injectivity
on integers, and by bounded density on a residue class for
Haar input. H\"older makes all discarded terms $o(1)$.

After fixing also the residue of $w$, each retained system of
congruences either is inconsistent or defines a single residue
class of the least common multiple of the reduced moduli.
Summation by parts gives discrepancy from the integral with
that density $O_k((1+x^{2/3})/x)$ per term. There are
$O((x^\eta\log x)^k)$ terms, up to a fixed factor. This
proves \eqref{eq:haar}.

For $p>W$ the slopes are units and the roots are distinct
modulo $p$. Each valuation has the displayed marginal and
at most one is positive. Relative to independent copies,
the total variation at this prime is $O_k(p^{-2})$ by
separating zero, one and several positive valuations. Sum
over $p>W$ and use independence between primes.
\end{proof}

A useful consequence of Mertens' theorem is
\begin{equation}\label{eq:exponents}
 \sum_{\log p/R\in J}\frac1p\ \longrightarrow\
                        \int_J\frac{\dd v}{v}
\end{equation}
for any bounded $J$ separated from zero in $(0,\infty)$
with boundary of measure zero. First use intervals and then
inner and outer approximation by finite unions. The same
holds with a fixed continuous weight in the exponent. Thus
the probability of no prime from such a $J$ at a given site
is asymptotic to $\exp(-\int_J\dd v/v)$ whenever the primes
lie in the range of Lemma~\ref{lem:haar}. One may also apply
that lemma just to the primes being tested.

\subsection{An auxiliary band of primes}

An array $A_X\colon\N\to\D$ is said to admit fixed dilations
if for each fixed $d\ge1$, for all sufficiently large $X$,
\begin{equation}\label{eq:dil}
    A_X(dm)=\omega_X(d)A_X(m)\quad(m\ge1),\qquad
                                  |\omega_X(d)|=1 .
\end{equation}
There need be no common threshold for all $d$.

\begin{lem}\label{lem:large}
Assume Dirichlet GRH. Take $0<\delta\le1$, $K_1>2$ and $s$
of modulus one, all fixed. Suppose $F=F_X\colon\N\to\D$ has
the following property. For every fixed $B>K_1$, eventually
\[
 F(pm)=s F(m)\quad(m\ge1)
 \quad\text{if}\quad p\le L^\delta
       \quad\text{or}\quad L^{K_1}<p\le L^B .
\]
For $I\subset[cX,CX]$ and $w$ as in Lemma~\ref{lem:haar},
$|t|\le X^D$ with fixed $D>0$, and other arrays $F_j$
admitting fixed dilations, we have
\[
 \frac1X\sum_{n\in I\cap\Z}w(n)n^{it}
   \left(F(L_1(n))-\ind_{s=1}\frac1X\sum_{m\le X}F(m)\right)
                      \prod_{j=2}^k F_j(L_j(n))=o(1).
\]
\end{lem}

\begin{proof}
First take $t=0$. For fixed $B$ treat just the two displayed
prime sets as erased at the first site, marking the second
one. Then $F$ is $s$ to the number of erased prime factors
times its value on the cofactor. On imposing a hit at this
site, Lemma~\ref{lem:hit} with $\theta=2$ applies,
with the corresponding hit restriction also in the subtracted
mean. It needs only GRH by Section~\ref{sec:spectral}.
The cost of removing both restrictions is at most
$O_{c,C}(K_1/B)+o(1)$ by Lemma~\ref{lem:haar} and
\eqref{eq:exponents}. For the mean on the prefix, first
discard the part below $\epsilon X$ at cost $O(\epsilon)$,
then let $\epsilon$ decrease to zero. The constant multiplying
$K_1/B$ is independent of $B$. Let $B$ tend to infinity after
the upper limit in $X$.

For the twist, choose an integer $b>D$ and $b+1$ distinct
nonnegative integers $h_a$ such that the forms $n+h_a$
have roots different from all the original roots.
By interpolation there are fixed reals $\gamma_a$ with
\[
     \sum_a\gamma_a=1,\qquad
     \sum_a\gamma_a h_a^j=0\quad(1\le j\le b).
\]
Expanding $\log(1+h_a/n)$ gives uniformly on the interval
\[
         n^{it}=\prod_a(n+h_a)^{i\gamma_a t}+O(X^{D-b-1}).
\]
The new factors satisfy \eqref{eq:dil} exactly. Apply the
case just proved with these additional forms.
\end{proof}

\subsection{Uniformity across a logarithmic window}\label{sub:windows}

Put $X_*=\exp(L/R)$. If $U<X_*$ then the harmonic mass below
$X_*$ is $O(1/R)$ after normalization, since the denominator
is at least $\log(X/X_*)+O(1)$. Use dyadic intervals and
their subintervals above this cutoff. For every base
$X_*/2\le x\le X$ we have
\[
             \log\log x=R+O(\log R),\qquad
             L^K\le(\log x)^{2K}
\]
for all large $X$ and every fixed $K>0$. Thus the preceding
bounds apply with the original erasures at each such base.
An error $o(x)$ uniform for subintervals becomes $o(1)$ in
the unnormalized harmonic sum on one dyadic interval by
partial summation. The number of intervals needed is
$O(1+\log(X/U))$. Dividing by
$\log(X/U)+O(1)$ proves convergence even for arbitrarily
slow divergence of $X/U$. We will use this argument only
for statements with the indicated uniformity.

%% file: angles.tex
\section{A common angle and independent errors}\label{sec:angles}

We construct the protocol in Theorem~\ref{thm:sim}. A frequency
which approximates all the small-prime phases need not have the
right behavior on the second set in \eqref{eq:support}. We select
it to have both properties. In this section take any $\theta\ge1$.

\subsection{Selecting the frequency}

Write $\T=\{z\in\C:|z|=1\}$, $\zeta=\exp(2\pi i/q)$ and
$\xi(m)=\zeta^{\Omega(m)}$. Recall $X_*=\exp(L/R)$ from
Section~\ref{sub:windows}. There is a real $\tau=\tau_X$ in
$[X_*^{1/4},X_*^{1/2}]$ such that
\begin{align}
 \sum_{p\le L}\frac{|1-\zeta p^{-i\tau}|}p &=o(1),
                                               \label{eq:smallres}\\
 \sum_{\log p/R\in J_j}
             \frac{p^{-ih\tau}}p\,b(\log p/R)&=o(1)
                                               \label{eq:upperres}
\end{align}
for each fixed integer $h\ne0$, each site and each fixed
continuous $b$ on $[1,K]$.

Use the simultaneous resonance argument of
\cite[Section 7]{Pouly2026Product}, related to the resonance
method of \cite{Sound}. Put $L_*=\log X_*$,
$H=\lceil(\log L_*)^2\rceil$ and $z=L_*/H^2$. Select $t$ on
the required interval with density proportional to
\[
           \left|\prod_{p\le z}
                 \sum_{a=0}^{H-1}\ov\zeta^{\,a}p^{iat}\right|^2.
\]
The product before squaring has $D=H^{\pi(z)}=X_*^{o(1)}$
terms indexed by distinct integers of size at most
$\exp(O(Hz))=X_*^{o(1)}$. For distinct such integers $a,b$ the
unweighted mean of $(a/b)^{it}$ has modulus
$O(X_*^{-1/2+o(1)})$ by integration. The diagonal sum in the
normalization is $D$, and on inserting $p^{it}$ with $p\le z$
it is $(1-1/H)\zeta D$. Hence
\[
 \E_t\sum_{p\le z}\frac{|1-\zeta p^{-it}|}p
          \ll\frac{1+\log R}{\sqrt H}=o(1)
\]
by taking second moments for the separate primes. Since
$\log z\sim R$, the reciprocal mass up to $L$ still missing
is $o(1)$.

Above $z$ we use a different diagonal. For arbitrary
$|b_p|\le1$, $h\ne0$ fixed, one has
\[
  \E_t\left|\sum_{z<p\le L^K}
                   b_p\frac{p^{-iht}}p\right|^2
       \le \sum_{p>z}\frac1{p^2}+X_*^{-1/2+o(1)}.
\]
Indeed, $a p^{|h|}=b\ell^{|h|}$ with $a,b$ supported below
$z$ and primes $p,\ell>z$ forces $p=\ell$ and $a=b$.
The integers in the off-diagonal terms still have size
$X_*^{o(1)}$. Apply this with the site restrictions and a
countable dense family of continuous weights in the unit ball.
For every finite initial list of the requirements the sum of
the expected absolute errors tends to zero. Let the list
grow sufficiently slowly and choose a point no worse than the
mean for this sum. Bounded reciprocal mass extends the result
to all continuous weights. This proves
\eqref{eq:smallres}--\eqref{eq:upperres} with no hypothesis on
zeros and independently of $U$.

\subsection{What the angle measures}

Site $j$ can calculate $W_j$ below. The second quantity is the
error contributed by the erased primes.
\[
 W_j=a_j^{-i\tau}\ov{\xi(E_j)}E_j^{i\tau},
                       \qquad D_j^*=\xi(S_j)S_j^{-i\tau}.
\]
For $n\ge X_*/2$,
\begin{equation}\label{eq:rotation}
               \zeta^{Z_j}W_j=n^{i\tau}D_j^*+O(\tau/n).
\end{equation}
This identity before rounding is why a common frequency helps
even though the sites see separate integers.

\begin{prop}\label{prop:angles}
For either law of $n$, the limiting joint law of
$n^{i\tau}$, the pairs $(H_j,D_j^*)$, and $n$ modulo any
fixed positive integer is as follows. The first variable is
uniform on $\T$, the residue is uniform, and the pairs are
independent across sites, all these blocks being independent.
At site $j$ take $(0,1)$ with probability $\beta_j$ and
otherwise take the mark one and a uniform point on $\T$.
These statements hold unconditionally. Under GRH we can
adjoin $Z$, uniform on $G^k$ and independent of this law.

In both statements one can retain the sizes
$t_j=\log S_j/R$. Their limiting joint law with the marks is
the one given by the independent prime valuations of
Lemma~\ref{lem:haar}. Given the marks, the sizes are independent
of the angles, of the residue and, when included, of $Z$.
\end{prop}

\begin{proof}
Work first on any dyadic interval of Section~\ref{sub:windows}.
Use integral moments $h_0$ for the first circle and $h_j$
for the error circles, exponential tests $\exp(iu_jt_j)$
with fixed real $u_j$, and any fixed-period weight. Require
$H_j=0$ at a subset of the sites. The other conditions on marks
will follow by inclusion-exclusion. We may restrict the sum to
any subinterval using normalization by the dyadic base $x$.

Lemma~\ref{lem:haar} separates the integral of $v^{ih_0\tau}$
with normalization by $x$. The variation is $O_{h_0}(1+\tau)$
and the integral is $o(1)$ if $h_0\ne0$. Consider the profinite
part. The small primes contribute a negligible error to
$D_j^*$ in mean, since $\E_v v_p(L_j(v))\le a_j/(p-1)$ and
\eqref{eq:smallres} holds. Primes below a cutoff tending to
infinity sufficiently slowly with logarithm $o(R)$ also
contribute $o(1)$ in mean to $t_j$ by
$\sum_{p\le y}(\log p)/(p-1)\ll\log(2y)$. Above this cutoff
use the independent valuations in Lemma~\ref{lem:haar}.
In particular the fixed residue separates.

At a site with an imposed absence the local factors for the
upper set are $1-1/p$. Otherwise, for $h_j\ne0$, the logarithm
of their product is
\[
  \sum_{\log p/R\in J_j}
      \frac{\zeta^{h_j}p^{-ih_j\tau}
                          e^{iu_j\log p/R}-1}p+o(1)
                        =\log\beta_j+o(1).
\]
We used \eqref{eq:upperres}, \eqref{eq:exponents} and the
summability of the reciprocal squares on this range. This is
exactly the answer obtained by imposing absence. For $h_j=0$
we just keep the size test. The lower set gives its usual
size transform in all cases. These transforms converge by
\eqref{eq:exponents} and truncation near zero, as calculated
in Section~\ref{sec:sizes}. Thus whenever a nonzero moment of
an error circle is taken, only survival contributes to that
moment, also jointly with the sizes.

To add the colors under GRH, take a nontrivial character
$\zeta^{v\cdot Z}$ of $G^k$ and choose a site $j$ with
$v_j\ne0$. At this site drop the small-prime contribution
to the error circle at cost $o(1)$ as above. Also drop
the primes up to $L^\delta$ in its size test, for
$0<\delta<\alpha_j$. The cost is $O_{u_j}(\delta)+o(1)$
by the same valuation bound and the prime number theorem.
If the two erased sets meet at $p=L$, assign this prime
only to the upper set. The cost of any change there is $o(1)$.

At this site the remaining factor is $\xi^{v_j}$ times
a test of the prime valuations between $L^\delta$ and $L^K$.
Apply Lemma~\ref{lem:large} at base $x$, with phase
$s=\zeta^{v_j}\ne1$, using $n^{ih_0\tau}$ as the twist.
We may take $\delta/2$ for its lower exponent and
$2K+1$ for $K_1$ since $\log\log x\sim R$ uniformly.
The other factors admit fixed dilations, including the
absence indicators and size tests. Thus the moment vanishes
on letting $\delta$ decrease to zero.
Fourier uniqueness and the continuity theorem for characteristic
functions give the claimed convergence. The subinterval
estimates are uniform in the base for the harmonic calculation,
so Section~\ref{sub:windows} completes the proof.
\end{proof}

\subsection{Rounding the corrected angles}

Write $W_j=\exp(2\pi i v_j)$, $0\le v_j<1$. With $m\ge1$
subintervals in each sector, send
\begin{equation}\label{eq:tag}
          M_j=\lfloor qv_j\rfloor\in G,\qquad
          T_j=\lfloor m\{qv_j\}\rfloor\in\{0,\ldots,m-1\}.
\end{equation}
Here $\{x\}=x-\lfloor x\rfloor$. Rotation by $\zeta^{Z_j}$
adds $Z_j$ to the sector and leaves the second coordinate
unchanged. By Proposition~\ref{prop:angles} and
\eqref{eq:rotation}, the joint law of $H$ and the
\emph{corrected} letters $(Z_j+M_j,T_j)$ is, up to $o(1)$ in
total variation, the following.
\begin{itemize}
\item Draw the marks as in $\cE_\beta$ and a common pair $(K_0,T)$
uniform on $G\times\{0,\ldots,m-1\}$, independently.
\item Each surviving site has this pair. Give each hit site a
fresh independent uniform pair.
\end{itemize}
Indeed each corrected angle is marginally uniform conditional
on the marks. The finitely many endpoints have zero limiting
mass. The same reasoning allows the unrounded positions
$\{qv_j\}$ and fixed partitions of sizes into intervals with
null boundaries. Under GRH the true colors can be included as
independent uniforms. The law of the corrected letters alone
requires no such assumption.

For a homomorphism $C$, output $-C(M_1,\ldots,M_k)$. The
corrected sectors are uniform on $D_H$ given $H$, so the
probability of success gives the lower bound in
\eqref{eq:hom}, already at $m=1$.

For part 2 of Theorem~\ref{thm:sim}, use GRH. If a subdivision
index occurs more than once, take its set of occurrences to
be the surviving sites and read their differences from
$-M_j$. If there are several repeated indices make an arbitrary
choice. If none repeats, report the full group as coset and
draw a new mark vector according to the reference law conditional
on at most one survivor, with an arbitrary fallback if this
condition has probability zero.

To check this rule, in the reference experiment itself redraw
the marks independently given at most one survivor whenever
that event occurs. This preserves the joint law with $Z$ since
the coset is the full group throughout that event. Couple the
redraw with the rule just given. The outputs agree unless
some pair involving a hit site has equal subdivision indices.
Each pair costs at most $1/m$ by the limiting law. This proves
the asserted simulation error. In particular we need not
identify the true marks when at most one site survives.

%% file: simulation.tex
\section{A prime that removes a site}\label{sec:sim}

The upper bound in Theorem~\ref{thm:sim} will follow from one
replacement in an affine correlation. With phase one the
replacement also describes what happens to the letters of
the remaining sites. This second assertion will be important
for the finite alphabet problem.

\subsection{The arithmetic lemma}

Let $L_0$ be an additional form with root different from the
others. For some fixed $K>2$, $0<\alpha\le1$, let $\cD$ be
any set of primes containing those up to $L^\alpha$ and
contained in $[2,L^K]$. Write $S,E$ for its erased part and
cofactor. Require $\cD$ to contain every prime with exponent
$\log p/R$ in a fixed $J\subset[\theta,K]$ of boundary measure
zero. On integers define
\begin{align*}
 H(m)&=\ind_{\exists\,p\mid m:\ \log p/R\in J},\\
 F(m)&=s^{\Omega(S(m))} B(E(m)),\qquad
 \mu_X=\frac1X\sum_{m\le X}H(m)B(E(m)),
\end{align*}
where $s\in\T$ is fixed and $B\colon\N\to\D$ may vary with $X$.
Call the primes tested by $H$ the marked primes.

\begin{lem}[Removal at a hit]\label{lem:hit}
Assume GRH and $\slow(\theta)$. At each other site take an
array $F_j\colon\N\to\D$ admitting fixed dilations
as in \eqref{eq:dil}. For fixed $C_0>0$, any interval $I\subset[1,C_0X]$ and
$|w|\le1$ of fixed period, one has
\begin{equation}\label{eq:replacement}
 \frac1X\sum_{n\in I\cap\Z} w(n)
        \left((HF)(L_0(n))-\ind_{s=1}\mu_X\right)
                 \prod_j F_j(L_j(n))=o(1).
\end{equation}
The product can be empty. The assertion holds along arbitrary
sequences of such arrays and intervals.
\end{lem}

The lemma is proved in Sections~\ref{sec:spectral}--\ref{sec:moments}.
Its use does not require the other arrays to be multiplicative.
For example $s^{\Omega(m)}$ times the indicator of any given
letter at the distinguished site is an allowed $F$, by putting
the phase on $E(m)$ into $B$. Other letters are invariant under
fixed dilations eventually.

On a harmonic window use the lemma at bases $x$ from
Section~\ref{sub:windows}, with the original $\cD$.
Here and later a fixed set of exponents in base $L$ can
be replaced, \emph{for testing a mark}, by a finite inner
approximation in base $\log x$. Indeed, take a finite union
of closed intervals in the interior of $J$ above $\theta$,
leaving arbitrarily small $\dd v/v$ mass. Such intervals are
available since the boundary has measure zero. For all the
bases in question the intervals after multiplication by
$\log\log x/R$ still lie in $J$. The omitted reciprocal mass
is arbitrarily small in the limit by \eqref{eq:exponents}.
Multiples of omitted primes cost at most a constant times
this mass by injectivity and counting on a prefix. We may
increase $K$ and decrease $\alpha$ by fixed amounts to put
the original erased set in the allowed size range.
We keep the cofactor unchanged throughout. Uniformity follows
by applying the lemma to any sequence of bases on which the
asserted estimate might fail. For $s=1$ the mean for a general
$B$ is local to the base. We will use a base-independent
replacement on long windows only for $B=1$, when the mean
tends uniformly to $1-\beta_j$ by Lemma~\ref{lem:haar}.

\subsection{The characters that can remain}

Take any character $\zeta^{v\cdot Z}$, $v\in G^k$. Require
a specified mark pattern $h$, a specified tuple of letters
and a specified residue. If $v_j\ne0$ for some $h_j=1$,
Lemma~\ref{lem:hit} gives $o(1)$ for the expectation of the
character times these indicators. Conditions on the marks at
other sites respect fixed dilations. This works also on the
harmonic window by the preceding paragraph and partial summation.

Suppose $\sum_j v_j\ne0$. Expand the conditions $H_j=0$ by
complement. In any term with required hits either the term
is negligible as just seen or all hit sites have zero index.
Remove the latter sites successively using Lemma~\ref{lem:hit}.
Their means have modulus at most one. The sum of the remaining
indices is still nonzero. For the remaining product, use
\cite[Theorem 1.1]{Pouly2026Product} on each dyadic base,
including the single dyadic interval in the ordinary case.
The separate tests are functions of the cofactors obtained
by removing only primes up to $L^{\alpha_j}$. The remaining
erasure can be carried out on this input alone. The product
on the primes of the multiplicative factors is the fixed
constant $\zeta^{\sum v_j}\ne1$. It is nonpretentious in the
sense of that theorem. Indeed its distance squared to any
fixed character times a fixed imaginary power diverges by
the prime number theorem in fixed progressions and partial
summation. For the principal character at height zero the
coefficient of divergence is $1-\Re(\zeta^{\sum v_j})$.
This proves the required cancellation. On a harmonic window,
the removed local means are constants on each dyadic base
during partial summation, and all the errors have the
uniformity of Section~\ref{sub:windows}.

The remaining indices thus satisfy
\[
             v_j=0\quad(h_j=1),\qquad \sum_j v_j=0.
\]
These are exactly the characters trivial on $D_h$. By finite
Fourier inversion the law of the data, $H$ and $Z$ changes by
$o(1)$ in total variation on adding an independent uniform
member of $D_H$ to $Z$. There are only boundedly many entries.
Also $(H,Z)$ already has the reference marginal up to $o(1)$
by Proposition~\ref{prop:angles}. In the translation-averaged
law take the conditional distribution of the data given $H$
and $Z+D_H$, assigning arbitrary values on null events.
Applying this kernel in the reference experiment produces the
required simulation, since the conditional distribution within
the coset is uniform and independent of those data. This proves
part 1, even if the marks are given to the decoder.

In the reference experiment $C(Z)$ given the output is uniform
on a coset of $C(D_H)$. Part 3 follows on combining the
resulting upper bound with Section~\ref{sec:angles}. This
completes Theorem~\ref{thm:sim}.

We record a further consequence on an ordinary dyadic interval.
Fix any residue supplied to the decoder. On any pattern of
positive limiting probability, in every subsequential limit,
\begin{enumerate}
\item the colors at the hit sites are uniform, the letters
there have their respective single-site laws conditional on a
hit, and all these variables are independent of one another and
of the remaining colors and letters,
\item the latter variables have their joint law projected from
the event of survival of all sites.
\end{enumerate}
Indeed each hit site can be removed individually, the local
mean being identified with its marginal by the empty product
case. A site carrying only the indicator of survival can be
removed by complement with factor $\beta_j+o(1)$. This proves
the projection assertion by adding back those indicators.
The same proof applies with any further finite tests of the
remaining cofactors. We do not assert independence among the
remaining letters.

\subsection{Erasing an initial interval}

For the erasure of every prime up to $L^{A_j}$, $A_j>0$ fixed,
put $\beta_j^-=\min(1,1/A_j)$ and
$\beta_j^+=\min(1,2/A_j)$. Section~\ref{sec:angles} applies
with $\alpha_j=\min(1,A_j)$ and the second set $(1,A_j]$
if $A_j>1$, empty otherwise. This gives the lower bound
in \eqref{eq:hom} for $\beta^-$ unconditionally. For the upper
bound, reveal also the factors in $(L,\min(L^2,L^{A_j})]$
at each site. The enhanced input is equivalent to keeping
these factors, since they can be separated by factorization.
Apply Theorem~\ref{thm:sim} with $\beta^+$ under GRH. These
bounds prove \eqref{eq:whole} and finish Theorem~\ref{thm:four}.
For general gains the two iterated limits of \eqref{eq:iterated}
lie between $V(\beta^-)$ and $V(\beta^+)$ under GRH.
With $\slow(1)$ as well, Theorem~\ref{thm:sim} applies directly
with $\beta^-$, giving equality there.

%% file: sizes.tex
\section{How much does the cofactor size reveal?}\label{sec:sizes}

A hit tends to leave a smaller cofactor. We need two pieces
of information about this effect. The first is the limiting
distribution of the logarithm of the erased part. The second
is a local comparison of counts for \emph{each possible
cofactor}, since the sender can use any rule whatsoever on
the integers left after erasure.

\subsection{Two size distributions}

Keep \eqref{eq:support}. Suppress a site index and put
\[
 \sigma(\dd v)=\ind_J(v)\frac{\dd v}v,\qquad
 \beta=\exp(-\sigma(\R)),\quad \pi_0=\beta,\quad\pi_1=1-\beta.
\]
The Dickman function $\rho$ is zero on $(-\infty,0)$, one on
$[0,1]$, continuous on $[0,\infty)$ and satisfies
$t\rho'(t)=-\rho(t-1)$ for $t>1$. For its role in smooth
number counts see \cite[Section 1]{Gor}. Put
\begin{equation}\label{eq:densities}
  f_0(t)=\frac{\e^{-\gamma}}{\alpha}\rho(t/\alpha),
  \qquad
  f_1=\frac{\beta}{1-\beta}\sum_{h\ge1}
                      \frac{f_0*\sigma^{*h}}{h!},
\end{equation}
where $\gamma$ is Euler's constant. If $\beta=1$, put $f_1=f_0$
for convenience. Write $\mu_l(\dd t)=f_l(t)\dd t$.
When the site is specified we use $f_{j,l},\mu_{j,l},\pi_{j,l}$.
We prove the following form of the size law, including the
fixed-shift version that will be used for the entropy argument.

\begin{lem}\label{lem:size}
In the limit, the pairs $(H_j,t_j)$ with $t_j=\log S_j/R$
are independent with mark probabilities $\pi_{j,l}$ and
conditional size laws $\mu_{j,l}$, also given any fixed residue
class. This holds for both distributions of $n$ and includes
any fixed list of distinct shifts using the same erasure.
Under GRH one may adjoin independent uniform colors to these
pairs. The conclusions also hold for uniform $n$ on
$[cx,Cx]$ with fixed $0<c<C$ and bases $x$ as in
Section~\ref{sub:windows}.
\end{lem}

\begin{proof}
The proof of Proposition~\ref{prop:angles} reduces this to the
independent valuations. The calculation with colors on the
last intervals also follows by covering with finitely many
dyadic intervals and using Lemma~\ref{lem:large}.
At the lower primes, the Laplace transform at $s\ge0$ tends to
\[
              \exp\int_0^\alpha(e^{-sv}-1)\frac{\dd v}v .
\]
Indeed expand the logarithm of the geometric factors. The terms
of degree at least two tend to zero by dominated convergence.
The terms of degree one give the integral by
\eqref{eq:exponents}, the part below exponent $\epsilon$ costing
$O_s(\epsilon)$ by the prime number theorem. For the upper
primes the same calculation gives the transform of a compound
Poisson sum with intensity $\sigma$, independent of the lower
contribution. Its atom of mass $\beta$ at zero corresponds to
survival.

To identify the first transform, use
\begin{equation}\label{eq:dickman}
                  t\rho(t)=\int_{t-1}^t\rho(w)\dd w
                                  \qquad(t>0),
\end{equation}
which follows by differentiation and the initial values.
This also gives strict positivity on the positive axis,
by ruling out a first zero. By monotonicity,
$\rho(t)\le \rho(t-1)/t$ for $t>1$, so the transform
$F(s)=\int_0^\infty e^{-st}\rho(t)\dd t$ is finite at
zero. Identity \eqref{eq:dickman} gives
$(\log F)'(s)=-(1-e^{-s})/s$. Use $F(s)\sim1/s$ as
$s\to\infty$ and
$\int_0^s(1-e^{-v})\dd v/v=\log s+\gamma+o(1)$
to obtain $F(0)=\e^\gamma$. Rescale by $\alpha$ and add
the independent upper contribution. Conditioning the latter
on being nonzero gives \eqref{eq:densities}.
\end{proof}

\subsection{A common origin in a harmonic window}

On $x<n\le2x$ write
\[
   w=\frac{\log(X/x)}R,\qquad
   t=\frac{\log(x/E)}R,\qquad y=\frac{\log(X/E)}R=w+t .
\]
Here $t$ differs from $\log S/R$ by $O(1/R)$, uniformly on
the interval. We may use either variable in weak limits.
The site knows $y$. It need not know $w$.

For a harmonic window put $\Lambda=\log(X/U)\to\infty$
and suppose $\Lambda/R\to C$ with $0\le C<\infty$.
Its law is within $o(1)$ in total variation of a mixture of
uniform laws on $(x,2x]$, with $\log x$ uniform on
$[\log U,\log X]$. Indeed
$\int_{n/2}^n\dd x/x^2=1/n$ and the two ends cost $O(1)$
before normalization, as does replacing the dyadic count
by $x$. Thus $w$ converges to the uniform law on $[0,C]$,
interpreted as an atom at zero when $C=0$. In the ordinary
dyadic problem take $x=X$, $w=0$. Under any fixed residue
condition the same description of $w$ holds since the
residue probabilities converge uniformly.

\begin{lem}\label{lem:kernel}
For either of these settings and any sequence of protocols,
one can extract a subsequence and measurable functions
$a_m\colon\R\to[0,1]$, $\sum_{m\in\cM_j}a_m=1$ at each site,
with the following property. Along every sequence of dyadic
bases of the mixture with $w\to w_0$, at the given site and
in every class of a fixed residue one has weak convergence
\begin{equation}\label{eq:kernel}
  \Pp(H=l,\ t\in\dd t,\ \text{letter}=m)
          \ \longrightarrow\ \pi_l a_m(w_0+t) f_l(t)\dd t .
\end{equation}
The same $a_m$ works for the two marks, all the classes and
all $w_0$ in the limiting range.
\end{lem}

\begin{proof}
Write the form as $an+b$ and fix a class $n\equiv r\bmod d$.
Call an integer $e$ allowed if it is free of erased primes.
It is then coprime to $ad$ for all large $X$. For fixed
allowed $e$ put $t=\log(x/e)/R$, restricted for now to
a compact subinterval of $(0,\infty)$. We claim, uniformly,
\begin{align}
 &\#\{x<n\le2x:n\equiv r\bmod d,\ E=e,\ H=l\}\notag\\
 &\hspace{15mm}=\frac{x}{de}
   \left(\frac{\pi_l}{c_\alpha}f_l(t)+o(1)\right),
         \qquad c_\alpha=\frac{\beta\e^{-\gamma}}\alpha.
                                              \label{eq:fixed}
\end{align}

Write $an+b=eD$. Then $D$ is in one residue class modulo
$ad$ in an interval with endpoints $ax/e,2ax/e$ up to $O(1)$.
Under survival all primes of exponent above $\alpha$ are
forbidden in $D$. Without the survival condition the forbidden
exponents are $(\alpha,\infty)\setminus J$. In either case,
with $B$ the forbidden set, inclusion-exclusion gives a count
of $(x/(de))(F_B(t)+o(1))$ with
\begin{equation}\label{eq:forbid}
     F_B(t)=\sum_{h\ge0}\frac{(-1)^h}{h!}
        \int_{\substack{v_i\in B\\\sum_i v_i\le t}}
                               \prod_{i=1}^h\frac{\dd v_i}{v_i}.
\end{equation}
The empty term is one. Only boundedly many primes can occur
in any product used, since they exceed $L^\alpha$ and
$x/e=L^t$. They are prime to the modulus. With $Y\asymp x/e$,
the number of nonempty squarefree products up to $Y$ is
$O(Y/R)$, by extracting one prime, bounding its count by the
prime number theorem and summing reciprocals over the remaining
products using \eqref{eq:exponents}. This proves the rounding
estimate, including products whose bound is changed by a fixed
factor in the reciprocal sum. Repeated primes have reciprocal
weight $o(1)$. Equation \eqref{eq:exponents} proves convergence
to the integrals since the boundaries are null. For $h\ge1$
it is uniform in $t$ by monotonicity and continuity of the
limiting distribution functions.

For $B=(\alpha,\infty)$ the sum is $\rho(t/\alpha)$.
One can differentiate each integral in the sum with respect
to $t$, multiply by $t=\sum_i v_i$ on the boundary and use
symmetry. This gives $tF'(t)=-F(t-\alpha)$ above $\alpha$
for the resulting function $F$, with initial value one up
to $\alpha$. For the second choice of $B$, expand
$\ind_B=\ind_{(\alpha,\infty)}-\ind_J$ almost everywhere.
Subtracting the survival count leaves the convolutions of
$\rho(t/\alpha)$ with the positive powers of $\sigma$ divided
by the factorials. This proves \eqref{eq:fixed}.

For the allowed cofactors we claim that
\begin{equation}\label{eq:allowed}
 \sum_{e\text{ allowed}}\frac1e\,\delta_{\log(X/e)/R}
                      \ \longrightarrow\ c_\alpha\dd y
                       \qquad\text{vaguely}.
\end{equation}
For a compact interval in $y$, the corresponding endpoints in
$e$ are $X^{1+o(1)}$. Use inclusion-exclusion up to divisors
$\ell\le X^{1/3}$ supported on erased primes, with error per
divisor $O(X^{-1+o(1)})$ in replacing the sum of reciprocals
of multiples by the integral with density $1/\ell$.
The omitted terms cost $o(1)$ since each such sum or integral
is $O((1+R)/\ell)$ and
\[
       \sum_{\substack{\ell>X^{1/3}\\p\mid\ell\Rightarrow p\le L^K}}
           \frac1\ell
             \ll R\exp(-L/(3KR)).
\]
For this last bound, insert $(\ell/X^{1/3})^{1/(KR)}$ and
use the Euler product, noting that
$\sum_{p\le L^K}(p^{1/(KR)}-1)/p=O(1)$.
The main term is the interval length times
$R\prod_{p\in\cD}(1-1/p)$, which gives \eqref{eq:allowed} by
Mertens' theorem.

Split this measure by letter. After extraction on growing
compacts the pieces converge vaguely to
$c_\alpha a_m(y)\dd y$, by domination and additivity.
For any sequence $w\to w_0$ use \eqref{eq:fixed} with
$t=y-w$ and divide by the count in the given residue class.
The functions $f_l$ are continuous on the positive axis,
so this gives \eqref{eq:kernel} on compact subintervals
there. Lemma~\ref{lem:size} removes the truncation. This
proves the lemma.
\end{proof}

For a bounded continuous size test the right side of
\eqref{eq:kernel} after testing is continuous in $w_0$ by
continuity of translations in $L^1$. This fact lets us
separate a hit letter from the other data in the mixture
without assuming convergence of the \emph{joint} law of
several surviving letters at each origin. Precisely, set
\[
             a_{jm}^l(w)=\int a_{jm}(w+t)f_{j,l}(t)\dd t ,
\]
restoring site indices. In any weak limit including the
origin $w$ and a fixed residue class, the two projection
assertions at the end of Section~\ref{sec:sim} hold conditionally
on $w$ almost everywhere. The hit letter probabilities there
are $a_{jm}^1(w)$. Under common survival the one-site law
given $w,t$ is $a_{jm}(w+t)$. Indeed the replacement estimates
hold uniformly over the bases. For a removed site the factor
in the average converges uniformly to the indicated continuous
function by the sequential assertion of Lemma~\ref{lem:kernel}.
Integrate the identities against arbitrary continuous tests of
$w$ and disintegrate. To identify the one-site law on common
survival remove the other survival indicators, retaining a
continuous test of $y$ at the site being considered. It is an
allowed cofactor test. The same reasoning with
Lemma~\ref{lem:size} gives the independent size laws under
common survival, independent of $w$.

%% file: finite.tex
\section{A finite optimization for each alphabet}\label{sec:finite}

On a dyadic interval the size $t_j$ is observable to within
$o(1)$. Even so, a sender sees neither the mark nor the common
angle used in Section~\ref{sec:angles}. We describe the exact
limiting value by an experiment with a finite number of real
parameters. Its derivation has two parts. We first obtain a
mixture of local rules by conditioning on a small sample of
letters. Then we reduce the possible rules to interval partitions.

\subsection{The optimization}

Put $m_j=|\cM_j|$. A plan $F$ specifies, for each site $j$
and $z\in G$, a function
\[
           F_{j,z}\colon[0,\infty)\longrightarrow\cM_j
\]
constant on each interval of a partition into at most $m_j$
intervals. Choose a distribution on at most
\begin{equation}\label{eq:plans}
                  1+q^k\prod_j m_j+\sum_j m_j
\end{equation}
plans. Draw colors, marks and sizes as in Lemma~\ref{lem:size},
including the independent uniform colors. Draw a plan $F$ from
the chosen distribution and a uniform $K_0\in G$, independently
of the preceding variables and one another.
\begin{itemize}
\item Give each surviving site the letter $F_{j,Z_j-K_0}(t_j)$.
\item For each hit site take a fresh independent plan $F'$ from
the same distribution and an independent uniform $z'\in G$.
Give it the letter $F'_{j,z'}(t_j)$, with separate draws for
each such site.
\end{itemize}
Only the letters go to the decoder. In particular the law of
the plans is chosen once, before the pattern of hits is known.

\begin{thm}\label{thm:finite}
Assume GRH and $\slow(\theta)$ for \eqref{eq:support}.
On the ordinary dyadic interval, for any fixed alphabets and
any gain as in \eqref{eq:iterated}, the optimal expected gain
has a limit. It is the maximum expected gain in the experiment
above, over the distribution on plans and the decoder.
The same holds on harmonic windows with
$\log(X/U)\to\infty$ and $\log(X/U)=o(R)$.
\end{thm}

This is a maximum on a compact set. One can allow repeated
endpoints and include $+\infty$ in the space of cut points.
The probabilities are continuous at every such choice since
the size laws are atomless. We do not claim that the bound
\eqref{eq:plans} on the number of plans is optimal.

\subsection{Revealing a small sample}

The positions to be sampled will form a linear hypergraph,
meaning that any two different edges meet in at most one vertex.
We use the entropy differentiation argument under random
revelation presented by Montanari
\cite[Lemma 3.1, (3.3)--(3.4)]{Mont}. For correlation rounding
averaged over all sets of a given size see the result of
Manurangsi and Raghavendra as stated and proved by Jain,
Koehler and Risteski
\cite[Theorem 3.2, Remark 3.3 and Appendix A]{JKR}. Here we
need control on a prescribed sparse collection of sets. We
use the intersection condition to charge each pair only once.
Independence of the inputs will be needed only within each layer.

\begin{lem}\label{lem:pin}
Let $\cE$ be a family of $k$-element edges on $N$ vertices
with $k\ge2$ and the intersection property above. At each
vertex $v$ let $A_v$ be a random variable with at most $D$
values, with arbitrary joint law. For $0<\epsilon<1/4$ take
$p$ uniform on $[\epsilon,2\epsilon]$ and include each vertex
in $S$ independently with probability $p$, independently of
the variables. Reveal $Y=(p,S,A_S)$. With $\mathsf H,I$ denoting
entropy and mutual information in nats, put
\[
           \Delta_e=\sum_{v\in e}\mathsf H(A_v\mid Y)
                                  -\mathsf H(A_e\mid Y).
\]
Then
\begin{equation}\label{eq:multinfo}
           \sum_e\Delta_e\ll_k N\epsilon^{-(k-1)}\log D .
\end{equation}
If $B_v$ is a function of $A_v$, and the vertices split into
$k$ layers within each of which the $B_v$ are independent,
then also
\begin{equation}\label{eq:inputinfo}
                  \sum_v I(B_v;Y)\le2k\epsilon N\log D .
\end{equation}
\end{lem}

\begin{proof}
For a fixed vertex $v$ and parameter $p$, take the mean
$h_v(p)$ of $\mathsf H(A_v\mid A_S)$ over subsets sampled
with probability $p$ off $v$. Differentiating the polynomial
one inclusion probability at a time gives
\[
        -h_v'(p)=\sum_{w\ne v}
             \E_{S^{v,w}_p} I(A_v;A_w\mid A_{S^{v,w}_p}),
\]
where $S^{v,w}_p$ is sampled off both vertices.
Indeed the difference of the two conditional entropies for
including and excluding $w$ is the negative mutual information.

Order each edge. By the chain rule, for a given revealed set
the terms in $\Delta_e$ before averaging are
$I(A_v;A_w\mid A_S,A_B)$, with $w$ before $v$ and $B$
the predecessors of $w$ in the edge. If $w$ or $v$ is in $S$
the term vanishes. Otherwise, adjoining $B$ to $S$ gives the
law of $S^{v,w}_p$ conditioned to include $B$. Thus the mean
of this nonnegative term is at most $p^{-(k-2)}$ times the
corresponding summand in $-h_v'(p)$. Each pair occurs at most
once. Integrate in $p$, divide by $\epsilon$ and use
$0\le h_v\le\log D$ to obtain \eqref{eq:multinfo}.

For \eqref{eq:inputinfo}, within a layer independence gives
$\sum_v I(B_v;Y)\le I((B_v)_v;Y)$. Given $p,S$, which are
independent of all inputs, the revealed variables have entropy
at most $|S|\log D$. Use $\E|S|\le2\epsilon N$ and sum over
layers.
\end{proof}

\subsection{Producing a mixture with the correct inputs}

Fix a residue class as in Section~\ref{sec:sizes}. Partition
each size axis into finitely many intervals. The input at
site $i$ consists of its color, its mark and its size cell.
Take any subsequential limiting law of the inputs and letters
on a dyadic interval. We claim it is a mixture of product laws
on the sites, with \emph{the same input marginal at each site
in every component}, namely that of Lemma~\ref{lem:size}.
The letters in a component are thus drawn by local rules from
the inputs. This statement is immediate at $k=1$.

To see why a sampling argument is needed, note that independence
of the inputs alone gives no such result for the joint law with
the letters. A letter in an abstract experiment could copy the
input at a different site. Here each letter must give the same
answer on all fixed dilations of its argument for large enough
$X$. We use these equalities many times on the same set of
positions.

We recall the divisor family of
\cite[Section 2.1]{Pouly2026Elliott}, based on
\cite[Lemma 8]{Vhex}. Take $u$ large, $m=\lfloor\e^u\rfloor$,
and use the primes in $[\exp(e^u),\exp(e^{2u})]$.
Among the squarefree products of $m$ such primes keep those
in a dyadic interval $[Q,2Q)$ of largest reciprocal mass,
with $Q$ a power of two. Write $\cD'$ for this family, $D_0$ for the product of all the
primes in the indicated prime range and
\[
 \mu=\sum_{d\in\cD'}\frac1d,\qquad
 W(y)=\#\{d\in\cD':d\mid y\},\qquad
 U_1=\exp((1-\xi)u^2),\quad V_1=\exp((1+\xi)u^2)
\]
with $\xi=1/(20k)$. For $d$ uniform in $\cD'$ and $y$ uniform
modulo $D_0$ independently, the concentration estimate there is
\begin{equation}\label{eq:concentrate}
                 \Pp(U_1\le W(dy)\le V_1)=1-o_{u\to\infty}(1).
\end{equation}
The cited proof uses the comparable weights $1/(d\mu)$, which
give the same assertion. This is the only concentration property
of the family that we need. Keep $u$ fixed as $X$ tends to
infinity.

Put $A=\operatorname{lcm}_i a_i$ and $b_i'=Ab_i/a_i$, so the
$b_i'$ are distinct integers. Write $H'=Q^2$ and fix an
integer $T>5A$. Take $x$ uniformly among positive integers up
to $TQX$. For each
\[
        0\le l<H',\qquad d\in\cD',\qquad n=(x+l)/(Ad)
\]
for which $l$ is integral and $n$ is an integer in the
prescribed dyadic interval and residue class, form the edge
\[
                       (i,l+d b_i')\qquad(1\le i\le k).
\]
A vertex $(i,j)$ carries the input $B_{ij}$ and letter at
site $i$ evaluated on the argument $x+j$. On the edge,
\[
                    x+l+d b_i'=(A/a_i)dL_i(n).
\]
Hence the letter and mark agree exactly with those at the
original site for $X$ large, since all prime factors of
$(A/a_i)d$ are eventually in the lower erasure. Correct the
color by the known rotation $-\Omega((A/a_i)d)$. The size
changes by $O_u(1/R)$, negligible for the partition by absence
of atoms. Two vertices in different layers determine $l,d$
by subtraction, proving the required intersection property.

Take as free information the residue of $x$ modulo a common
multiple of $D_0$ and all the $Ad$ times the prescribed modulus,
and the cell of $x/X$ cut out by the interval tests on $n$.
Shifts of the endpoints by $O_u(1)$ integers cost $o_X(1)$.
These data determine the edge set. In every cell of positive
limiting probability containing edges, the variable $x$ runs
in a fixed progression on an interval with endpoints proportional
to $X$ and lower endpoint bounded away from zero after division
by $X$. By Lemma~\ref{lem:size} the inputs within each layer,
being taken at distinct shifts, are independent in the limiting
law in that cell. Extract so that the laws of all inputs and
letters in the finitely many cells converge. We work with
these finite limiting laws.

Before any thinning, each original $n$ in the residue class
occurs exactly $H'|\cD'|$ times in the sum over $x,l,d$ for
large $X$, since $x=Adn-l$ is admissible. Thus the mean number
of edges over the cells is comparable to $H'\mu$, independently
of $u$. Retain an edge only if
\[
                 U_1\le W(x+l+d b_i')\le V_1
                           \qquad(1\le i\le k).
\]
This depends only on the free information. It costs a relative
$o_{u\to\infty}(1)$ by \eqref{eq:concentrate}, since $An+b_i'$
is uniform modulo $D_0$ in the limit in the prescribed class
for all large $u$. In each cell a vertex now belongs to at
most $V_1$ edges, since $d\mid x+j$ and specifying $d$ fixes
$l$. The mean number of active vertices is $O(H'\mu/U_1)$.
Indeed there are $O(H')$ possible vertices and activity
requires $W(x+j)\ge U_1$, whereas $\E W(x+j)=\mu$ over
all cells.

Apply Lemma~\ref{lem:pin} to the active vertices within each
cell, with $A_{ij}$ the pair of input and letter, and
$\epsilon=U_1^{-1/(2k)}$. For each edge, given $Y$, replace
its conditional law by the product of its marginal conditional
laws. Next replace each conditional input marginal by the
original input distribution in its layer, retaining the
conditional rule for the letter given the input. Complete the
rules arbitrarily on null sets. The relative entropy from
the original conditional law to the final one, averaged in $Y$,
is exactly
\[
                      \Delta_e+\sum_{v\in e} I(B_v;Y)
\]
by the chain rule. Sum over edges and average over cells,
then divide by the mean number of retained edges. The result
is at most
\[
            O_{k,D}\left(\frac{\epsilon^{-(k-1)}}{U_1}
                         +\frac{V_1\epsilon}{U_1}\right)=o(1),
\]
where constants can also depend on the fixed forms and residue
condition. Here $D$ is fixed by the input and letter alphabets,
and $2\xi<(1-\xi)/(2k)$. Pinsker's inequality and
Cauchy--Schwarz give an $o(1)$ error in total variation
for the averaged law.

The cell, edge and revealed data now serve as a common mixing
variable. The product laws after color correction have the
same input distributions since the colors are uniform. Let
$u\to\infty$ and use compactness of the convex hull of these
product laws on finite alphabets. This proves the claim.
In particular it still holds on conditioning on survival
of all sites, an event of fixed positive probability in every
component.

Here is a consequence also valid for finite positive $C$ in
Section~\ref{sec:sizes}. Condition on common survival, the
residue, and the origin $w$ almost everywhere in a limiting
law. For every site $i$,
\begin{equation}\label{eq:omit}
 (Z_i,t_i)\quad\text{is independent of all the colors,
  sizes and letters at the other sites}.
\end{equation}
Its law is the uniform color times $\mu_{i,0}$. For fixed
partitions this follows from the mixture on each dyadic
interval, because every component gives the same input
law. The statement on the dyadic intervals is uniform in
the base in the sense of an $o(1)$ error in the independence
identities. Otherwise extract a failing sequence and repeat
the proof with that base. The fixed dilations, size shifts
and input laws are unchanged in the limit. The identities
are linear in the joint law once the constant input marginal
is specified. We can thus integrate against tests of $w$ and
disintegrate as in Section~\ref{sec:sizes}. A countable family
of partitions by intervals gives \eqref{eq:omit}. In particular
a single letter given \emph{all} the sizes under common survival
has the same marginal as given just its own size and the origin.
Indeed, in the probability of a rectangle in the sizes with
a given letter at site $j$, remove the size restrictions at
$i\ne j$ one by one using \eqref{eq:omit}. Each gives its
unconditional size probability within the survival law.

\subsection{Reducing the local rules to intervals}

We now work at $C=0$. In a subsequential limit, under common
survival call the conditional law of the tuple of letters
given all colors the survival law. By Section~\ref{sec:sim}
we need only this law and the single-site hit probabilities
for letters
\begin{equation}\label{eq:hitletter}
               c_{jm}=\int a_{jm}(t) f_{j,1}(t)\dd t
\end{equation}
to reconstruct the joint law for all patterns. The survival
law is invariant under common translation of the colors,
keeping the letters unchanged. We may fix the supplied
residue throughout.

On a dyadic interval use the mixture just proved on finite
size partitions, conditional on common survival. In a component
take the letter rule to be constant on each size cell for each
color, allowing a probability vector on the letters. Integrating
with the densities $f_{j,0}$ reproduces the survival law
exactly after mixing. Integrating a single rule with $f_{j,1}$
and averaging over its color and the mixture gives
\eqref{eq:hitletter} with an error at most
\[
        \int |r_j-\E_{\mu_{j,0}}(r_j\mid\text{cell})|\dd\mu_{j,0},
                  \qquad r_j=f_{j,1}/f_{j,0}.
\]
Indeed the average rule on each cell is the letter probability
given that cell in the single-site marginal under common
survival. The error tends to zero on refining through nested
interval partitions generating the Borel sets, since $r_j$
is integrable under $\mu_{j,0}$.

At one site and one color suppress the indices. A randomized
rule has two vectors of integrals
\[
  b_m=\int u_m f_0,\qquad c_m=\int u_m f_1,\qquad
      u_m(t)\ge0,\quad \sum_m u_m(t)=1.
\]
A linear functional with coefficients $v_m,w_m$ on these
vectors has maximum
\[
               \int_0^\infty f_0(t)\max_m(v_m+w_m r(t))\dd t,
                        \qquad r=f_1/f_0 .
\]
The ratio $r$ is nondecreasing. Hence the maximum is attained
by an interval rule with at most as many intervals as letters.
Each line can be chosen on one interval of ratio values, with
ties settled by a fixed ordering. The deterministic interval
rules give a compact set of vectors. By convex separation
its convex hull contains every attainable pair $(b,c)$.

For the monotonicity, it suffices by \eqref{eq:densities} that
$\rho$ be log-concave, since each $f_0(t-v)/f_0(t)$ with
$v\ge0$ is then nondecreasing on $t\ge0$. This log-concavity
is a special case of Yamazato's criterion \cite{Yamazato},
in the form proved in \cite[Theorem 4.3.2]{Hansen}. Indeed
\eqref{eq:dickman} gives canonical density $\ind_{(0,1)}$
in (4.9) there for $\e^{-\gamma}\rho$. It is log-concave
with right limit one at zero. Here is a short direct check
in this case. The negative logarithmic derivative $h$ of $\rho$ is
zero before one and $1/(t\rho(t))$ on $(1,2)$, strictly
increasing there since $(t\rho(t))'=\rho(t)-1<0$. For $t>1$
identity \eqref{eq:dickman} gives
\[
   \frac1{h(t)}=\int_0^1
               \exp\left(-\int_{t-1}^{t-1+v}h(s)\dd s\right)\dd v.
\]
At two from the right the derivative of the right hand side
is strictly negative, since $h(1+v)>h(1+)$ on $(0,1)$.
It is continuous to the right of two. At a first zero of
that derivative we would have $h(t-1+v)>h(t-1)$ for
$0<v<1$, giving a strictly negative derivative by the same
formula. This proves monotonicity of $h$, including its
upward jump at one.

In each mixture component draw the deterministic rules from
these convex combinations independently for the different
site-color pairs. This preserves the products forming the
survival law on averaging. It also preserves all the
single-site integrals under a hit. Each resulting plan
specifies the $q^k\prod_j m_j$ survival probabilities
conditional on colors, and the $\sum_j m_j$ upper integrals
averaged over the local color. Carath\'eodory's theorem gives
\eqref{eq:plans}. By compactness as the original partitions
refine, this many plans suffice to realize the given survival
law and the exact values \eqref{eq:hitletter}. Adding the
common rotation $K_0$ now preserves the required law by
translation invariance. The upper bound of
Theorem~\ref{thm:finite} follows, separately in each residue
class.

\subsection{Implementing the experiment}

Divide $[0,1)$ into intervals with lengths the probabilities
of the plans. At each site use the unrounded position
$\{qv_j\}$ from \eqref{eq:tag} to select a plan, the color
$-M_j$ to select a rule, and $\log(X/E_j)/R$ to select its
letter, replacing negative arguments by zero. Under common
survival the positions coincide in the limit and the selected
colors are $Z_j-K_0$. A hit site gets an independent uniform
position and uniform selected color. These assertions hold
jointly with the sizes by Proposition~\ref{prop:angles}.
The observable sizes differ from the actual ones by $o(1)$
uniformly and the finitely many boundaries have limiting
probability zero. This proves attainability on the dyadic
interval.

For the harmonic statement, the same construction works in the
mixture of Section~\ref{sec:sizes} because $w=o(1)$ uniformly.
For an upper bound one may even disclose the dyadic base to
the sites and decoder. The preceding upper bound is uniform
over the bases by extraction, or by replacing the cutoff
exponents with the local ones, at cost $o(1)$ in divisibility
probability by \eqref{eq:exponents} and the null boundaries.
This completes the proof of Theorem~\ref{thm:finite}.

%% file: short.tex
\subsection{Messages shorter than a color}\label{sub:short}

For guessing a word, or a sum with unit coefficients, one
can allow \emph{all} the harmonic windows in
Theorem~\ref{thm:four}, for any fixed finite nonempty
alphabets. Here we always require an answer. We first explain
two facts common to these calculations.

At fixed alphabets, along a subsequence giving a limiting joint
law of colors, marks, letters and the supplied residue, fix a
residue and a mark pattern of positive limiting probability.
Under the assumptions of Theorem~\ref{thm:sim} we have
\begin{enumerate}
\item the joint law of colors and letters is invariant under
translations of the colors by $D_H$,
\item it is a mixture of product laws across sites, with
uniform colors in every component.
\end{enumerate}
The first fact is from Section~\ref{sec:sim}. For the second,
take one size cell in the sampling argument above. Conditioning
on any mark pattern preserves the mixture description since
its input probability is the same in each component.
To check the harmonic assertion, omit the negligible range
below $X_*$ as in Section~\ref{sub:windows} and use the
dyadic mixture in Section~\ref{sec:sizes}. The total variation
approximation there does not require a bound on $\log(X/U)/R$.
The dyadic laws are uniformly within $o(1)$ of the indicated
compact convex set by extraction, using the original erasures.
The probability of the fixed residue and pattern has the same
positive limit throughout these bases. Mixing and conditioning
thus preserve the second fact.

For a homomorphism $C\colon G^k\to G'$ put
\[
      P=C(G^k),\quad D=C(G\mathbf1),\quad B=P/D,\qquad
                 \pi\colon P\to B,
\]
where $\mathbf1=(1,\ldots,1)$ and $\pi$ is the quotient map.
We may restrict answers to $P$. By the first fact the success
probability given the pattern and residue equals the probability
of getting the class modulo $C(D_H)$ right, divided by
$|C(D_H)|$. \emph{After} taking this quotient we may bound
that class probability by revealing the mixture component to
the decoder. Within the component the senders act on independent
uniform colors and can use local randomness. To bound success
we can fix their random seeds by averaging. Invariance need
not hold after revealing the component.

For the lower bounds, take the sectors $M=(M_i)_i$ with
$m=1$ in \eqref{eq:tag} and write $E^*=Z+M$. By Section~\ref{sec:angles}
the limiting law of $E^*$ given $H$ is uniform on $D_H$,
without any hypothesis on zeros. Use a public random vector
$\mathbf r=(r_i)_i$ with entries drawn
independently and uniformly in $G$, and feed
\[
                              Y_i=-M_i+r_i
\]
to the encoders. Then $Y=(Y_i)_i$ is uniform independently of $(E^*,H)$,
even before passage to the limit. At the end subtract the
contribution of the masks. By averaging we get a deterministic
lower bound for any one expected gain. Under GRH we may simply
set the $r_i$ to zero since $Z$ is then asymptotically uniform
independently of $(E^*,H)$.

\begin{thm}[Word prediction]\label{thm:word}
Assume the hypotheses of Theorem~\ref{thm:sim}. Partition
$0,\ldots,q-1$ in order into $\min(m_i,q)$ intervals at site
$i$ of sizes as equal as possible. Let $b_{i,r}$ count these
intervals of size at least $r$. For any subset $A$ of sites
the optimal probability of getting every color in $A$ right is
\begin{equation}\label{eq:word}
         \frac1{q^{|A|+1}}\sum_{r=1}^q
              \prod_{i\in A}(1-\beta_i+\beta_i b_{i,r})+o(1).
\end{equation}
The same protocol attains all these values. The lower bound
for each $A$ separately holds unconditionally, even for
$\theta=1$.
\end{thm}

\begin{proof}
Write $S$ for the surviving sites in $A$. If $S$ is nonempty,
projection of $D_H$ to $A$ has order $q^{|A\setminus S|+1}$
and the class to determine consists of differences on $S$.
Within a mixture component letters outside $S$ do not help
with this. For deterministic rules take one preimage cell
of size $n_i$ from each $i\in S$. At most $\min_{i\in S}n_i$
tuples in this box have prescribed differences since each
coordinate determines the rest. The sum of these bounds over
boxes cannot decrease if we balance the cell sizes at a site.
Indeed, with the other cells fixed, the minimum is concave
in the remaining size. Transfer one unit at a time from a
largest to a smallest cell, allowing empty cells initially.

The sum of the balanced minima is $\sum_r\prod_{i\in S} b_{i,r}$
by counting depths in the cells. The input probability gives
$q^{-|S|}$ and the quotient costs a further
$q^{-|A\setminus S|-1}$. Thus we divide this sum by
$q^{|A|+1}$. This expression also works at $S=\varnothing$
since the sum is then $q$ and the projected subgroup is full.

Send the interval containing $Y_i$ and decode its first element
minus $r_i$. The error, true color minus guess, is $E_i^*$
plus the depth of $Y_i$ measured from zero in its interval.
The vector of depths on $A$ lies in the projected subgroup
exactly when all depths on $S$ agree. This attains the
minimum count in every box and works without disclosing $H$.
Average over the patterns to obtain \eqref{eq:word}.
\end{proof}

\subsection{The number of letters needed for a sum}

For the standard generators $e_i$ of $G^k$ write $d_i$ for
the order of $\pi C(e_i)$ in $B$. To describe the answer
when the alphabet is smaller, let $A_d((m_i)_{i\in I})$ be
the best probability of recovering the sum in $\Z/d\Z$ of
independent uniform inputs, one at each site $i\in I$,
when each site sends one of $m_i$ letters based on its input.
This is a finite maximization over partitions and decoders.

\begin{thm}\label{thm:short}
Under the hypotheses of Theorem~\ref{thm:sim}, the value
\eqref{eq:hom} for $C$ is attainable if and only if
$m_i\ge d_i$ for every site. Now suppose $d=|B|>1$ and
$d_i\in\{1,d\}$ at every site. Put $I=\{i:d_i=d\}$ and
$p_0=\prod_{i\in I}\beta_i$. For every choice of alphabets
the optimal success probability is
\begin{equation}\label{eq:finiteSum}
       \frac{1-p_0}{|P|}+\frac{p_0}{|D|}A_d((m_i)_{i\in I})+o(1).
\end{equation}
The lower bounds hold unconditionally, even for $\theta=1$.
\end{thm}

The additional condition holds whenever $d>1$ and there
are just two sites. It also holds for a sum in $G$ with
all coefficients units. In the latter case $d$ is the greatest
common divisor of $q$ and the sum of the integer coefficients.

\begin{proof}
With $d_i$ letters each sender can give the contribution of
$-M_i$ to $B$. Choose a uniform lift to $P$ of their sum.
Since $D\subset C(D_H)$, we have the correct quotient with
probability $|D|/|C(D_H)|$ in the limit, and the lift costs
a factor $1/|D|$. Conversely, under common survival, to
bound the quotient success, reveal the component and all
other inputs and letters. The remaining quotient contribution
is uniform on $d_i$ values. If $m_i<d_i$ the loss relative
to \eqref{eq:hom} is at least
$(\prod_j\beta_j)(1-m_i/d_i)/|D|+o(1)$, since no other
pattern can improve on the reference.

In \eqref{eq:finiteSum} the group $B$ is cyclic and each
site in $I$ contributes a generator. If any such site is
hit, $C(D_H)=P$, so the success probability is $1/|P|$
in the limit. Otherwise $C(D_H)=D$. After projection and
revelation of the component the task is to add independent
uniform elements of $B$. Local information beyond the
individual contributions gives only local randomness. This
proves the bound. To attain it, apply optimal finite rules
to the contributions of $Y_i$ for $i\in I$, subtract $\pi C(\mathbf r)$
and lift uniformly. The finite calculation error is independent
of $(E^*,H)$. In the limit $\pi C(E^*)$ is uniform on $B$
in the first case and zero in the second.
\end{proof}

\subsect{Computing the finite answer}
Take $m_i\le d$ by truncation. If the smallest $m_i$ divides
$d$, the answer is $\min_i m_i/d$. Reveal all inputs except
one at a smallest site for the bound, and send the residues
modulo $\min_i m_i$ for equality.

For two inputs of any modulus, or for any number of inputs
when $d$ is prime, balanced intervals are optimal. Write
$n_{ij}$ for the sizes of these cells. Put $I_n=\{0,\ldots,n-1\}$
and use counting measure for convolution on $\Z/d\Z$. Then
\[
 A_d=d^{-|I|}\sum_{(j_i)_{i\in I}}
              \max_x\left(\mathop{*}_{i\in I}\ind_{I_{n_{i j_i}}}\right)(x).
\]
For two inputs the maximum in each box is the minimum of the
two sizes, attained by reflection and translation of intervals.
For odd prime $d$ use the first assertion of Lev's rearrangement
theorem \cite[Theorem 1]{Lev}, also stated in
\cite[Lemma 6.3]{MWW}. It bounds the maximum for given sizes
by that for intervals of the same sizes. Their locations do
not affect the maximum. At $d=2$ the assertion is immediate.

To see why the sizes can be balanced, hold all intervals but
one fixed. The maximum with last size $n$ equals the sum
of the $n$ largest values of the other convolution. Indeed
this sum is an upper bound, and taking the negatives of those
$n$ positions as the last cell attains it at zero. The interval
bound just proved therefore attains it too. This is concave
in $n$, so balance the sizes at each site in turn as for
\eqref{eq:word}. A separate maximizing answer may be used
on each box.

With one bit per site at three sites and the sum modulo
three, the cell sizes are $1,2$. The numerator is
$1+3+6+3=13$ out of $27$. If every $\beta_i=1/2$ the answer
in \eqref{eq:finiteSum} is $19/54$. The interval rule can
fail for composite $d$. For the sum modulo four of the four
colors in \eqref{eq:four}, one bit per site, the finite
calculation with balanced intervals gives $96/256$ from
the coefficients of $(1+x)^4$ modulo $x^4-1$. Sending
parity gives $128/256$, which is optimal.

%% file: loss.tex
\section{The price of the option to abstain}\label{sec:loss}

For an explicit large-alphabet calculation choose the same
$\alpha,J$ at all sites in \eqref{eq:support}, with
$\int_J\dd v/v>0$. Keep the hypotheses of
Theorem~\ref{thm:finite} on prime sums and zeros, but now
allow all the harmonic windows of Theorem~\ref{thm:four}.
Take $k\ge2$ and
\begin{equation}\label{eq:balanced}
 D=\sum_{j=1}^k c_j Z_j,\qquad c_j\in G^\times,\qquad
                                  \sum_j c_j=0 .
\end{equation}
A correct answer earns one, a mistake zero and abstaining
earns a fixed $u$ with $1/q<u<1$. Keep the notation
$V_M(X)$ for the optimal expected gain with $M$ letters per
site. The reference experiment gives a correct answer when
all sites survive, and tells us to abstain otherwise. Put
\begin{equation}\label{eq:weights}
 \begin{split}
 V&=u+W,\qquad W=(1-u)\beta^k,\\
 U_1&=(u-1/q)(1-\beta)\beta^{k-1},\qquad
 U_2=\ind_{k=2}(u-1/q)(1-\beta)^2 .
 \end{split}
\end{equation}
Here $V$ is the reference value. The weight $U_1$ is the
cost of answering when just one specified site is hit,
including the probability of that pattern. With two sites
a coincidence when both are hit also enters at leading order.

\subsection{The correction for an unknown origin}

Let $A$ be the essential supremum of $J$ and suppose
$A>2\alpha$. Put
\[
        p_*=\frac A{A-\alpha}\in(1,2),\qquad e_*=p_*-1,\qquad
                K_M=\frac{q(U_1+U_2)}M .
\]
Take $C=0$ for the ordinary dyadic interval. On a harmonic
window suppose $\log(X/U)/R\to C\in[0,\infty]$. For $0<C<\infty$
write
\[
             g_{l,C}(y)=\frac1C\int_0^C f_l(y-w)\dd w,
                      \qquad g_{l,0}=f_l \quad(l=0,1).
\]
We will use the correction
\begin{equation}\label{eq:correction}
 \cT_M(C)=\int_\R(K_M g_{1,C}(y)-Wg_{0,C}(y))_+\dd y,\qquad
                                \cT_M(\infty)=0.
\end{equation}

\begin{thm}\label{thm:loss}
In this setting let $V_M^+,V_M^-$ be the upper and lower limits
of $V_M(X)$ as $X\to\infty$. For both signs and each fixed
$0<\eta<\min(e_*/64,2-p_*)$,
\begin{equation}\label{eq:loss}
 V_M^\pm=V-\frac{q(kU_1+U_2)}M
                   + k\cT_M(C)+O(M^{-p_*-\eta})
                                 \qquad(M\to\infty).
\end{equation}
The implied constant can be taken independent of $C$.
For each fixed finite $C$ the correction $\cT_M(C)$ is
$M^{-p_*+o(1)}$.
\end{thm}

For \eqref{eq:dyadexample}, take $q=2$, $k=4$,
$\alpha=1$, $J=(2,4]$ and $u=3/4$. Then $\beta=1/2$,
$V=49/64$, $qkU_1=1/8$ and $p_*=4/3$. Theorem~\ref{thm:finite}
gives existence of the dyadic limit. In the two-site case the
coefficient of $1/M$ in the loss is $q(u-1/q)(1-\beta^2)$.
The full $U_2$ occurs in $K_M$ at \emph{each} site because
either one can prevent a false answer on a double hit.

The densities in \eqref{eq:correction} are averaged \emph{before}
taking the positive part. To see the difficulty in proving
this order, suppose a rule can save some of the cost at a
hit by using the other sites to estimate $w$. An upper bound
allowing every site to observe $w$ would give $\cT_M(0)$.
We will bound the saving using a function of a single $y$,
and charge for it under survival at every origin compatible
with that observation.

\subsection{How rare are the useful sizes?}

With $r=f_1/f_0$ on $[0,\infty)$ we have
\begin{equation}\label{eq:tail}
 \log f_0(t)\sim-\frac t\alpha\log t,\qquad
 \log f_1(t)\sim-\frac tA\log t,\qquad
          \int r^v\dd\mu_0<\infty\quad(1<v<p_*).
\end{equation}
For the first estimate iterate $\rho(t)\le\rho(t-1)/t$
and, for fixed $0<\epsilon<1$,
$\rho(t)\ge\epsilon\rho(t-1+\epsilon)/t$ from
\eqref{eq:dickman}, then let $\epsilon$ decrease to zero.
For the upper bound for $f_1$, multiply the convolution
in \eqref{eq:densities} by $\exp(st)$ with $s=(\log t)/A$.
The compound factor costs at most
$\exp(\int e^{sv}\sigma(\dd v))=\exp(O(t))$.
The supremum of $e^{sw}f_0(w)$ costs $\exp(o(t\log t))$,
since the first estimate bounds its logarithm for large $w$
by $sw-w(\log w)/a$ with fixed $\alpha<a<A$.
For a lower bound take $\lfloor t/A\rfloor$ jumps all in
$[A-\epsilon,A]$, of fixed positive $\sigma$ mass. The
remaining argument of $f_0$ is between zero and
$\epsilon t/A+O(1)$. Stirling's formula and then
$\epsilon\downarrow0$ prove the second estimate. The moment
bound follows by comparing the exponents.

For fixed $j>0$ put
\[
            l_j=\frac{jp_*\alpha\log M}{\log\log M}.
\]
In the following estimates an upper bound with $o(1)$ in
an exponent allows every fixed positive loss there. By
\eqref{eq:tail},
\begin{equation}\label{eq:scales}
 \begin{aligned}
  \mu_0([l_j,\infty))&=M^{-jp_*+o(1)},&
  \mu_1([l_j,\infty))&=M^{-je_*+o(1)},\\
  \inf_{t\ge l_j} r(t)&\ge M^{j+o(1)},&
  \sup_{0\le t\le l_j}r(t)&\le M^{j+o(1)} .
 \end{aligned}
\end{equation}
For the lower bounds on mass one unit interval suffices.
The upper bounds follow by summing over unit intervals.
Convexity gives $\cT_M(C)\le\cT_M(0)\le M^{-p_*+o(1)}$,
the last step using the moments of $r$. At fixed finite
$C$, on $[l_j+C,l_j+C+1]$ with $j>1$ we have uniformly in
$0\le w\le C$ that $r(y-w)=M^{j+o(1)}$ and
$f_1(y-w)=M^{-je_*+o(1)}$. This gives a lower bound
$M^{-1-je_*+o(1)}$. Let $j$ decrease to one.

\subsection{The cost of an answer}

First take $C<\infty$. Work at fixed $M$ in a subsequential
limiting law as in Section~\ref{sec:sizes}, including $w$,
all sizes and all discrete variables. By extraction take the
decoder fixed. Throughout the upper bound on the gain we
condition on the residue provided to the decoder. Write
$\cS$ for common survival and $\E_0,\Pp_0$ for expectation
and probability on $\cS$, including the origin $w$.
Let $F$ indicate failure to give a correct answer, including
abstention, under this law. Put $D_0=\E_0 F$.

For $k\ge3$ and site $i$, condition on $w,t=t_i$.
Write $L_i'$ for its letter. Use the inner product
$\ip{x}{y}=M^{-1}\sum_m x_m y_m$ and vectors
\begin{align*}
 X_m&=M a_{im}(w+t),\\
 Y_m&=(M/q)\Pp_0(\text{an answer if letter }m
                      \text{ is imposed at }i\mid w),\\
 Z_m'&=M\Pp_0(F=0,L_i'=m\mid w,t).
\end{align*}
Here the vector $X$ is local notation distinct from the
arithmetic cutoff. In computing $Y$ draw all the other letters
jointly. By \eqref{eq:omit} this law is unchanged on conditioning
also on $t$. Moreover $D$ is uniform given $w,t$ and those
letters, since $c_i$ is a unit. Dropping the restriction on
the actual letter when testing the answer for an imposed
letter gives the bound by $Y$ below. Write
$P_i=\ip X Y$ and $d_i=\E_0(F\mid w,t)$. Then
\begin{equation}\label{eq:success}
  0\le Z'\le\min(X,Y),\qquad
  \ip{Z'}1=1-d_i,\qquad
  P_i-1+2d_i\ge\|Z'-1\|^2 .
\end{equation}
The last inequality uses $X_mY_m\ge (Z_m')^2$.

For $k=2$ condition instead on both sizes $t=t_1,s=t_2$
and $w$. In the orientation of the first site take
$X_m=M a_{1m}(w+t)$ as before and
\[
        Y_m=\frac Mq\sum_j A_{mj}a_{2j}(w+s),
\]
where $A_{mj}$ indicates that the decoder answers on $(m,j)$.
Use both sizes in $Z'$ and $d=\E_0(F\mid w,t,s)$.
Equation \eqref{eq:omit} gives exactly \eqref{eq:success}
in this conditioning, since each marginal letter law depends
only on its own size and $w$, and the target is uniform given
either letter and both sizes. We also have the transposed
orientation. The scalar $P=\ip X Y$ is unchanged. In this case
read $P_i=P$, $d_i=d$.

When just $i$ is hit, its letter is independent of the others
given $w$ and has law $\int a_{im}(w+t)\dd\mu_1(t)$ by
Section~\ref{sec:sizes}. The others have the projected survival
law. Thus the answer probability is
$(q/M)\E_0[r(t_i)P_i]$. With two hit sites at $k=2$ the answer
probability is $(q/M)\E_0[r(t_1)r(t_2)P]$ by independence of
the two letters given $w$. These are changes of measure in
the formulas for probabilities. No identification of the
joint law conditional on all sizes under hits is needed.
On every hit pattern the target is uniform given all letters
and the pattern. Under $\cS$ any failure costs at least $1-u$.
The loss $\cR$ relative to $V$ therefore satisfies
\begin{equation}\label{eq:risk}
 \cR\ge W D_0+\frac qM\E_0\left[
            U_1\sum_i r(t_i)P_i+U_2 r(t_1)r(t_2)P\right],
\end{equation}
omitting the last term throughout for $k>2$.

We can restrict to losses at most
$q(kU_1+U_2)/M+O(M^{-2})$. Indeed take \eqref{eq:tag} with
$m=\lfloor M/q\rfloor$ and abstain unless all subdivision
indices agree, otherwise guessing $-\sum c_jM_j$.
On common survival this is correct. With $h\ge1$ hits,
the probability of agreement is $m^{-\min(h,k-1)}$,
by counting independent uniform indices. The claim follows,
also within each fixed residue class. For the upper bound
we could even allow the senders to use that fixed class.

Write $B_i'=P_i-1+2d_i\ge0$. For the rules still under
consideration,
\begin{equation}\label{eq:smallloss}
   D_0\le M^{-p_*+o(1)},\qquad
    \E_0[r(t_i)(B_i'+d_i)]\le M^{-e_*+o(1)} .
\end{equation}
The second estimate also holds with the double weight
$r(t_1)r(t_2)$ at $k=2$. To prove this, insert
$P_i=1-2d_i+B_i'$ in \eqref{eq:risk}. The negative contribution
is $-(2q/M)\E_0[F H']$ with
\[
             H'=U_1\sum_i r(t_i)+U_2 r(t_1)r(t_2).
\]
The use of the same failure $F$ follows by conditional
expectation. By independence under $\cS$ and \eqref{eq:tail},
$H'$ has all moments of order $1<v<p_*$. On
$H'\le MW/(4q)$ absorb the negative term in $W D_0/2$.
The remaining cost is $O_v(M^{-v})$. This proves the first
estimate and the bounds for $B_i'$. Repeating the split with
this estimate on $D_0$ gives the bounds involving $d_i$.
All estimates so far are independent of $C$.

\subsection{A bound in terms of the observed size}

Put
\[
 \delta=e_*/32,\qquad \lambda=e_*/4,\qquad h=1-\delta,\qquad
 h'=1-2\delta,\qquad T=[l_h,\infty),\quad T'=[l_{h'},\infty).
\]
For site $i$ define
\begin{equation}\label{eq:cap}
           B_i(y)=\frac1M\sum_m (M a_{im}(y)-M^\lambda)_+ .
\end{equation}
The range of this function is $[0,1]$. Crucially it depends
only on $y=w+t$. We show that the possible saving in answer
probability is bounded using just this function. With
$\E_{w,\mu_l}$ denoting averaging over $w$ and an independent
$t$ of law $\mu_l$, we claim
\begin{align}
 \E_0[r(t_i)P_i]&\ge
     1-\E_{w,\mu_1}\ind_T(t)B_i(w+t)-O(M^{-e_*-\eta}),
                                            \label{eq:onecap}\\
 \E_0[r(t_1)r(t_2)P]&\ge
     1-\sum_{i=1}^2\E_{w,\mu_1}\ind_T(t)B_i(w+t)
                   -O(M^{-e_*-\eta})\quad(k=2).
                                            \label{eq:twocap}
\end{align}

\subsect{A size in $T$}
Use the orientation of that site $i$. Truncate each coordinate
of $X$ at $M^\lambda$ to obtain a vector with mean
$1-B_i(w+t)$ and mean square at most $M^\lambda$. Since
$Y\ge0$,
\[
             P_i\ge1-B_i(w+t)-M^{\lambda/2}\|(Y-1)_-\|.
\]
Given $w$ and the opposite size when $k=2$, $Y$ is independent
of $t$. Under the corresponding marginal laws in
\eqref{eq:onecap} and \eqref{eq:twocap}, the expected square
of the norm here is at most $M^{-e_*+o(1)}$. Indeed
$Z'\le Y$ and we may integrate also in $t$ with law $\mu_1$
to use \eqref{eq:success} and \eqref{eq:smallloss}.
Integrating the error over $T$ gives at most
\[
              M^{-he_*+\lambda/2-e_*/2+o(1)}=O(M^{-e_*-\eta}).
\]
For \eqref{eq:twocap}, use both orientations where exactly
one size is in $T$. We may drop the intersection, of mass
$M^{-2he_*+o(1)}$.

\subsect{No size in $T$ among the hit sites}
For \eqref{eq:onecap}, use $P_i\ge1-2d_i$ at cost
$\le 2M^{h+o(1)}D_0$. For \eqref{eq:twocap} the same
bound with a product of two ratios would cost too much.
Split $\mu_1$ restricted to $T^c$ into $\gamma_1+\nu$
according as $r\le M^{1/3}$ or $r>M^{1/3}$. By
\eqref{eq:tail}, $\nu$ has mass $\le M^{-e_*/3+o(1)}$.
On $\gamma_1\otimes\gamma_1$ the direct cost is
$\le 2M^{2/3}D_0$.

For each of the other three products $\ell\otimes\ell'$
of masses $a,b$, fix $w$ and use
\[
 \int P\dd\ell\dd\ell'
  =\ip{\int X\dd\ell}{\int Y\dd\ell'}
  \ \ge\
   \ip{\int Z'\dd\ell\dd\mu_0}{\int Z'\dd\mu_0\dd\ell'} .
\]
Each coordinate of $Z'$ is bounded by the corresponding
coordinate of both factors. The missing variable is integrated
against a probability measure. Subtract $a\mathbf1,b\mathbf1$
respectively from the last two vectors. The differences have
norms in $L^2$ over $w$ and letters at most
$\sqrt a\,M^{-e_*/2+o(1)}$ and $\sqrt b\,M^{-e_*/2+o(1)}$
by Cauchy--Schwarz and \eqref{eq:smallloss} with single weights.
Their means have modulus at most $M^{h+o(1)}D_0$ by
\eqref{eq:success}. Thus
\[
       \E_w\int P\dd\ell\dd\ell'
        \ge ab-2M^{h+o(1)}D_0-\sqrt{ab}\,M^{-e_*+o(1)}
        \ge ab-O(M^{-e_*-\eta}),
\]
since $ab\le M^{-e_*/3+o(1)}$. This proves
\eqref{eq:onecap}--\eqref{eq:twocap}.

\subsect{The price under common survival}
On the coordinates with $X_m>M^\lambda$ use
$Z_m'\le Y_m\le M^{-\lambda}X_mY_m$. The mean of $X-Z'$
is $d_i$. Hence
\[
      B_i(w+t_i)\le d_i+M^{-\lambda}P_i,\qquad
      \E_0\ind_{T'}(t_i)P_i
       \le M^{-h'+o(1)}(M^{-h'e_*+o(1)}+M^{-e_*+o(1)}).
\]
For the second estimate insert $r(t_i)$ on $T'$ and use
$P_i\le1+B_i'$ with \eqref{eq:smallloss}.
Since $\lambda+h'p_*>p_*+\eta$, the contribution from
$M^{-\lambda}P_i$ there is $O(M^{-p_*-\eta})$. Summing the
$d_i$ terms restricted by $t_i\in T'$ counts the same $F$
more than once only if two sizes lie in $T'$, an event of
probability $O(M^{-2h'p_*+o(1)})$ by independence. We obtain
\begin{equation}\label{eq:charge}
       D_0\ge\sum_i\E_{w,\mu_0}\ind_{T'}(t) B_i(w+t)
                         -O(M^{-p_*-\eta}).
\end{equation}

\subsection{Averaging before taking the positive part}

Let $g_{l,C}^B$ denote the density obtained by restricting
$f_l$ to $B$ before averaging, without renormalizing.
By \eqref{eq:risk}, \eqref{eq:onecap}, \eqref{eq:twocap} and
\eqref{eq:charge}, the improvement in value over
$V-q(kU_1+U_2)/M$ is bounded above, up to
$O(M^{-p_*-\eta})$, by the sum over sites of
\[
          \int B_i(y)\big(K_Mg_{1,C}^T(y)-Wg_{0,C}^{T'}(y)\big)\dd y.
\]
The positive part of the expression in parentheses is bounded
by the one with both restrictions removed. Indeed it can be
positive only if $y\ge l_h$. If $y-C\ge l_{h'}$ the cost
is already complete. Otherwise $C>0$ and $[y-C,y]$ contains
$[l_{h'},l_h]$. By \eqref{eq:scales},
\[
     W\mu_0([l_{h'},l_h])=M^{-h'p_*+o(1)},\qquad
     K_M\mu_1(T)=M^{-1-he_*+o(1)} .
\]
The first quantity dominates the second by a factor tending
to infinity. This rules out positivity. Also for the full
expression, positivity requires $y\ge l_h$ and
$y-C\ge l_{h'}$, since on $t<l_h$ the extra credit is
at most $M^{h-1+o(1)}$ times the corresponding cost. These
comparisons give the upper bound in \eqref{eq:loss} for
finite $C$.

For the reverse bound choose a finite union of intervals
$J_M$ inside $\{K_Mg_{1,C}>Wg_{0,C}\}$ capturing the integral
in \eqref{eq:correction} to within $M^{-3}$. This is possible
by continuity on the positive axis and integrability. Put
$m=\lfloor(M-1)/q\rfloor$. At each site send a reserved
symbol on $y_i=\log(X/E_i)/R\in J_M$ and use
\eqref{eq:tag} elsewhere. Abstain on any reserved symbol
or if the subdivision indices fail to agree. Otherwise
guess $-\sum c_jM_j$.

At fixed origin $w$ the cost under common survival is at
most $kW\mu_0(J_M-w)$ including the pattern probability.
At a single hit, ignore the size tests of the surviving
sites to upper bound the probability of answering. Their
unmodified subdivision indices agree and are uniform. The
hit letter is independent of them, so the probability of
answering is at most $(1-b(w))/m$, where
\[
            b(w)=\mu_1(J_M-w)\le\mu_1(T')=M^{-h'e_*+o(1)}.
\]
For $k\ge3$, two or more hits cost $O(m^{-2})$ by counting
coincidences before the size tests. For $k=2$ the probability
of answering on a double hit is $(1-b(w))^2/m$.
These computations follow from Proposition~\ref{prop:angles}
including the sizes, applied on the dyadic intervals of
the mixture. The size cutoffs translated by $w$ are valid
on every sequence of origins with a limit, since the finitely
many endpoints have zero limiting mass. Also the target
is uniform given the letters on a hit pattern.

Average over $w$, discard the quadratic cost
$O(M^{-1-2h'e_*+o(1)})$ and replace $1/m$ by $q/M$ up
to $O(M^{-2})$. The resulting loss satisfies
\[
  \cR\le\frac{q(kU_1+U_2)}{M}
      +k\int_{J_M}(Wg_{0,C}-K_M g_{1,C})\dd y+O(M^{-p_*-\eta}).
\]
This proves the lower bound for the gain and completes
\eqref{eq:loss} at every finite $C$.

\subsection{Passing to a very long window}\label{sub:chunks}

When $\Lambda/R\to\infty$, the construction without a reserved
symbol gives the required lower bound. For the upper bound,
omit $n<X_*$ if necessary, at cost $o(1)$ as in
Section~\ref{sub:windows}. From the top down, use pieces of
logarithmic length $C'R$ for any fixed $C'>0$. A final
incomplete piece has relative mass $o(1)$. At each upper
endpoint $x$ we have $\log\log x/R\to1$ uniformly. On its
piece we may use the erasures at cutoff $x$. Indeed the
symmetric difference has reciprocal mass $o(1)$ by Mertens'
theorem and approximation by intervals, and the rounding
errors in counting multiples are negligible since all
primes are at most $L^K$ and all bases at least $X_*$.
Outside these divisibility events the cofactors are unchanged.

Even allowing the rules to depend on the piece, the upper
bound for $C'$ thus applies uniformly in the arithmetic
limit by extraction. For $M$ sufficiently large $K_M<W$.
Taking $s_l$ of respective laws $\mu_l$ we have
\[
      \cT_M(C')\le K_M\|g_{1,C'}-g_{0,C'}\|_1
             \le 2 K_M\E|s_1-s_0|/C'
\]
by translation of a uniform density. Let $C'\to\infty$
after the arithmetic limit, using the uniform remainder.
This proves Theorem~\ref{thm:loss}.

%% file: long.tex
\section{An exact value on long harmonic windows}\label{sec:long}

Averaging over the unknown origin gave a zero correction in
\eqref{eq:correction} at $C=\infty$. There is a stronger effect.
The sender who saves on a hit by using a particular distribution
of letters at large sizes must pay for those same letters at
translated origins. A first moment of the size laws suffices for the exact answer
when the alphabet size is a large multiple of the number of colors.

\begin{thm}\label{thm:long}
In the setting of \eqref{eq:balanced}, assume GRH and
$\slow(\theta)$ and take $\log(X/U)/R\to\infty$. Allow
different parameters $\alpha_i,J_i$ at the sites, with
$0<\beta_i<1$. There is no restriction on the upper endpoints
other than \eqref{eq:support}. Put $V=u+(1-u)\prod_i\beta_i$.
For all sufficiently large fixed $M$ divisible by $q$,
\begin{equation}\label{eq:exact}
 \lim_{X\to\infty} V_M(X)= V-(u-1/q)
      \E\left[\ind_{N>0}(q/M)^{\min(N,k-1)}\right],
\end{equation}
where $N=\sum_i H_i$ in the reference experiment.
For all sufficiently large fixed $M$ the right side is
an upper bound on the upper limit. Replacing $M$ there by
$q\lfloor M/q\rfloor$ gives a lower bound on the lower limit.
\end{thm}

For \eqref{eq:longexample}, the probabilities of one, two and
at least three hits are $4/16,6/16,5/16$. With $q=2$ and
$u=3/4$ these give the three terms of the loss. For two sites
with common parameters the loss for multiples of $q$ is simply
$(u-1/q)(1-\beta^2)q/M$.

\subsection{Using the remaining letters}

The rounding in the last assertion can matter. With one
unused letter per site one can add some new possible answers
while keeping the probability of a false answer small. We give
a second finite calculation for this purpose. It applies to
the same long windows and the same possibly different erasures
as Theorem~\ref{thm:long}.

Fix a decoder on $\{1,\ldots,M\}^k$ with actions in $G$ and
abstention. Let $A$ be the set on which it answers. A
\emph{perfect box} for this decoder is a product
$B=\prod_i B_i$ of sets of $q$ letters with bijections
$\lambda_{i,B}\colon G\to B_i$ such that on these letters
the decoder always answers and gives
\[
               \sum_i c_i\lambda_{i,B}^{-1}(m_i).
\]
On overlaps of boxes the answers must agree. We keep one
choice of bijections for each box. Suppose $M\ge q$ and take
any distribution $p$ on perfect boxes for the chosen decoder.
Use the following rule to compute $P_J(p)$ for a nonempty
set $J$ of hit sites.
\begin{enumerate}
\item Choose a box with law $p$ and draw a letter tuple
uniformly in it.
\item At each $i\in J$ replace the letter by an independent
draw from its one-site marginal, with separate draws at
the different hit sites.
\item Let $P_J(p)$ be the probability of landing in $A$.
\end{enumerate}
Let $\pi_J$ denote the probability of exactly this hit set
in the reference experiment. Define
\begin{equation}\label{eq:boxes}
  R_M=\min_{\text{decoder},\,p}
        (u-1/q)\sum_{J\ne\varnothing}\pi_J P_J(p),\qquad
  R_*=(u-1/q)\sum_{J\ne\varnothing}\pi_J(q/M)^{\min(|J|,k-1)} .
\end{equation}
The minimum is over finitely many decoders admitting perfect
boxes and a compact simplex for each.

\begin{thm}\label{thm:allM}
In the setting of Theorem~\ref{thm:long}, for every sufficiently
large fixed $M$,
\[
                   \lim_{X\to\infty}V_M(X)= V-R_M .
\]
For $q\mid M$ we have $R_M=R_*$. For $q\nmid M$ we have
$R_M-R_*\asymp M^{-k}$, with constants depending on the
fixed data. At two sites with $q=2$ and $M$ odd the answer
for the loss is
\[
              R_M=\frac{(u-1/2)(1-\beta_1\beta_2)}
                                {\lfloor M/2\rfloor+1/7}.
\]
At four sites with $q=2$ and $M$ odd the calculation reduces
to a single variable in \eqref{eq:nine} below.
\end{thm}

For comparison, in classical fingerprinting for equality with
one-sided error, each possible common input gives a rectangle
of possible pairs of fingerprints. The receiver must accept
their union. See Horn et al.\ \cite[Lemmas 2--3]{Horn} and
Scott, Walgate and Sanders \cite[Theorem 1 and (26)--(27)]{Scott}.
Here, already at two sites, a box must have $q$ letters on
each side and the receiver must also recover a prescribed
difference of colors on it. The cost uses two independent
draws of the box from a law we can choose. These draws are
allowed to coincide.

To see attainability, choose the box by the position
$\{qv_i\}$ in Section~\ref{sec:angles}, using intervals of the
prescribed probabilities. Encode $-M_i$ using the bijection
for that box. Under common survival the chosen box is common,
and the translation of all colors cancels by \eqref{eq:balanced}.
Under hits the prescribed resampling of the letters holds
in the limit, with the target then uniform given the letters.
In fact the lower bound for the gain needs no hypothesis on
zeros. Add independent public uniform masks $r_i$ to $-M_i$
before the bijections and subtract $\sum_i c_i r_i$ from
any answer. The masked colors are independent uniform inputs,
independent of the positions and corrected sectors. Conditional
on the marks and positions the sum of the corrected sectors
with coefficients $c_i$ is zero on common survival and uniform
otherwise, in the limit. Averaging the masks then gives a
deterministic rule with at least the stated gain.

The proof of the converse starts with estimates that already
give Theorem~\ref{thm:long}. The step to arbitrary large
alphabets is in Appendices~\ref{app:boxes} and~\ref{app:pair}.
At three or more sites two letters can identify a box. At two
sites the freedom to change a single encoding while keeping
the other fixed requires a different argument. We prove
the two-site formula by controlling the second differences
of the probability of answering as the sizes are translated.

The rule \eqref{eq:tag} with $m=\lfloor M/q\rfloor$, answering
only on agreement of the indices, gives the lower bound by
Section~\ref{sec:loss}. To prove the upper bound we first take
a piece of finite logarithmic length on the $R$ scale, with
limiting parameter $0<C<\infty$ as in
Section~\ref{sec:sizes}. We prove the desired inequality up
to $O_M(1/C)$, with the lower threshold on $M$ independent
of $C$.

\subsection{Comparing translations}

Let $f,g$ be probability densities on the line or the positive
half-line including zero. Suppose $f$ is bounded below by a
positive constant on each compact subinterval, $g$ is locally
bounded with finite absolute first moment, and $g$ is bounded
below by a positive constant on $I=[a,a+b]$, $b>0$. Let
$X,Y$ be measurable vectors of $M$ coordinates in $[0,M]$
on the line, with $\ip{X(v)}1=1$ for each $v$. For a
probability law $\ell$ use $\cA_\ell$ for averaging over
$w$ uniform on $[0,C]$, a uniform coordinate $m$, and
$t$ of law $\ell$, independently, with
\[
                  x=X_m(w+t),\qquad y=Y_m(w).
\]
Identify a density with its law. Put
\[
  d=(x-y)_+,\quad D'=xy-2x+1,\quad
  \phi(x)=\frac{(x-1)^2}{x+1},\qquad
  S=\cA_{\mathrm{unif}(I)}(D'+3d).
\]

\begin{lem}\label{lem:translate}
With constants $c>0$ and $K$ depending only on the densities
and $I$,
\[
      \cA_g D'\ge c S-K\cA_f d-O_M(1/C),\qquad
      \cA_{\mathrm{unif}(I)}\phi(x)\ll S .
\]
\end{lem}

\begin{proof}
Writing $z=\min(x,y)$ one has
\[
          D'+3d=(z-1)^2+z|x-y|+d\ge0.
\]
Since $\phi$ has bounded derivative and $x-z=d$, this
dominates a constant multiple of $\phi(x)$. Put
$T(v)=\min(v,4)$. We also have
\[
   |T(x)-T(y)|+(x-4)_+\ll D'+3d,\qquad
   D'\ge-2\big(|T(x)-T(y)|+(x-4)_+\big).
\]
For the first inequality split at $z=1/2$ for the truncated
difference. For the second use $D'\ge-2d$.

Extend $X,Y$ from $[0,C)$ periodically with period $C$.
At fixed $t$ this changes an average of a bounded integrand
by at most $2|t|/C$ times its bound. Thus the cost is
$O_M(1/C)$ for $g$ and for the uniform law on $I$.
We use $f$ only on a compact interval. Work temporarily
with these periodic versions throughout.

For $|v|\le b/2$ compare $T(X_m(w))$ and $T(X_m(w+v))$
in mean absolute difference over $w,m$. Insert
$T(Y_m(w-t'))$ between them and average over
$t'\in I\cap(I-v)$, an interval of length at least $b/2$.
Translation invariance bounds the difference by $O(S)$.
Decomposing a general translation into $O(1+|v|)$ equal
small steps now gives
\[
             \cA_{\delta_t}|T(x)-T(y)|\ll(1+|t|)S .
\]
Indeed compare $X_m(w+t)$ after truncation to the truncated
values at $w+t'$ for $t'$ uniform in $I$, then to $T(y)$.
For $(x-4)_+$ translation invariance directly gives $O(S)$.

On a compact interval containing $I$, write
$D'=(D'+3d)-3d$. The first term integrated against $g$
gives at least $b\inf_I g$ times $S$. The second costs
at most $3\sup(g/f)$ on the compact interval times the
average of $d$ against $f$ restricted there. Off the
interval the negative contribution is bounded by a constant
times $S$ times the tail integral of $(1+|t|)g(t)$. Choose
the compact interval large enough to absorb this. Undo
the periodic extension, then enlarge the restricted integral
of $d$ to the whole domain. This proves the lemma.
\end{proof}

\subsection{One hit, and all patterns at two sites}

Use the limiting laws and vectors of Section~\ref{sec:loss}
on the piece with parameter $C$, at a fixed residue. By
\eqref{eq:success}, the coordinate mean of $(X-Y)_+$ is
at most $d_i$, and that of $XY-2X+1$ is $P_i-1$.
For $k\ge3$ apply Lemma~\ref{lem:translate} with
$f=f_{i,0}$, $g=f_{i,1}$. The first density is continuous
positive on $[0,\infty)$, the second continuous and positive
sufficiently far to the right, by \eqref{eq:densities}.
Both have finite first moment. Choose the interval $I$
accordingly. Writing $S_i'$ for $S$ in this application,
we get
\begin{equation}\label{eq:exactone}
 \Pp(\text{answer}\mid\text{only }i\text{ hit})
     \ge\frac qM(1+c S_i'-K D_0-O_M(1/C)).
\end{equation}
One can take $c,K$ common to all the sites. Retaining the
positive term will pay for errors with several hits.

For $k=2$ consider in turn the patterns $(1,0),(0,1),(1,1)$
of hits. The two factors defining $P$ in the first orientation
are functions of $w+t$ and $w+s$, since the decoder is fixed.
Change origin by $s$ at cost $O_M(1/C)$ in the average by
the first moment bound. The two arguments become $w+(t-s)$
and $w$. For $f$ take the density of the difference of
independent sizes under common survival and for $g$ that
of the difference with the size laws of the chosen pattern.
These difference densities are bounded continuous and
positive everywhere, since both densities in each convolution
are bounded and positive sufficiently far to the right.
The change of origin costs the same order for the average
of $(X-Y)_+$ under common survival. Using the formulas before
\eqref{eq:risk}, Lemma~\ref{lem:translate} gives an answer
probability of at least
\[
                   (q/M)(1-K D_0-O_M(1/C))
\]
under each pattern. The cost under common survival is at
least $(1-u)\beta_1\beta_2D_0$, including the probability of
that event. For $M$ sufficiently large this absorbs all the
terms in $D_0$ in the three lower bounds.

\subsection{Charging several hits to the single-site bounds}

Suppose $k\ge3$. The single-site letter laws are
$a_{im}^l(w)$ from Section~\ref{sec:sizes}. By convexity of
$\phi$ and translation in $w$ we have
\begin{equation}\label{eq:div}
   \E_w\frac1M\sum_m \phi(M a_{im}^l(w))\ll S_i'+O_M(1/C)
                           \qquad(l=0,1).
\end{equation}
Indeed $\phi''(x)=8/(x+1)^3$, and the averages of
$\phi(X_m(w+t))$ against the three laws of $t$ (both size
laws and the uniform law on $I$) differ by $O_M(1/C)$.
Use the second bound in Lemma~\ref{lem:translate}.

Under common survival, with $L_i'$ the actual letter, put
\[
       V_i'=\min(2,Ma^1_{iL_i'}(w)),\qquad
       B_i''=\min(2,a^1_{iL_i'}(w)/a^0_{iL_i'}(w)).
\]
A zero denominator is irrelevant under this law. For either
choice $Z_i''=V_i'$ or $B_i''$ we have
\begin{equation}\label{eq:trunc}
      |\E_0(Z_i''-1)|+\E_0(Z_i''-1)^2
                            \ll S_i'+O_M(1/C).
\end{equation}
To check it at fixed $w$, put $x=M a_{im}^0(w)$ and
$y=M a_{im}^1(w)$, and take coordinate means weighted by $x$.
The unweighted mean of $\min(2,y)-1$ equals that of
$-(y-2)_+$. We have
\[
     (y-2)_++|x-1||\min(2,y)-1|+x|\min(2,y)-1|^2
                       \ll \phi(x)+\phi(y).
\]
For $x>2$ use linear growth of $\phi$, and for smaller $x$
use twice the product bounded by the sum of squares.
For $B_i''$ the weighted mean of the difference from one is
the unweighted mean of $-(y-2x)_+$. Here use
\[
        (y-2x)_++x|\min(2,y/x)-1|^2\ll\phi(x)+\phi(y),
\]
setting the second term to zero at $x=0$. On $[3/4,5/4]^2$
this follows from $y<2x$ and the quadratic behavior of
$\phi$. Elsewhere $\phi(x)+\phi(y)\gg1+x+y$.
Now use \eqref{eq:div}. In particular any product of such
factors at distinct sites has mean under common survival
at least
\begin{equation}\label{eq:truncproduct}
                    1-O_k\Big(\sum_i S_i'\Big)-O_M(1/C).
\end{equation}
Indeed expand around one and use $|Z_i''-1|\le1$ to bound
every term of degree at least two by a sum of squares.
No independence of the letters is used here.

Fix a set $J'$ of at least two hit sites. If there are
survivors, put $D'=J'$ and $B=1$. If all sites are hit,
choose one site $r$, put $D'=J'\setminus\{r\}$ and $B=B_r''$.
Write $d=|D'|=\min(|J'|,k-1)$. Given $w$ under this pattern,
letters at the hit sites are drawn independently according
to $a_i^1$ and independently of the other letters, which
have the projected survival law. In the all-hit case we
can lower bound the weight of the letter at $r$ by $a_r^0B_r''$
coordinate by coordinate.

To compare this probability of answering with success under
common survival, we need to remove $d$ letters without
multiplying the failure probability by powers of $M$.
Given $w$ write $\nu_I$ for the distribution under common
survival of the letters indexed by $I$, and $\nu_I^+$ for
the subprobability obtained by restricting to success before
projection. For $i\notin I$,
\begin{equation}\label{eq:thinning}
        \nu_{I\cup\{i\}}^+(m_I,m_i)\le q^{-1}\nu_I(m_I).
\end{equation}
Indeed by \eqref{eq:omit} the target is uniform given all
other letters. Prescribe $m_i$ in the decoder and sum over
the unspecified letters. The issue in iterating this bound
is that the right hand side includes failures.

Order the $d$ letters to be removed, and let $I_j$ be the set
left after $j$ removals, starting from all sites. Put
\[
   G'=(1-F)\prod_{j=1}^{d-1}
        \frac{\nu_{I_j}^+(L'_{I_j})}{\nu_{I_j}(L'_{I_j})},
\]
where $L'_I$ is the tuple of letters on $I$.
Each ratio is at most one with mean deficit $D_0$ after
averaging in $w$. Thus $\E_0(1-G')\le dD_0$.
At fixed $w$ the mass of a tuple $m$ under common survival
weighted by $G'$ is at most $q^{-d}\nu_{I_d}(m_{I_d})$.
Indeed at each step of \eqref{eq:thinning} the next ratio
restores the success mass on the right.

At the sites in $D'$ bound each hit letter probability below
by $\min(2,Ma_{im}^1)/M$. Use the preceding mass bound and
the fact that $G'$ is supported where the decoder answers.
This gives
\begin{align*}
 \Pp(\text{answer}\mid J')
  &\ge (q/M)^d\,\E_0\left[G'B\prod_{i\in D'} V_i'\right]\\
  &\ge (q/M)^d\left(1-O_{k,q}\Big(D_0+\sum_i S_i'\Big)
                                      -O_M(1/C)\right)
\end{align*}
by \eqref{eq:truncproduct}, since the product with $B$ is
at most $2^k$.

Finally, multiply the bounds for the different patterns by
their probabilities and the cost $u-1/q$. Here $d\ge2$, so
the losses in $\sum_i S_i'$ are of order at most $M^{-2}$
times this sum. For large enough $M$ they are absorbed by
the positive terms in \eqref{eq:exactone}, since every
single-hit pattern has positive probability. The terms in
$D_0$ cost $O(M^{-1})D_0$ and are absorbed by
$(1-u)(\prod_i\beta_i)D_0$. This proves the upper bound in
\eqref{eq:exact} up to $O_M(1/C)$, with a threshold for
$M$ independent of $C$. Apply the decomposition of
Section~\ref{sub:chunks} and send the piece parameter $C$
to infinity after the arithmetic limit at fixed $M$.
This proves Theorem~\ref{thm:long}.

%% file: spectral.tex
\section{The prime estimates needed for one erasure}\label{sec:spectral}

We turn to the proof of Lemma~\ref{lem:hit}. A prime of size
$Q$ will be used twice, first as a dilation comparing short
intervals and then in an estimate for a Dirichlet polynomial.
The second use involves individual characters of small modulus.
The first also involves large moduli, but only through an average.
We give both estimates here. This makes it possible to say which
extra cancellation would suffice to start the second erasure at $L$.

Throughout the proof of the lemma we assume Dirichlet GRH. Put
$\cQ=\{p:Q\le p<2Q,\ p\text{ prime}\}$, $N=|\cQ|$ and
\[
 D_\psi(t)=\frac1N\sum_{p\in\cQ}\psi(p)(p/Q)^{it}.
\]
A principal character is denoted by $\chi_0$, with its modulus
understood. We use $X$ for an ambient parameter going to infinity.

\subsection{A power saving above the square of the logarithm}

For $\psi\bmod b$, $b,|t|\le X^C$, $2\le Q\le X$, and any subinterval
$I$ of $[Q,2Q]$ we have
\begin{equation}\label{eq:prime}
 \sum_{p\in I}\psi(p)p^{it}
   =\ind_{\psi=\chi_0}\int_I x^{it}\frac{\dd x}{\log x}
       +O_C\big(\sqrt Q\log(2X)\log^2(2Q)\big).
\end{equation}
Here and below absolute endpoints of prime intervals may be
included or omitted. For large $Q$ the main term is
$O(N/(1+|t|))$ by integration by parts.
The distinction between $\log X$ and $\log Q$ in the error
will matter.

For clarity, in the proof of \cite[Section A.20]{Vhex}
move the line to $1/2+1/\log Q$, taking $Q$ large.
For the inducing primitive character the logarithmic derivative
there, at height $v$, is
\[
 \ll \log Q\,\log(2b(2+|v|)).
\]
Indeed the partial fraction expansion in that proof has
$O(\log(2b(2+|v|)))$ zeros within vertical distance one,
and horizontal distance at least $1/\log Q$ by GRH. The term
from the pole for conductor one is bounded on this line.
Smooth the ends of $I$ at distance $\sqrt Q$ and use the
von Mangoldt function in place of primes. Intervals of length
at most $2\sqrt Q$ can be handled by counting integers. The
Mellin transform of the cutoff in the variable $x/Q$ is
\[
 \ll (1+|w|)^{-1}(1+|w|/\sqrt Q)^{-2}
       \quad (w=\Im z,\quad 1/2\le\Re z\le2).
\]
This follows by integrating by parts once and three times.
The pole crossed in moving the line gives the integral for
the principal character with the smoothed weight. On the new
line $Q^{\Re z}=\e\sqrt Q$. Integration of the displayed
majorant against $\log(2b(2+|w-t|))$ costs
$O_C(\log(2X)\log(2Q))$, by splitting at $\sqrt Q$.
The decay also justifies the shift, using the same logarithmic
derivative estimate to its right away from the pole.
Removing the smoothing and prime powers costs
$O(\sqrt Q\log^2(2Q))$. Removing primes dividing $b$ costs
$O(\log(2b))$ in the weighted sum. Partial summation gives
\eqref{eq:prime}.

Consequently if $Q\ge(\log X)^{2+\epsilon}$, $\epsilon>0$ fixed,
\begin{equation}\label{eq:direct}
       |D_\psi(t)|\le\frac{C_1\ind_{\psi=\chi_0}}{1+|t|}
                                    +O_{\epsilon,C}(N^{-\kappa})
\end{equation}
for a fixed $\kappa>0$ and an absolute $C_1$. When using
\eqref{eq:prime} at $t=0$, $b=1$, we can instead take the
ambient parameter to be $Q^3$, regardless of the size of the
original $X$.

\subsection{An optional hypothesis only at large heights}

For $1\le \theta\le2$ we give a sufficient condition
$\slow(\theta)$ for using the boundary $\theta$ in place of
two. We allow omissions since the probability of meeting
an omitted prime will be paid before passing to short intervals.

\begin{defn}\label{def:spectral}
For each fixed $\epsilon>0$, $K>\theta+\epsilon$, $C\ge1$ and
integer $d\ge1$, consider the dyadic intervals $[Q,2Q)$,
$Q$ a power of two, contained in
\[
             [(\log X)^{\theta+\epsilon},(\log X)^K].
\]
Condition $\slow(\theta)$ asks that, after discarding intervals
on which the total sum of $1/p$ over all discarded primes is
$o(1)$, we have for some $\kappa>0$, uniformly for $b\le X^C$,
\begin{equation}\label{eq:vertical}
 \frac1{\varphi(b)}\sum_{\chi\bmod b}
  \sup_{\substack{\exp(Q^{2/5})\le |t|\le X^C\\ b\le |t|^C}}
                           |D_{\chi^d}(t)|^2\ll N^{-\kappa}.
\end{equation}
An empty supremum is zero. The omissions, exponent and
implied constant may depend on the fixed parameters.
\end{defn}

By \eqref{eq:direct}, $\slow(2)$ follows from GRH. We do not
know $\slow(1)$, even for $b=1$. The size of the exponent
$2/5$ is inessential. Any fixed number between zero and $1/2$
works in the argument below.

\begin{lem}\label{lem:meanpower}
Assume $\slow(\theta)$ and fix the endpoints in
Definition~\ref{def:spectral}. We may choose the retained
dyadic intervals, still with discarded reciprocal mass $o(1)$,
so that for every fixed $C\ge1$ and $d\ge1$ there is a fixed
$\nu>0$ with
\begin{equation}\label{eq:meanpower}
 \frac1{\varphi(b)}\sum_{\chi\bmod b}e_{\chi^d}^2\ll N^{-\nu},
 \quad
 e_\psi=\sup_{|t|\le X^C}
 \left(|D_\psi(t)|-\frac{C_1\ind_{\psi=\chi_0}}{1+|t|}\right)_+
 \qquad (b\le X^C).
\end{equation}
Here $C_1$ is an absolute constant. Each $C,d$ keeps its own
exponent and implied constant.
\end{lem}

\begin{proof}
Take a diagonal choice for \eqref{eq:vertical}. For integers
$C,d\le m$ the union of discarded intervals has total reciprocal
mass at most $1/m$ once $X$ is sufficiently large depending on
$m$. Use these unions with $m$ increasing to infinity sufficiently
slowly. It suffices to show how to recover the missing heights,
allowing a larger fixed $C$ in \eqref{eq:vertical}.

Write $a=\theta+\epsilon>1$, $Z=\exp(Q^{2/5})$ and fix
$0<\omega<\min(1,a-1)$. We first show, without GRH, that for
$Z\le b\le X^C$,
\begin{equation}\label{eq:shortave}
 \frac1{\varphi(b)}\sum_{\chi\bmod b}
        \sup_{|t|\le b^\omega}|D_{\chi^d}(t)|^2
        \le Q^{-(a-1-\omega)/(a(1+\omega))+o(1)}.
\end{equation}
In particular the height may depend on the character.

Put $T=b^\omega$, $j=\fl{\log(bT)/\log(2Q)}$,
$D=(2Q)^j\le bT$. In the expansion
\[
       D_\psi(t)^j=\sum_{n\le D}a_n\psi(n)(n/Q^j)^{it}
\]
the nonnegative coefficients sum to one and
$\sum a_n^2\le j!/N^j$, since any product arises in at most
$j!$ orders. Average the squared modulus over $\psi\bmod b$
and integrate for $|t|\le T+1$. By orthogonality this is a sum
of mean squares over individual unit residue classes. Within
a class the frequencies $\log(n/Q^j)$ are separated by at least
$b/D$. The result is $O((T+D/b)j!/N^j)$. Indeed, on an interval
of length $D/b$ a translated squared sinc majorant with Fourier
support inside $(-b/D,b/D)$ leaves only the diagonal terms.
For the derivative the same estimate holds with an extra factor
$O(j^2)$ since $0\le\log(n/Q^j)\le j\log 2$ on the support.

The supremum squared on a unit interval is bounded by a constant
times the integral there of the squared modulus of the function
and its derivative. Using this at a maximum gives
\[
 \frac1{\varphi(b)}\sum_{\chi\bmod b}
        \sup_{|t|\le T}|D_{\chi^d}(t)|^{2j}
         \ll K_d(b)(1+j)^2 T\, j!/N^j,
 \qquad K_d(b)=\#\{\chi\bmod b:\chi^d=\chi_0\}.
\]
Here $K_d(b)\le(2d)^{\#\{p:p\mid b\}}=b^{o(1)}$ by the
prime power unit groups. We have $j\to\infty$ uniformly,
$\log j\le(\log Q)/a+O_{C,\omega}(1)$ and $\log N\sim\log Q$.
The last upper bound is at most
$b^{\omega-(1+\omega)(1-1/a)+o(1)}$.
H\"older and $j\sim (1+\omega)\log b/\log Q$ give
\eqref{eq:shortave}.

If $b\le Z^{1/\omega}$, handle $|t|\le Z$ by \eqref{eq:prime}
with ambient parameter $Z^{1/\omega}$. This gives a normalized
error $O_\omega(Q^{-1/10}\log^4(2Q))$. If $b>Z^{1/\omega}$,
use \eqref{eq:shortave} up to height $b^\omega$. In either case
the remaining heights satisfy $|t|\ge Z$ and $b\le |t|^{1/\omega}$.
Use \eqref{eq:vertical} with $\max(C,1/\omega)$ rounded up.
\end{proof}

An individual cancellation estimate for all characters down to
height zero, starting just above $\log X$, would in particular
give a prime quadratic nonresidue below $(\log b)^{1+\epsilon}$
for every sufficiently large odd prime $b$. Indeed take $X=b$
and a retained interval between the powers $1+\epsilon/2$ and
$1+\epsilon$ of $\log b$. Such intervals have positive total
reciprocal mass. Estimate \eqref{eq:shortave} avoids this use
of individual estimates. The averaging over characters is possible
because the problem at large modulus will be to bound the number
of edges satisfying a congruence.

%% file: geometry.tex
\section{The geometry when the primes are smaller}\label{sec:geometry}

The method of lifting one prime at a time comes from
Walsh \cite{Walsh}. We use the cluster geometry developed by
Pilatte \cite[Sections 6--8 and Appendix A]{Pilatte} and extended
to prescribed edges, powers and a two-step group by Vojdanovski
\cite[Parts A.V and A.VI]{Vhex}. In the next three sections all
references of the form A.$i$ are to \cite{Vhex}.

Think of $x,y$ as centers of two intervals in units of their
length. The rescaled intervals meet only for certain pairs
$p,q$ of primes. A large correlation puts constraints on the
frequencies attached to their centers. One would like to multiply
the precision of all these constraints by a further prime power.
Each frequency admits many roots. To choose them consistently,
we will certify an edge by a second edge with the same $p,q$.
The issue is how many edges have to be discarded in doing so.

\subsection{Three geometric conclusions}

In this part $p,q$ are prime labels. Let $Y\to\infty$,
$(\log Y)^a\le Q\le Y^{1/3}$ for fixed $a>1$, with $\cQ,N$
as in Section~\ref{sec:spectral}. Assume \eqref{eq:meanpower}
with $Y$ in place of $X$ for every fixed $C,d$ along the
pairs $(Y,Q)$ under consideration. Let $A\subset[Y,2Y)$ be
nonempty and $1$-separated. We are given a symmetric subset
$\cE\subset A^2\times\cQ^2$ of prescribed edges with
\begin{equation}\label{eq:loc}
                  |px-qy|\le Q/10\qquad ((x,y,p,q)\in\cE).
\end{equation}
The reverse edge is $(y,x,q,p)$. For fixed $p,q$ this is a
partial injection in either direction. For $2\le T\le N^c$
write $K$ for a quantity bounded above by a fixed power of $T$,
allowing increases in this power. A lower bound $1/K$ will
likewise denote an inverse polynomial bound. Exponents can
depend on the fixed degrees and dimensions, $a$, and the
constants in the spectral estimates. The positive exponent
$c$ is taken sufficiently small after these choices.

\begin{prop}[A smaller prime range in Theorems A.13, A.14 and A.17]
\label{prop:geometry}
The following conclusions hold, using only prescribed edges.
In (i) and (ii) assume $|\cE|\ge |A|N^2/T$. A retained set of
vertices carries at least $YN^2/K$ edges with both ends in the set.
\begin{enumerate}
\item[(i)] Let $d\ge1$ be fixed, $H\ge Q^{3d}$, and give each
vertex a frequency $\alpha_x\in\R/\Z$ with
\begin{equation}\label{eq:power}
            \|q^d\alpha_x-p^d\alpha_y\|_{\R/\Z}\le 1/(10H)
\end{equation}
on the edges. On a retained set,
\[
 \alpha_x=\frac{a_x}b+\frac{\tau}{x^d}
           +O\left(\frac{K}{HQ^d}\right)\pmod 1,
 \qquad |\tau|\le\frac{K Y^{d+1}}{HQ^d},
\]
with $a_x,b$ integral and $1\le b\le K$.

\item[(ii)] Let $P_x$ be real polynomials of degree at most $d$.
For $E\ge1$, $h\ge Q^5 E$, let $m_e$ be a nearest integer to
$hx/q$ on each edge. Suppose that for an integer $1\le b_0\le T^{C_0}$
with $C_0$ fixed,
\[
 \left\|[u^i]b_0\big(P_x(q(m_e+u))-P_y(p(m_e+u))\big)\right\|_{\R/\Z}
       \le E(Q/h)^i\qquad(1\le i\le d).
\]
The bracket extracts a coefficient. On a retained set,
\[
 P_x(t)=c_x+R_x(t)+\tau\log(t/(hx))+S_x(t),\qquad
 |\tau|\le K E Y^{d+1}.
\]
Here $c_x$ is real and $bR_x\in\Z[t]$ has degree at most $d$
for one integer $1\le b\le K$. On $|t-hx|\le C'h$ we have
$h^i|S_x^{(i)}(t)|\ll_{C',i}K E$ for every fixed $C'>0$
and integer $i\ge0$. The assertion also allows a choice of
$m_e$ within $O(h/Q)$ of $hx/q$, with fixed implied constant.

\item[(iii)] Suppose $|\cE|\ge YN^2/T$, $Q^{20}\le h\le Y$.
Consider polynomial maps $g_x=(v_x,z_x)$ into
$\R^{d_0}\times\R$ with multiplication
\[
       (v,z)(v',z')=(v+v',z+z'+B(v,v')),
\]
where $B$ is a nonzero integral alternating bilinear form
with coefficients of modulus at most $T$. Suppose
\begin{equation}\label{eq:group}
        g_x(qt)=\epsilon_e(t)g_y(pt)\gamma_e(t)
\end{equation}
on each edge as a polynomial identity. All coordinates have
degree at most $d$, with $d_0,d$ fixed. The coordinates of
$\epsilon_e$ have modulus at most $T$ on $|t-hx/q|\le h/Q$.
Those of $\gamma_e$ have rational coefficients of common
denominator at most $T$ over the edges. Then for one
$0\ne\ell\in\Z^{d_0}$ of norm at most $K$, on at least $Y/K$
vertices we have
\[
                 \ell\cdot v_x(t)=R_x(t)+O(K)
                           \qquad(|t-hx|\le h)
\]
with rational polynomials $R_x$ of degree at most $d$ and
denominators at most $K$.
\end{enumerate}
\end{prop}

Here (ii) follows from (i) exactly as in Section A.19. For
clarity, at current degree $i$, denominator $b_1$ and error
$E_1$ apply (i) to $b_1[t^i]P_x$ with
$H=(h/Q)^i/(10E_1)$. The spare power in $h\ge Q^5 E$ absorbs
the polynomial factors in $E_1/E$. Subtract the rational leading
term, the Taylor polynomial at $hx$ of
$(-1)^{i-1}i\tau h^i b_1^{-1}\log(t/(hx))$, and an error
$O(K E h^{-i})(t-hx)^i$ to cancel the leading coefficient.
The Taylor remainder has the asserted derivative bounds by (i).
The two logarithms differ by a constant after the edge
substitutions, and the new denominator clears the rational
terms. Induct downwards. A fixed number of coordinate
restrictions also costs only polynomial factors.

\subsection{Spectral estimates and a stable subgraph}

Give a vertex mass $1/Y$, writing $\mu$ for this measure, and
give a directed edge mass $1/(YN^2)$. Let $e(S,F)$ denote the
mass of edges from $S$ to $F$. Row and column sums of the
edge operator are at most one. We record the changes to
Sections A.20, A.22--A.24. All small powers of $N$ used here
are fixed independently of $T$.

For multisets $S,F\subset[Y/10,10Y]$ of occupancy at most $J$
per unit interval, give each occurrence a unit residue $a_x$
modulo $b\le Y^C$. If $1/Y\le w\le1$, the count of quadruples
in $S\times F\times\cQ^2$ with
\[
 |px-qy|\le wQ,\quad q^d a_x=p^d a_y\bmod b,\quad (pq,b)=1
\]
divided by $N^2$ is
\begin{equation}\label{eq:mix}
 \ll J\left(N^{-\nu}\sqrt{|S||F|}+
              \frac{K_d(b)}{\varphi(b)}\frac{w|S||F|}{Y}\right)
\end{equation}
for some $\nu>0$. Indeed, in (A.47) majorize the location
constraint in the logarithmic variable by a squared sinc
at scale $w/Y$. Orthogonality bounds the normalized count by
a constant times
\[
 \frac{w}{Y\varphi(b)}
 \sum_{\chi\bmod b}\int_{-Y/w}^{Y/w}
          |S_\chi(t)F_\chi(t)|\,|D_{\ov\chi^d}(t)|^2\dd t,\qquad
 S_\chi(t)=\sum_{x\in S}\chi(a_x)x^{it},
\]
with $F_\chi$ defined in the same way. For each character
separately, the integral without the last square is
$O(JY\sqrt{|S||F|}/w)$ by Cauchy--Schwarz and the separated
frequency estimate (A.48). Thus the error uses only the mean
of $e_{\ov\chi^d}^2$ in \eqref{eq:meanpower}, with exponent
of height at least two. For the main term use trivial bounds
and integrate $(1+|t|)^{-2}$.

At $b=1$ the estimate is individual. The edge kernel
$\mathcal K(x,y)=Y N^{-2}\#\{p,q:(x,y,p,q)\in\cE\}$
of any subgraph satisfies (A.51), in the form
\[
       0\le\mathcal K\le B_*+E_*\quad\text{entrywise},\qquad
       |B_*|\ll1,\qquad \|E_*\|_{\rm op}\le N^{-\nu}
\]
on $L^2(\mu)$, decreasing $\nu>0$ if necessary. The same sinc
majorant has nonnegative spectral density bounded on $[-Y,Y]$
by $C'/(1+|t|)^2+O(N^{-\nu_1})$, with $\nu_1$ from
\eqref{eq:meanpower} for $b=1$. Clip at the first term to get
$B_*$. The remainder has the indicated operator bound by
(A.48), taking $\nu<\nu_1$. In particular
\begin{equation}\label{eq:graphmix}
 e(S,F)\le C_2\mu(S)\mu(F)+N^{-\nu}\sqrt{\mu(S)\mu(F)}
\end{equation}
with $C_2$ fixed, and the original vertex mass is at least
$1/K$ by the density assumption.

We will use the following consequences of Lemma A.15 and
Section A.24. They apply to any initial graph of density
at least $1/K$ relative to $|A|N^2$, after all preliminary
restrictions, including the normalization below.

\begin{itemize}
\item There are vertex sets $U,W,V_0=U\cup W,V_1,\ldots,V_4$
with the $V_i$ nested. Keep the graph on $V_4$. There are
numbers $t_0,t_1,\sigma,\beta\ge1/K$, $t_1\le t_0$, such that
$\mu(U),\mu(W)\ge t_0$. Each vertex of $U$ has degree at least
$t_0 N^2$ into $W$, and conversely. A vertex of
$V_i\setminus V_{i-1}$ has degree at least $t_1 N^2$ into
$V_{i-1}$. Two subsets of $U$ of measures at least $\sigma$
have mass at least $3\beta/4$ of paths of length four between
them. Each path counts $1/(YN^8)$.
\item The choice of $t_0$ precedes that of $\sigma$. We may
take $\sigma$ as small an inverse polynomial as needed given
$t_0$ and the initial comparisons. In particular we take
$C_2\sigma<t_0/8$. The bounds for $t_1,\beta$ may depend on
this choice.
\end{itemize}

To check the change of spectral exponent, put
$\varepsilon_0=N^{-\nu}$ in (A.51)--(A.52). The eigenvalue
cutoff in Lemma A.15 is now $r_0=\varepsilon_0^{1/8}$. In its
trace estimate one uses $\varepsilon_0/r_0^6=o(1)$, and in
the rectangle estimates $r_0^2$ must be small against finitely
many inverse polynomials. Both follow with $c$ small. The
choice of $U$ by pruning from the set of that lemma, and the
four extensions to $V_4$, then have exactly the stated costs.

Write $\rho=1-1/a$. Over the entire argument we allow
\emph{external} deletions of symmetric collections of edges of
total mass $O(N^{-\rho/2})$. After each deletion prune vertices
one by one when a required degree falls below half its threshold.
For every prefix of the pruning, the total mass $u$ of vertices
pruned satisfies
\[
          (t_1/2)u\le O(N^{-\rho/2})+C_2u^2+N^{-\nu}u .
\]
Indeed count the lost edges into the original prescribed sets
at the moment a vertex is pruned. Apart from external deletions
their other ends have already been pruned. Apply
\eqref{eq:graphmix} on the initial graph. As the increments are
$1/Y$, $u$ cannot cross $t_1/(8C_2)$ for small enough $c$.
Thus $u\ll N^{-\rho/2}/t_1$. The surviving $U,W$ have mass
at least $t_0/2$. The loss in path mass is at most four times
the total mass of missing edges, at most
$4(O(N^{-\rho/2})+2u)$. We retain the path bound $\beta/2$
on surviving subsets of $U$ of measure at least $\sigma$.
In particular one pays for pruning cumulatively.
Hereafter all these sets refer to their surviving portions.

\subsection{What has to be preserved in a lift}\label{sub:inputs}

In (i) we lift from the current $H$ to $r^d H$ by replacing
each $\alpha_x$ by a root $\beta_x$ with $r^d\beta_x=\alpha_x$
in $\R/\Z$, for one $r\in\cQ$. The same edge then has to satisfy
\eqref{eq:power} with this new accuracy.

For (iii) we first prove (i), hence (ii), and apply (ii) to
the horizontal coordinates as in Section A.27. Here are the
normalization and the data used later. If the desired conclusion
fails with sufficiently large polynomial bounds, delete all
vertices satisfying any of the finitely many horizontal
relations at the specified bounds. This costs at most
$YN^2/(2T)$ edges, since there are only polynomially many
vectors $\ell$. We can prescribe the bounds before performing
this deletion. We explain the order of choices at the end of
Section~\ref{sec:return}.

For each horizontal coordinate the edge comparison supplies
the coefficient estimates of (ii) by interpolation at the
scale $h/Q$, after the common denominator is cleared.
Choose the inverse comparisons on reversed edges. Retain the
successive vertex sets of (ii), remove the rational horizontal
polynomials on the right, and apply a group dilation
$(v,z)\mapsto(bv,b^2z)$ to clear denominators. Free constants
can be rounded to integers at bounded cost. Products of right
factors only increase the common denominator polynomially.
The right horizontal polynomials now differ from constants by
$O(K)$ on intervals of length comparable to $h/Q$, since the
two logarithms after substitution differ by a constant.
Their integrality makes them constant. Thus we have
\begin{equation}\label{eq:normal}
 \begin{split}
  \gamma_e(t)&=(c_e,D_e(t)),\quad c_e\in\Z^{d_0},\quad D_e\in\Z[t],\\
  v_x(t)&=W_*Y\log(t/(hx))+O(K),\\
  c_e&=W_*\Delta_e+O(K),\qquad \Delta_e=Y\log(qy/(px)).
 \end{split}
\end{equation}
The estimate for $v_x$ holds on every fixed enlargement of the
interval $|t-hx|\le h$, with the constant allowed to change.
We have $|W_*|\le K Y^d$ by (ii). The lack of a horizontal
relation allows the conditions
\begin{equation}\label{eq:irrational}
 |v\cdot W_*|\ge H_2 \quad(0\ne v\in\Z^{d_0},\ |v|\le H_1)
\end{equation}
at any required polynomial bounds. Indeed the logarithm multiplied
by $Y$ is bounded on the original interval. Any resulting
relation transfers back through the dilation and the removed
rational polynomials. These steps retain at least $YN^2/K$ edges.
We take the stable graph after this normalization.

The central lift is from the condition $D_e\in\Z[Mt]$ on every
edge, initially $M=1$, to $D_e\in\Z[Mrt]$ with a common prime
$r\in\cQ$. One adds $\tau_x\in\Z[Mt]$ to each $z_x$, preserving
$\epsilon_e$ and $c_e$ exactly. A fixed enlarged degree bound
suffices throughout, since the horizontal coordinates stay
fixed. The degree of any rational approximant in the original
conclusion can still be taken at most $d$, by interpolation
and the bound on its denominator.

%% file: lifting.tex
\section{Local clusters with a bounded number of witnesses}\label{sec:lift}

In this section we prove the deletion estimate needed in both
parts of Proposition~\ref{prop:geometry}. It is important that we
are free to choose new clusters at the next lift. Even within
one lift, a single cluster through a point will suffice.

\begin{lem}\label{lem:lift}
On the stable graph, one can perform a scalar lift, or a
central lift after \eqref{eq:normal}, with external deletion
of edge mass at most $K/N$. The exponent in $K$ is independent
of the number of previous lifts.
\end{lem}

\subsection{Comparisons and witnesses}

Work on labelled points $(x,r)\in A\times\cQ$, with position
$rx/Q$. The position intervals used below are the half-open
unit intervals with integral endpoints. At most two points
per prime label lie in such an interval. Points $(x,r),(y,s)$
are \emph{neighbors at radius $C$} if their positions differ
by at most $C$ and they pass the following comparison.

\begin{itemize}
\item In the scalar problem require
$H\|s^d\alpha_x-r^d\alpha_y\|_{\R/\Z}\le C$.
\item In the central problem require a comparison
$g_x(st)=E(t)g_y(rt)(c,D(t))$ with $c$ integral and
$D\in\Z[Mt]$ of the current bounded degree, with coordinates
of the left factor bounded by $C$ on both intervals of radius
$h/Q$ about $hx/s$ and $hy/r$.
\end{itemize}
A cluster means a set of pairwise neighbors at a specified
radius. A cluster of radius $C$ contains $O(1+C)$ points of
any one prime label by position. The prescribed edges give
neighbors at an initial radius bounded by $K$, by interpolation
also on the second interval.

We use the following local facts of Sections A.21 and A.28.
An enlargement from $C$ to $C'$ costs at most a fixed power
of $1+C+T$, and each required count is polynomial in these
parameters. Only a fixed number of enlargements will be made.

\begin{enumerate}
\item Two points with sufficiently many common neighbors
of distinct labels at radius $C$ are neighbors at radius $C'$.
\item Suppose $(x,y,p,q)$ and $(x',y',p,q)$ are edges, and
$(x,r),(x',s)$ are neighbors at radius $C$. For given
$y,y',r,s$ there are only polynomially many possible $p$
for which $(y,r),(y',s)$ fail to be neighbors at radius $C'$.
\end{enumerate}

For the first fact in the scalar case, if the desired frequency
difference is $F$, two common labels $p_1,p_2$ give
$\|p_i^d F\|_{\R/\Z}\ll_d Q^d C/H$. The nearest integers
agree after cross multiplication since $H\ge Q^{3d}$ and
$C$ is polynomially bounded. Coprimality gives the conclusion.
In the second fact the same calculation applies with $p$
as the varying multiplier. In the central case, composing
through a label $p$ and then removing the substitution
$t\mapsto pt$ gives comparisons whose right horizontal
constants differ by polynomially bounded integers. Two
coinciding constants give central polynomials $D_p(t/p)$,
$D_{p'}(t/p')$ differing by a polynomially bounded amount on
an interval of length comparable to $h/Q$. Their positive
degree coefficients must agree, by interpolation and the lower
bound $(pp')^{-i}$ for a nonzero leading discrepancy of degree
$i$. The common coefficients belong to $M^i\Z$ by coprimality.
This is the argument in Section A.28 under ``Comparability
and clusters'', using $h\ge Q^{20}$, also for the three-link
comparison in the second fact. The bounds there apply uniformly
in $M$, even if a label divides $M$.

The following observation explains what we count. Suppose
that some labelled points have been put into disjoint
sufficiently large clusters, and choose $r$ for the lift.
Consider an edge $(x,y,p,q)$ with both $(x,r),(y,r)$ covered.
It can be kept if there is another edge $(x',y',p,q)$ and an
$s\ne r$ such that $(x',s),(y',s)$ belong respectively to
the same two clusters, subject to the exceptions below.
We call this a witness. The choices of roots at $x,y$ must
work for every edge incident to those vertices.

In the scalar case use (A.50) in the unique cluster through
$(x,r)$ to get $r^d\beta_x=\alpha_x$ and
\[
         \|s^d\beta_x-\alpha_{x'}\|_{\R/\Z}
                            \le K/(Q^d H)
\]
for every member $(x',s)$. The two clusters and the witness
edge give
$\|s^d(q^d\beta_x-p^d\beta_y)\|_{\R/\Z}\le K/H$.
Multiplication by $r^d$ instead of $s^d$ gives $1/(10H)$.
Compatibility of the two nearest integers therefore gives
the full precision $1/(10r^d H)$.

In the central case, at each $x$ exclude at most $K$ prime
labels by Section A.28, ``Forbidden labels and comparison of
paths''. The required property is that two comparisons from
$g_x(at)$ to the same map, with bounded left factors and
integral right factors at level $M$, have central right
polynomials differing by a constant if $a$ is a product of
one or two allowed labels at $x$. Indeed conjugation gives
a bounded error between an integral polynomial and
$2B(v_x(at),c_1-c_2)$ for the two horizontal constants.
The vector $c_1-c_2$ is polynomially bounded. For each possible
nonzero linear form obtained this way two coprime bad products
$a$ would give a horizontal obstruction, by comparing the
polynomials after division of the variables by the products.
Here $h\ge Q^{20}$ absorbs both the denominators and the
polynomial losses. Exclude the factors of one bad product
per form. The surviving difference of horizontal constants
lies in the radical of $B$, so the integral polynomial difference
is constant.

Exclude edges for which $q$ at $x$ or $p$ at $y$ is forbidden,
and require $s$ to be allowed at both. Within the cluster through
$(x,r)$ use comparisons from $g_x(st)$ to $g_{x'}(rt)$
with central right polynomial $D_{x,s}$, suppressing $x'$.
One $\tau_x\in\Z[Mt]$ works for every member with $s\ne r$
allowed at $x$, in the sense that
\begin{equation}\label{eq:cong}
              D_{x,s}(t)+\tau_x(st)\in\Z[Mrt].
\end{equation}
To see this, solve for a first $s$ by substituting an inverse
of $s$ modulo $r^{d'}$ in $-D_{x,s}$, where $d'$ bounds the
central degrees. For another member with label $s'$, compare
the direct path with the path through the first member at
argument $ss't$. The comparison between the two members is
evaluated at $rt$, so uniqueness gives
$D_{x,s'}(st)-D_{x,s}(s't)\in\Z[Mrt]$. Add $\tau_x(ss't)$
and cancel the substitution by $s$, using $(s,r)=1$.
Explicitly, write the coefficient of index $i\ge1$ before
substitution as $M^i b_i$ with $b_i\in\Z$. What we know is
$r^i\mid s^i b_i$, so $r^i\mid b_i$, even when $r\mid M$.
There is no condition on the constant coefficient beyond
integrality. This is (A.63), and includes $s'=s$.
Now compare at $x$ with $a=qs$ along the edge and by way of
the witness. The middle link in the second path is evaluated
at $rt$, so
\[
     D_e(st)-D_{x,s}(qt)+D_{y,s}(pt)\in\Z[Mrt].
\]
By \eqref{eq:cong} and cancellation of $s$ this gives
$D_e(t)+\tau_x(qt)-\tau_y(pt)\in\Z[Mrt]$.
Adding the central polynomials $\tau_x,\tau_y$ at the
vertices makes the last expression the new central right
polynomial. Thus the old left factors and horizontal vectors
are preserved. In particular the lifting label need not be
allowed at either endpoint. The uniqueness argument used
$ss'$ or $qs$ at $x$, always a product of allowed labels.
These congruences use only pairwise comparisons inside each
chosen cluster. The sets in the covering argument in Section A.28
can therefore be replaced by our disjoint clusters.

\subsection{Packing clusters using fixed-size subsets}

We give the new counting argument. The following elementary
observation will avoid a sum over scales of cluster sizes.
Fix a position interval. For the next two enlargements let
$l$ neighbors suffice for the common-neighbor rule, now
counting points. Taking twice the larger of the two required
numbers of labels suffices.

\begin{lem}\label{lem:core}
Suppose every subset $U'$ of a finite set in this interval
with $|U'|\ge u_0$ contains a cluster at radius $C$ of size
at least $\delta|U'|$, where $0<\delta\le1$. For any integer
$d_1\ge\max(u_0,2l/\delta)$ one can cover all but fewer than
$d_1/\delta$ points by at most $2/\delta$ disjoint clusters
of size at least $d_1$ at the twice enlarged radius.
\end{lem}
\begin{proof}
While at least $d_1/\delta$ points remain, take a cluster of
$d_1$ remaining points at radius $C$ as a core. Remove the
core together with every remaining point having at least $l$
neighbors in the core at radius $C$. Each point so added is
a neighbor of every core point at the next radius. Indeed,
for a core point to which it was not already joined, all $l$
neighbors are common neighbors. Two added points then have
the entire core in common at the enlarged radius.

For $j$ such cores their union contains a cluster at the
original radius of size at least $\delta j d_1$. Its intersection
with the last core it meets has size at most $d_1$. A point
in that intersection has fewer than $l$ neighbors in each
previous core, or it would already have been removed.
Thus $\delta j d_1\le d_1+(j-1)l$, proving $j\le2/\delta$.
\end{proof}

\subsect{A single round}
Suppose we have disjoint clusters of polynomially bounded
radius such that each position interval meets at most $J\le K$
clusters. Fix $0<\gamma<1$ with $\gamma^{-1}\le K$. Call
an uncovered point $(y,r)$ a candidate if at least $\gamma N^2$
edges $(x,y,p,q)$ have $(x,r)$ already covered. In this
definition only clusters from before the round are used.

\begin{lem}\label{lem:round}
One can add disjoint clusters of polynomially bounded radius
so that in every position interval both the number of new
clusters meeting it and the number of candidates still uncovered
are polynomially bounded. The new clusters can be required
to have size at least any prescribed polynomial bound.
\end{lem}

\begin{proof}
Fix one such interval and any nonempty subset $U'$ of the
candidates in it. Write $u=|U'|$. Associate to an incoming
edge counted in the definition the triple consisting of the
old cluster of $(x,r)$ and $p,q$. A given triple occurs at
most once for each target $(y,r)$, by the partial injection.
There are at most $D N^2$ triples with $1\le D\ll J$. Indeed
\[
             |rx/Q-(q/p)ry/Q|\le1/5
\]
by \eqref{eq:loc}, so for fixed $p,q$ only boundedly many
position intervals are possible at the source.

Let $m_b$ be the number of targets in $U'$ receiving triple
$b$. Cauchy--Schwarz gives
\[
   \gamma uN^2\le\sum_b m_b\le uN^2,\qquad
   \sum_b m_b^2\ge\lambda u^2 N^2,\qquad \lambda=\gamma^2/D .
\]
Two targets failing the comparison at the first enlarged
radius have at most $K N$ triples in common. Indeed their
sources for a common triple lie in one old cluster, so the
second local fact allows at most $K$ choices of $p$. Once
$p,q$ are fixed the two sources and their possible common
cluster are unique. Thus the total number of failed ordered
pairs counted with their common triples is at most $K u^2 N$.

The terms with $m_b<\lambda u/2$ account for at most half
the lower bound for the sum of squares. If $c$ is small,
some triple therefore has $m=m_b\ge\lambda u/2$ and at most
$m^2/100$ failed ordered pairs of distinct targets. For $u$
larger than a polynomial threshold, at least half its targets
each have more than $3m/4$ neighbors among these $m$ points.
Any two such targets have more than $m/2$ common neighbors.
The first local fact supplies a cluster of size at least
$\lambda u/4$ at the second enlarged radius.

Apply Lemma~\ref{lem:core} at this radius with
$\delta=\lambda/4$. We may increase $d_1$ as required to
choose roots. Four fixed radius enlargements suffice for
the entire round. New clusters are confined to the individual
position intervals, so the constructions do not interfere.
\end{proof}

\subsection{Starting and propagating the cover}

We now arrange that many prime labels have very few uncovered
points. Start with $U$ in the stable graph and join $(x,p)$
to $(y,q)$ for each prescribed edge. The number of two-edge
walks with middle point above $U$ is at least
$t_0^3 YN^3/8$, by Cauchy--Schwarz on the labels at a middle
vertex. Any one middle point supports at most $N^2$ walks.
There are $O(YN^2)$ ordered endpoint pairs by position.
The walks with equal endpoint labels number $O(YN^2)$ by
separation and uniqueness for a fixed label.

For fixed endpoints of distinct labels the possible middle
points form one cluster in the scalar case. In the central
case they split into at most $J_0\le K$ clusters. This is
the initial construction in Section A.28. Group walks by
the sum of their oriented right horizontal constants. Upon
composing and removing the middle label over the reals, each
sum differs by $O(K)$ from a fixed horizontal difference at
the endpoints. For two equal sums, comparison between the
middle points via either endpoint gives the same horizontal
constant. The two distinct endpoint labels then give the
level $M$ comparison by the coprimality argument above.
Take $J_0=1$ in the scalar case. These initial bounds precede
the choice of $\sigma$.

In $U\times\cQ$ extract disjoint clusters of size at least
$\sigma N$ at the resulting radius until this is impossible.
With middle point uncovered there remain
$O(YN^2+J_0\sigma YN^3)$ walks. Taking
$\sigma$ sufficiently small compared with $t_0^4/(1+J_0)$
shows that $\gg t_0^3 YN$ points have been covered.
At least $\alpha N$ labels $r$, with $\alpha\gg t_0^3$,
therefore have at least $2\sigma Y$ covered vertices in $U$.
Each position interval meets only polynomially many clusters,
by their minimum size, disjointness and polynomial diameter.

Fix $\gamma$ with $\gamma^{-1}\le K$ and
$\gamma<\min(\beta/100,t_0/8,t_1/8)$. Perform
$4+(\lceil2/\nu\rceil+2)+4$ rounds of Lemma~\ref{lem:round},
retaining all labels throughout. The $\nu$ here is that of
\eqref{eq:graphmix}. There are $O(Y)$ position intervals.
Summing immediately after each round, at most $K Y$ candidates
in total have been left uncovered. Thus at least $\alpha N/2$
of the initial labels above have, in \emph{each} round,
measure at most $E_0=K/N$ of candidates left uncovered,
by increasing $K$.

Fix one of these labels $r$. In one round the mass of edges
from vertices covered before it to vertices still uncovered
after it is at most $2\gamma+E_0$. Use the definition of a
candidate for one part and the column sum bound for the other.
After four rounds fewer than $\sigma Y$ vertices of $U$
remain uncovered at label $r$. Otherwise the paths from the
initial covered vertices in $U$ to those still uncovered in
$U$ have mass at least $\beta/2$. Each path crosses from
covered to uncovered at some corresponding step. By the row
and column bounds their mass is at most $4(2\gamma+E_0)$,
a contradiction.

Let $u$ be the uncovered mass in $U$ before the next round
and $v$ the mass of uncovered noncandidates in $W$. These
noncandidates have degree at least $(t_0/2-\gamma)N^2$
into the uncovered part of $U$. Thus
\[
     (t_0/2-\gamma)v\le C_2 u v+N^{-\nu}\sqrt{uv},
     \qquad v\le 16t_0^{-2}N^{-2\nu}u .
\]
After the round the uncovered mass in $W$ is at most
$v+E_0<\sigma$ for sufficiently small $c$. Iterate with
$U,W$ interchanged. Since $16t_0^{-2}N^{-2\nu}\le N^{-\nu}$,
after $\lceil2/\nu\rceil+2$ alternating rounds both uncovered
masses are at most $K/N$. Four final rounds give the same
bound throughout $V_4$. At each step the new uncovered
noncandidates have degree at least $t_1N^2/4$ into the
previous uncovered set, so the column sum bound suffices.

\subsection{Counting edges without a witness}

We finish Lemma~\ref{lem:lift}. There are at most $KY$ clusters.
For a given cluster and fixed $p,q$, all its possible targets
have positions in an interval of length at most $K$ by
\eqref{eq:loc}. They meet at most $K$ clusters. Group the
incidences $((x,r),(y,r),p,q)$ covered at both ends according
to their two clusters and $p,q$. There are at most $KYN^2$
groups. In any sufficiently large group every incidence finds
a witness with another label $s$ allowed at both ends. Indeed,
a label occurs at most polynomially many times in the group,
and there are at most polynomially many forbidden labels.
Thus small groups have at most $KYN^2$ incidences altogether.

Average over the at least $\alpha N/2$ labels just obtained.
For one of them, the edges in small groups have mass at most
$K/N$. Those with an uncovered end cost at most $K/N$ for
this label. The exclusions on $p,q$ at the endpoints cost
at most $K/N$ by the partial injection. Delete also the
reversed edges if necessary. The witnesses may use any old
edge, since the comparisons needed there are at the old level.
Choose roots using the unique cluster of each covered point
at this label. Uncovered vertices can be assigned arbitrary
roots or zero central corrections. This proves the lemma.
\hfill$\square$

%% file: return.tex
\section{Returning from the lifted graph}\label{sec:return}

We finish the proof of Proposition~\ref{prop:geometry}. The
comparisons in the last stage of Vojdanovski's argument involve
both rational and real errors. We detail the parameter changes,
since the original lengths and powers of $N$ would impose a
larger lower bound on $Q$.

\subsection{Lengths and products}

We have $\log Y\le N^{1/a+o(1)}$. Use $\lceil\log Y\rceil$
lifts. By Lemma~\ref{lem:lift} the total external cost is
$O(N^{-\rho/2})$ with $\rho=1-1/a$, by taking $c$ small enough.
At each lift, the graph used in the proof is the current
pruned graph, with the same degree and path thresholds.
Clusters are constructed afresh. The degree, radii needed
at the start, and smooth factors in the central problem have
uniform bounds. This justifies the induction with the pruning
estimate of Section~\ref{sec:geometry}. The product $M$ of
the lifting primes exceeds every fixed power of $Y$.

Every surviving vertex starts a closed walk whose two products
of prime labels differ and are $\le Y^{O_a(1)}$. Indeed put
\[
       l=\left\lceil\frac{2}{\rho}\frac{\log Y}{\log N}\right\rceil .
\]
Walk $l$ steps without using any prime on both sides of the
edge labels. At most $(2l+1)N=o(t_1N^2)$ choices are ruled out
at each step since $\log l\le(1/a+o(1))\log N$ and we can
take $t_1\ge N^{-\rho/4}$. Furthermore
\[
 \frac{\log((Y+1)(l!)^2)}{l\log N}
   \le \rho/2+2/a+o(1)
    =2-3\rho/2+o(1)
    <\frac{\log((t_1 N^2/4)^l)}{l\log N}.
\]
Given the ordered labels the walk is unique. As the two
products on each walk are coprime, any particular ratio
occurs at most $(l!)^2$ times. Two walks to the same endpoint
thus have different ratios. Close up by reversing one of
them. The products are bounded by $(2Q)^{2l}\le Y^{O_a(1)}$.

\subsection{Scalar frequencies}

At the last scale $H_*=M^d H$ the frequency $\alpha_x^*$
satisfies $M^d\alpha_x^*=\alpha_x$. The closed walk, by
telescoping \eqref{eq:power}, gives for distinct products $R,S$
\[
              \|(R^d-S^d)\alpha_x^*\|_{\R/\Z}
                            \le 2l(2Q)^{2ld}/H_* .
\]
Thus $\alpha_x^*=a_x/b_x+\rho_x$ modulo one, in lowest terms
with $b_x\le Y^{O_{a,d}(1)}$, $|\rho_x|\le Y^{O_{a,d}(1)}/H_*$.
Since $M$ exceeds all such powers,
\begin{equation}\label{eq:return}
       q^d a_x/b_x=p^d a_y/b_y\pmod1,\qquad
       |q^d\rho_x-p^d\rho_y|\le1/(10H_*)
\end{equation}
on every surviving edge.

Let $b=\max b_x$. Temporarily discard edges having a label
dividing $b$ at cost $O_{a,d}(N\log Y)=o(t_1N^2)$ per vertex.
On the component of a vertex with denominator $b$ all
denominators equal $b$, since \eqref{eq:return} forces
$b\mid b_y$ if $b_x=b$. By \eqref{eq:mix} with $w=1$,
\[
             t_1\ll N^{-\nu}+K_d(b)/\varphi(b)
                      \ll_d N^{-\nu}+b^{-1/2}.
\]
Thus $b\le K<Q$. Returning to the entire final graph, the
denominators agree at the ends of each edge.

For completeness, put $u_x=(x/Y)^d\rho_x$ and
$D_0=1/(H_*Q^d)$. Along an edge we have
\[
         u_y=(qy/(px))^d u_x+O_d(D_0)
                =(1+O_d(1/Y))u_x+O_d(D_0).
\]
The same holds on walks of length at most four. If $u$ is
a median on $U$, all but at most $2\sigma Y$ vertices of $U$
satisfy $|u_x-u|\ll_d D_0+|u|/Y$. Otherwise, use the path
bound from the relevant tail to the other side of the median,
and the positivity of the multiplier. The same estimate with
an enlarged constant holds at their neighbors. Keep one common
denominator on at least a fraction $1/b$ of the good vertices
and include their neighbors. This retains at least $YN^2/K$
edges by the degree bound.

We claim $|u|\le K YD_0$. If $|u|$ is greater than a large
constant times $YD_0$, the real numbers
$v_x=Y(\rho_x/u)^{1/d}=Y^2/x+O_d(1)$ exist with the positive
root and have bounded occupancy in unit intervals.
By \eqref{eq:return}, $|qv_x-pv_y|\ll_d QYD_0/|u|$.
Use \eqref{eq:mix} without congruence, with the labels reversed
and $w=\max(1/Y,C_dYD_0/|u|)$ for a suitable $C_d$.
It gives $1/K\ll N^{-\nu}+1/Y+YD_0/|u|$, proving the claim.
Now $\rho_x=uY^d/x^d+O_d(K D_0)$. Multiply back by $M^d$
to obtain (i). This also finishes (ii) by the deduction
in Section~\ref{sec:geometry}.

\subsection{The central comparison}

After \eqref{eq:normal}, apply exactly the same length and
pruning choices in the central problem. We check the remaining
uses of the prime range in Sections A.29--A.31.

\subsect{Rational terms}
Let $a_{xi}=[t^i]z_x$ in the final coordinates. In positive
degrees \eqref{eq:group} gives
\[
             q^i a_{xi}-p^i a_{yi}\in M^i\Z+O(Y^{O(1)}).
\]
This is (A.64). The error bounds follow by interpolation of
the smooth factors and horizontal coordinates and $h\le Y$.
The closed walk yields
$(R^i-S^i)a_{xi}\in M^i\Z+O(Y^{O(1)})$ with the same type
of bound. Thus one can write
$z_x(t)=\sum_{i\ge1}r_{xi}(Mt)^i+\beta_x(t)$, with
$r_{xi}$ rational of denominator at most $Y^{O(1)}$ and
all nonconstant coefficients of $\beta_x$ bounded by $Y^{O(1)}$.
The rational terms match the positive degree coefficients of
$D_e$ exactly, by division by $M^i$ and the denominator bounds.
Remove these terms, preserving the left factors and $c_e$.

\subsect{Displacements}
Use the real differential equation of Section A.30, with
$u=Y\log(t/(hx))$. Straightening the horizontal coordinate
to $W_*u$ by a bounded left factor gives the central equation
(A.65) and its derivatives (A.66). This step uses the fixed
degree and uniform bounds on the left factors, with no prime
estimate. The compactness argument there applies to the same
space of exponential polynomials. For the flattening argument
of Section A.31 the needed count (A.68) is \eqref{eq:mix}
with $b=1$, after rescaling one set of positions by
$\exp(O(1/Y))$. For displacement length $w$ the location
tolerance is $O(wQ)$, so the count is unchanged up to constants.
One may use the bound at $w=1$ for a bounded number of pieces
when the tolerance exceeds $Q$. We recall why there is no cost proportional to the number
of scales in this application. The second derivatives of
the corrected central coordinates are compared up to translation
in (A.66). Bin their derivative norms in dyadic scales above
the polynomial threshold in Section A.31. Adjacent norms
there are comparable. At each such scale, (A.67) localizes
displacements to length $O(\delta)$ for each pair of classes
at precision $\delta$. Each vertex is counted on only a bounded
number of scales. There are $\delta^{-O(1)}$ possible opposite
classes for each class, including the constraint on the
integer parts. Hence the total edge mass on these scales is
\[
          O(\delta)+O(\delta^{-O(1)}N^{-\nu}).
\]
Indeed the main term in \eqref{eq:mix} sums by the bounded
multiplicity, and in the error one bounds the geometric mean
of two class sizes by their arithmetic mean. Choose $\delta$
an inverse polynomial sufficiently small compared with the
edge mass. On the remaining scales each of the two binning
steps in Section A.31 has boundedly many opposite bins per
bin. Bins with fewer than $\delta'Y$ points cost
$O(\delta'+N^{-\nu})$ by the same calculation at $w=1$.
Taking $\delta'$ small at each step leaves only polynomially
many bins to choose from, and yields mass at least $1/K$ of
edges satisfying (A.69).
In the notation of that formula, for real marks $|b_x|\le K$,
a real $a_0$ and a linear form $\ell_0$ with
$\max(|a_0|,\|\ell_0\|)=1$, these edges satisfy
\[
 \exists v,\quad |v|\le K,\quad v\equiv-W_*\Delta_e\bmod\Z^{d_0},
 \quad |b_x-b_y+a_0\Delta_e-\ell_0(v)|\ll K/D_* .
\]
The parameter $D_*$ is at least $\|2B(W_*,\cdot)\|$, so by
\eqref{eq:irrational} it can be made larger than any required
polynomial, using a nonzero integer row of $B$.

For the last count (A.70), take the same squared sinc and
Fej\'er majorants for displacement and torus boxes with
smoothing parameter $\xi$, an inverse polynomial. The square
of the prime average has frequency
$s=2\pi Y(t+k\cdot W_*)$, with $|t|,|k|\ll 1/\xi$. For
$k\ne0$ take the bounds in \eqref{eq:irrational} large enough
that $Y\ll |s|\le Y^{O(1)}$. Now \eqref{eq:meanpower} with
$b=1$ gives $O(N^{-\nu})$ in place of $O(N^{-2/3})$ in that
proof. For $k=0$ keep the main term $O((1+|s|)^{-2})$
as well. On any unit interval of $t$ the product of the two
position sums divided by $Y$ has bounded absolute integral by
(A.48), uniformly in the translation. Thus the total error from
the prime estimates is $O(\xi^{-d_0-1}N^{-\nu})=O(\xi)$
for $c$ small. The main term for a box is bounded by a
constant times the product of the two mark masses, displacement
length and torus volume, up to $O(\xi)$.

Partition the marks and the displacement and torus coordinates
at mesh $\zeta_0$ of inverse polynomial size. With
$D_*\gg K/\zeta_0$, for each pair of mark bins the boxes
meeting the displayed constraint have total displacement and
torus volume $O((1+K)^{d_0}\zeta_0)$. Indeed lift the torus
to its unit cube. There are $O((1+K)^{d_0})$ possible integral
translates in $v$, each giving a slab of thickness
$O_{d_0}(\zeta_0)$. Summing the main terms over the mark bins
costs the same order. First make this smaller than half the
retained edge mass, then take $\xi$ small enough for all the
box errors together. This contradiction proves (iii).

\subsect{Order of choices}
The polynomial height and modulus ranges in
\eqref{eq:meanpower} can be fixed before choosing the
saving. Indeed the rational denominators in the scalar
problem are bounded using $a,d$ and the walk length alone.
The displacement frequencies use $|W_*|\le K Y^d$ with
all fixed powers of $T$ absorbable in one further power of
$Y$ by decreasing $c$. Next fix the spectral savings, the
number of rounds, and the polynomial bounds at each of the
finitely many radii. The thresholds for horizontal exclusions
can now cover the comparisons, the forbidden labels and the
last boxes. They do not enter the bounds on the new left
factors or the initial density. Finally decrease $c$ to
absorb all polynomial losses, including those in (ii) and its
fixed number of applications. This completes
Proposition~\ref{prop:geometry}.

%% file: residual.tex
\section{Assigning a divisibility event to its primes}\label{sec:residual}

Return to Lemma~\ref{lem:hit} with $L=\log X$ and $R=\log L$.
The problem is local to one form. At this stage the other
sites need not be multiplicative. We recall the passage from
one sequence to many and then prepare a sequence for which its
hypothesis can be proved.

\subsection{Distinct shifts as a sufficient test}

Consider an array $u=u_X\colon\N\to\D$ admitting fixed
dilations as in \eqref{eq:dil}. Its distinct-shift condition
is that
\begin{equation}\label{eq:shifts}
 \frac1X\sum_{\substack{aX<n\le bX\\ n\equiv v\bmod m}}
         \prod_{j=1}^l \conj^{e_j}u(n+h_j)=o(1)
\end{equation}
for every fixed $0\le a<b<\infty$, fixed residue class,
$l\ge1$, distinct integers $h_j$ and $e_j\in\{0,1\}$.
Here $\conj$ denotes conjugation. Nonpositive arguments may
be omitted. The sampling result \cite[Proposition 2.2]{Pouly2026Elliott}
says that if $u$ has both properties, a single factor $u(L_0(n))$
makes the average in Lemma~\ref{lem:hit} negligible in the
presence of the other factors with fixed dilations. In fact only
the root of $L_0$ has to differ from all the other roots.
This result uses the moments at arbitrary fixed orders, with
no rate in \eqref{eq:shifts}. The cited statement uses a
subinterval of a dyadic interval. To use any subinterval of
$[1,CX]$, discard $n\le\epsilon X$ at cost $O(\epsilon)$
and cover the rest by finitely many dyadic intervals with
bases $c'X$ for fixed $c'>0$. With the same arrays,
\eqref{eq:shifts} at each such base follows by rescaling
$a,b$, and the fixed dilation identities persist. Convert
back to normalization $1/X$ and let $\epsilon$ decrease
to zero. Arrays bounded by fixed constants are allowed after
division by those constants.

Write $\cD$ for the primes erased at the distinguished site.
For now assume
\[
     \{p:p\le L^\alpha\}\subset\cD\subset\{p:p\le L^K\},
                 \qquad 0<\alpha\le1,\qquad K>2
\]
with $\alpha,K$ fixed. In this and the last two sections $K$
again denotes a fixed upper exponent. Let $S(n)$ be the
part supported on $\cD$ and $E(n)=n/S(n)$. The marked primes
are some of the primes in $\cD$. We start with all primes
in a fixed finite union of bands
\[
               (L^{B_i},L^{A_i}],\qquad
              \theta<B_i<A_i\le K
\]
contained in $\cD$, under $\slow(\theta)$ and GRH.
We allow arbitrary additional erased primes within the stated
range. A bounded number of boundary primes is harmless.
The mark $H(n)$ is one if any marked prime divides $n$ and
zero otherwise. This use of $H$ for a function is separate
from its use for a length.

Use only complete dyadic intervals in these bands, retained
as in Lemma~\ref{lem:meanpower} with a fixed margin
$\epsilon<\min_i(B_i-\theta)$. Call their union on the primes
$\cQ_0$. The omitted reciprocal mass is $o(1)$, by that lemma
and Mertens' theorem at the ends. Changing $H$ to the mark
of $\cQ_0$ costs $o(1)$ in mean on $[1,CX]$, also after
composition with a fixed positive-slope form by injectivity.
We change only the mark, keeping the entire erasure $\cD$.
These omissions are made in the original averages, before
any change of length or any multiplication by divisor counts.

\subsection{Subtracting a function of the size}

At this site write $s$ for a fixed number of modulus one,
$\xi(n)=s^{\Omega(n)}$ and $F(n)=\xi(S(n))B(E(n))$ with
$|B|\le1$. The irregularity of $B$ prevents direct use of
an integral on the real variable. Partition the logarithmic
axis into half-open cells $[j\Delta,(j+1)\Delta)$,
$\Delta=L^{-1/4}$. On each cell set $b$ equal to the arithmetic
mean of $B(e)$ over the positive integers $e$ with $\log e$
there and no prime factor in $\cD$. Put $b=0$ on empty cells.
Define
\[
             G(n)=\xi(S(n))b(\log E(n)),\qquad r(n)=(F(n)-G(n))/2 .
\]
For $|\log(x/X)|\le C_0 R^2$ and any $|a(d)|\le1$ we have
\begin{equation}\label{eq:smallfreq}
     \sup_{|t|\le L^{1/16}}
       \left|\frac1x\sum_{n\le x}r(n)a(S(n))n^{it}\right|
                         \ll_{C_0,K} L^{-3/16}.
\end{equation}
Indeed, write $n=de$ with $d=S(n)$. In each full cell the
unweighted discrepancy sums to zero, so the phase costs
$O(|t|\Delta)$ per entry. The last cell costs
$O(\Delta x/d+1)$ entries for each $d$. The reciprocal sum
of all allowed $d$ is $O_K(R)$ by Mertens. The number up to
$x$ divided by $x$ is
\[
         \ll_K R\exp(-\log x/(KR)).
\]
For this last bound use Rankin's trick at $1-1/(KR)$.
The Euler product up to $L^K$ increases from its value at
one by a factor $O(1)$, since
$\sum_{p\le L^K}(\log p)/p\ll KR$. This proves
\eqref{eq:smallfreq}. In particular it holds for the
multipliers below, irrespective of the size of the reciprocal
mass of the marking band.

\subsection{An exact convolution}

The expected number of marked prime divisors need not be
large. Approximating its normalized count by one would lose
the event we are studying. Put
\[
    A(n)=\sum_{q\in\cQ_0}v_q(n),\qquad
    A_1(n)=\sum_{q\in\cQ_0}\ind_{q\mid n},\qquad H_0=A_1/A
\]
with $0/0=0$. Here $q$ is again a prime label. We have
$0\le H_0\le1$, and $H-H_0$ vanishes except on multiples of
$q^2$ for some $q\in\cQ_0$. Their mean density is at most
$\sum_{q\in\cQ_0}q^{-2}=o(1)$ up to a fixed constant, including
at a fixed affine form. Define
\[
                       z(n)=\frac{r(n)}{1+A(n)},\qquad f=H_0 r .
\]
Our starting identity is
\begin{equation}\label{eq:sharing}
                  f(n)=\sum_{\substack{q\in\cQ_0\\ q\mid n}}s\,z(n/q).
\end{equation}
For each such $q$, we have $1+A(n/q)=A(n)$ and
$r(n)=s\,r(n/q)$, even if $q\mid n/q$. Thus the function
of the cofactor in \eqref{eq:sharing} is independent of
the extracted prime. Also $f(pm)=s f(m)$ and $z(pm)=s z(m)$
for all $p\le L^\alpha$ and all $m$. Both $f$ and $z$ have
modulus at most one. The coefficient $z$ has
\eqref{eq:smallfreq} with the denominator already included.

We will prove \eqref{eq:shifts} for $f$. This requires changes to
the proof in \cite[Sections 10--11]{Pouly2026Elliott}. The available
initial prime dilations go up to a power of $\log X$, whereas
Proposition 2.1 there assumes dilations through $\exp((\log X)^\gamma)$
for some fixed $\gamma>0$. Also \eqref{eq:smallfreq} only controls
low frequencies. Identity \eqref{eq:sharing}, saved for the
last length of the iteration, will supply the missing estimate.

%% file: local.tex
\section{Local cancellation with one extracted prime}\label{sec:local}

For this section write E for \cite{Pouly2026Elliott} and V for
\cite{Vhex}. We need the following local estimate at unchanged
arithmetic data even when the base point moves.

\begin{prop}\label{prop:local}
Let $Y>0$ satisfy $|\log(Y/X)|\le C R$ with $C$ fixed.
For integers $h_0\to\infty$, $h_0\le Y$, we have
\begin{equation}\label{eq:nil}
 \frac1Y\sum_{Y\le u<2Y}\sup_{I,\Psi}
      \left|\frac1{h_0}\sum_{n\in I} f(n)\Psi(n)\right|=o(1).
\end{equation}
Here $I$ ranges over subintervals of $[u,u+h_0)$ and $\Psi$
over polynomial nilsequences of any fixed bounded complexity.
\end{prop}

We use the convention of V, Section A.1. A nilsequence is
$F(g(n)\Gamma)$ on a connected simply connected nilpotent group
with cocompact lattice, connected rational filtration
$G=G_0=G_1\supset\cdots\supset G_{d+1}=\{1\}$,
$[G_i,G_j]\subset G_{i+j}$, and polynomial sequence $g$
for this filtration. Use adapted Mal'cev bases, $|F|\le1$,
and bounds on dimension, degree, rationality and Lipschitz
constant. The tests can vary with $u$. At any fixed accuracy
a finite list of group models and observables suffices by
rationality and compactness as in V, Section A.16. No
discretization of the polynomial orbits is imposed here.

The proof has two parts. We first prove an estimate for much
longer blocks carrying divisor counts. We then connect the
original length to that estimate. The primes used for length
changes will all lie below $L^\alpha$. Only on reaching the
final length do we use \eqref{eq:sharing}.

\subsection{A terminal estimate}

Let $[Q,2Q)$ be a retained interval in $\cQ_0$ with primes
$\cQ$. Let $\cP$ be any set of primes in $[P,2P)$ with
\[
      L^\delta\le P,\quad 2P\le L^{\alpha/2},\qquad
      V_P=\sum_{p\in\cP}1/p\ge R^{-5},\qquad V_Q=\sum_{q\in\cQ}1/q
\]
for some fixed $\delta>0$. We use ordered tuples, with
repetitions, in
\[
 \nu_j(n)=V_P^{-j}\sum_{p_1,\ldots,p_j\in\cP}
                 \ind_{p_1\cdots p_j\mid n},\qquad
 W_Q(n)=V_Q^{-1}\sum_{\substack{q\in\cQ\\q\mid n}}1 .
\]
Here $j\ge0$ is fixed and $\nu_0=1$. Write $\nu=\nu_j$.

\begin{lem}\label{lem:terminal}
For $|\log(Z/X)|\le C R^2$, $Q^{20}\le h\le\exp(C R^2)$, put
\[
             f_Q(n)=\frac{\nu(n)}{V_Q}
                    \sum_{\substack{q\in\cQ\\q\mid n}}s\,z(n/q).
\]
For fixed dimension and degree bounds there is an $\eta>0$ such
that, with $T=P^\eta$,
\begin{equation}\label{eq:terminal}
 \frac1{Zh}\sum_{Z\le u<2Z}\sup_{I,\psi,\Psi}
     \left|\sum_{n\in I} f_Q(n)\psi(n)\Psi(n)\right|\ll T^{-1}.
\end{equation}
Here $I\subset[u,u+h)$ is an interval, $|\psi|\le1$ has period
at most $T$, and the nilsequences are as in V, Theorem A.16,
allowing rationality and Lipschitz constant at most $T$ and
bounded ordinary degree in logarithmic coordinates.
The exponent may also depend on the fixed parameters of our
prime ranges and spectral estimates, $C$ and $j$.
\end{lem}

\begin{proof}
We give the modifications of E, Lemma 10.2, and V,
Sections A.32--A.34. In particular the last factor of $f_Q$ is
an actual convolution. There is no extraction identity for
$z(qm)$ available at the large prime $q$.

\subsect{Positive weights}
The required majorant is $\nu W_Q$. We verify that V,
(A.72)--(A.73), still hold for $\nu,W_Q,\nu W_Q$.
The condition $Q\ge(\log Z)^3$ in V, (A.71), can fail.
Here the prime ranges are disjoint, all labels are at least
$P$, $V_Q\gg_K R^{-1}$ and the number of prime slots in a
moment is bounded. For centers between $Z^{1/2}$ and $Z^2$
the mean of any fixed product of distinct translates of
one of these weights, on an interval of comparable length,
equals $1+O(P^{-1+o(1)})$. Shifts of modulus up to
$\exp(2(\log\log Z)^3)$ are allowed. With repeated shifts
the upper bound is $P^{o(1)}$.

Indeed, count each consistent division pattern with its
reciprocal least common multiple, with total rounding error
$Z^{-1/2+o(1)}$ since all moduli and the number of choices
are $\exp(O(R))$. With all labels distinct the sum is one
up to the collision probability in independent sampling by
normalized reciprocal prime weights, $O_j(R^5/P)$ for a fixed
number of factors. A repetition within a tuple costs at most
$\sum_{p\ge P}p^{-2}\ll1/P$ before normalization. A label
shared by distinct shifts divides their difference and costs
$O(R^3/P)$. Other label sums are bounded, with all normalizations
costing only powers of $R$. This proves the moment assertions.

For a length $P\le b'\le\exp((\log\log Z)^3)$ the centered
weights on the sliding blocks, extended by zero to cyclic
groups of size $10l\lceil b'\rceil$, therefore have mean
$2^l$-th power of the $U^l$ norm at most $P^{-1+o(1)}$ for
each fixed $l\ge2$. Expand the centered cubes. The distinct
vertices cancel their main terms and the proportion of cubes
with repetitions is $O_l(1/b')$. The direct estimate V, (A.75),
with $l$ above the filtration degree, gives V, (A.73) with
saving $P^{-c_1}$ and test parameters up to $P^{c_1}$ for
some $c_1>0$. Indeed the approximation cost there is the
accuracy times the mean absolute weight plus a polynomial in
the inverse accuracy and test bounds times
$\log(2b')\|\,\cdot\,\|_{U^l}$. Use a sufficiently small
negative power of $P$ for accuracy, then take $c_1$ small.
This argument works at the cofactor scale $Z/Q$ as well.

\subsect{A common real twist}
For fixed $C_2,C_3>0$ we need a total bound $\ll ZT^{-C_2}$
for maximal subinterval sums of $f_Q(n)\psi(n)n^{i\tau}$ on
separated blocks of length $h$ at scale $Z$, with a common
$|\tau|\le X^{C_3}$ and possibly different periods up to
$T^{C_2}$ on individual blocks. Take $\eta$ sufficiently small
that $T^{C_2}<P$. It suffices to save a fixed power of $P$
for each class, paying a polynomial in $T$ at the end.

Take out the greatest common divisor $g_0$ of the class
with the modulus and use Dirichlet characters $\chi$ on the
resulting unit classes. Neither prime count changes and
$z(g_0m)=\xi(g_0)z(m)$. Put $Z'=Z/g_0$, $h'=h/g_0$.
The two Dirichlet polynomials needed after this extraction are
\begin{align*}
 D_1(t)&=\frac{s}{Q V_Q}\sum_{q\in\cQ}\chi(q)q^{it},\\
 D_2(t)&=\frac Q{Z'}\sum_{Z'/(5Q)\le m\le4Z'/Q}
                            z(m)\nu(m)\chi(m)m^{it}.
\end{align*}
Indeed $\nu(qm)=\nu(m)$ and the product is the polynomial,
normalized by $Z'$, of the convolution with these cofactor
bounds. For $0\le v\le 4h'/Z'$ Mellin Plancherel gives
\begin{align}
 &\int_{Z'/2}^{3Z'}
 \left|\frac1{h'}\sum_{x<n\le e^v x} f_Q(n)\chi(n)n^{i\tau}\right|^2
                         \frac{\dd x}{x}\notag\\
 &\hspace{20mm}\ll
     \int_\R\frac{|D_1(\tau-u)D_2(\tau-u)|^2}{1+(uh'/Z')^2}
                                                  \dd u .\label{eq:planch}
\end{align}
All required cofactors occur in $D_2$, so one may extend the
integral of the squared convolution to the full logarithmic
axis and use $\min(v,2/|u|)$ for the interval transform.

The two polynomials are $O(1)$ by first moments. Also
\begin{equation}\label{eq:secondD}
       \int_J|D_2(t)|^2\dd t\ll (1+|J|Q/Z')\,P^{o(1)}
\end{equation}
for every real interval $J$, by V, (A.48), and the second
moment bound for $\nu$. The region $|u|>X^{C_3+5}$
in \eqref{eq:planch} is negligible by the pointwise bounds.
In the rest, take $d=1$ in \eqref{eq:meanpower} at a fixed
height exponent larger than $C_3+6$. For a modulus $b\le T^{C_2}$
the individual squared error is at most
$O(\varphi(b)N^{-\nu_1})$, for fixed $\nu_1>0$.
Since $QV_Q\asymp N$ and $P<N$, we get, with $\eta$ small,
\[
       D_1(t)\ll P^{-c_2}\quad
       \text{if $\chi\ne\chi_0$ or $|t|> L^{1/16}$},
\]
for a fixed $c_2>0$ independent of the sufficiently small
choice of $\eta$. By \eqref{eq:secondD} the contribution here
is $\ll P^{-2c_2+o(1)}$, using the central range
$|u|\le Z'/h'$ and dyadic shells outside it, since $h'\ge Q$.

In the remaining case, expand $\nu$ and remove the product
of its $j$ small primes. For the principal character expand
coprimality by M\"obius inversion. All primes removed are
below $L^\alpha$ and the period is smaller than $P$, so the
dilation rule for $z$ applies exactly. The reciprocal weights
of the tuples sum to one after normalization and the divisor
sum for the modulus is $O(R)$. Each remaining endpoint has
logarithm $\log X+O(R^2)$. Thus \eqref{eq:smallfreq} gives
$D_2(t)\ll R L^{-3/16}$. This part of the integral is at most
$O(R^2L^{-5/16})$, using its length in $t$.
We have proved a bound $O(P^{-c_3})$ in \eqref{eq:planch}
for a fixed $c_3>0$.

To take maxima use the prefix argument of E after (10.8).
For completeness set $\vartheta=P^{-c_3/10}$, decreasing
$c_3$ if necessary. For each prefix, average its starting
point backwards by at most $\vartheta h'$ and round the
logarithmic length to a multiple of $\vartheta h'/Z'$.
Both endpoints move by $O(\vartheta h')$. At any of
$O(1/\vartheta)$ mesh lengths, averaging intervals have bounded
overlap. Cauchy--Schwarz and \eqref{eq:planch} give a total
$O(Z'\vartheta^{-2}P^{-c_3/2})$. The endpoint strips for
maximizing prefixes have total length $O(\vartheta Z')$
and bounded overlap, so cost $O(Z'\sqrt\vartheta\,P^{o(1)})$
by the second moment of $\nu W_Q$. Subtract two prefixes and
sum over classes, periods and characters. A sufficiently small
$\eta$ absorbs this fixed power of $T$ and gives the asserted
bound.

\subsect{Getting the prescribed edges}
We describe why the geometric reduction in V, Section A.34,
applies to this convolution. In this paragraph a significant
quantity is at least $T^{-O(1)}$ in the normalization specified.
Suppose \eqref{eq:terminal} fails at threshold $1/T$.
Put $H'=100h$, $Y'=Z/H'$. Use separated blocks based at
$H'x$ with $x$ in a $1$-separated subset of $[Y',2Y')$,
each with significant correlation after division by $h$.
The majorant $\nu W_Q$ has block mean differing from one by
$O(P^{-c_1})$ on average in absolute value. Discarding blocks
of mass above $2h$ has negligible cost. Greedy separation then
gives a significant fraction of $Y'$ locations. As in V, there
are polynomially many group models at the stated rationality.
One can restrict to one and to one residue per block with
polynomial losses.

For the chosen tests, including phases and cutoffs and zero
elsewhere, let $A_0(n)$ be their union with phases aligned.
The exact sum against $f_Q$ is
\[
       V_Q^{-1}\sum_m z(m)\nu(m)
                              \sum_{q\in\cQ}s A_0(qm).
\]
If its modulus is $\gg T^{-O(1)}Z$, Cauchy--Schwarz in $m$,
using $|z|\le1$ and $\sum_{m\asymp Z/Q}\nu(m)\ll Z/Q$, gives
\begin{equation}\label{eq:edges}
 \sum_{m\asymp Z/Q}\nu(m)\left|\sum_{q\in\cQ} A_0(qm)\right|^2
                        \gg T^{-O(1)} (Z/Q) N^2.
\end{equation}
This use of a common cofactor is why the denominator
$1+A(n)$ was introduced in \eqref{eq:sharing}.

Expand the square. On each block of length $b'\asymp h/Q$
each product $A_0(qm)\ov{A_0(pm)}$ consists of a bounded number
of pieces with product manifolds and periods at most a fixed
power of $T$. Remove $\nu$ with total error
$O(P^{-c_1}(Z/Q)N^2)$, decreasing $c_1$ if necessary,
by the positive weight estimate. Indeed disjoint such blocks
are contained in $\gg b'$ sliding intervals of length $3b'$
each, with bounded multiplicity for each start. We have
$P\le b'$ and $3b'\le\exp((\log\log Z)^3)$.
Use a bounded dyadic cover for the starts. For small enough
$\eta$ this preserves \eqref{eq:edges} with $\nu$ removed.
The overlaps for $A_0(qm)$ at $x$ and $A_0(pm)$ at $y$
satisfy $|px-qy|\le Q/10$ by $H'=100h$. Each has length at
most $h/Q+1$. There are $O(Y'N^2)$ possible edges, including
$O(Y'N)$ loops. Grouping by overlaps and taking absolute
values gives a symmetric graph with significant density
relative to $Y'N^2$, and correlation significant relative
to $h/Q$ on each edge. This calculation can be repeated
after changing the tests, including after selecting a
central Fourier component.

\subsect{Using the geometric reduction}
Here $\log Y'\sim L$, $Q,H'=(Y')^{o(1)}$, $H'\ge Q^{20}$,
and $Q\ge(\log Y')^{\theta+\epsilon/2}$. The spectral estimates
at $X$ imply \eqref{eq:meanpower} at $Y'$ by a fixed enlargement
of the exponents. Thus Proposition~\ref{prop:geometry} applies,
including at parameters which are fixed powers of $T$, by
choosing $\eta$ small. We use the remaining dimension induction
of V, Section A.34, as in E, Lemma 10.2. We specify how its
inputs are met.

In the abelian case take polynomially many Fourier modes by
Fej\'er approximation and select one per block before extracting
edges. On an edge, after restriction to a progression, the
scalar quantitative equidistribution theorem used in V gives
a rational polynomial plus a smooth error for the phase
difference. Undoing the progression and interpolating from
the significant subinterval gives the coefficient conditions
of Proposition~\ref{prop:geometry}(ii), after pigeonholing
a common denominator. Thus a significant set of vertices has
a common logarithmic phase, of height at most a fixed power
of $X$, with a periodic factor and a factor of polynomially
bounded variation. Partial summation contradicts the common
twist estimate. This includes dimension zero at height zero.

For a nonabelian model the argument in V, Section A.34,
under ``Reducing dimension'' and ``The subdirect product''
uses the significant graph for a common nonzero vertical
character after the lower-dimensional cases have been removed.
A connected kernel of positive dimension in the center allows
one to descend to the quotient. This also handles the zero
character. Thus one can take a one-dimensional center with
a nonzero character. The central Fourier approximation and
all subsequent uniform approximations to inverse polynomial
accuracy are allowed
because the majorant has mass $O(h)$ on selected blocks.
Restriction to subintervals and residue classes preserves
$f_Q$ and the calculation \eqref{eq:edges}. A horizontal
relation on significantly many vertices gives the dimension
drop there. In its absence only polynomially many prime labels
per vertex need be excluded for the corresponding dilated
relation, losing $O(T^{O(1)}Y'N)$ edges. In the rational subgroup
argument on a pair of orbits, a proper projection gives
such an excluded relation. A nontrivial kernel, when both
projections are onto, gives a one-sided center in the subgroup.
The product test then has mean zero. At that step use the
original significant unweighted sum on the edge, split into
progressions after freezing the smooth factors to sufficient
accuracy. Quantitative equidistribution gives a further
dimension drop within the subgroup. This is the iteration
in V, with at most twice the group dimension many drops.
When both projections are isomorphisms we obtain a rational
automorphism. Fix one automorphism and denominator by
pigeonholing, take a bipartition retaining a significant
directed subgraph and apply the automorphism on the target
side. Loops are negligible here. Symmetrize by inversion.
Projection to a two-step quotient preserving
the horizontal coordinates and one commutator direction gives
exactly (iii) of Proposition~\ref{prop:geometry}, with length
$H'$ and polynomially bounded data. Its conclusion is the
excluded horizontal relation upon undoing the automorphism.

These applications use the coordinate conventions in V,
Sections A.33--A.34. Both the scalar comparison and the
subgroup step use the one-parameter quantitative Leibman
theorem \cite[Theorem 2.9]{GT}. Even on the product of two
orbits there is only one variable. The correction to the
multiparameter theorem does not affect this result
\cite[p.~2]{GTerr}.

At every dimension drop the selected separated blocks give
a significant sliding average at length $3h$ by containment.
We may discard the first $O(1)$ selected blocks to avoid
the left boundary, since their mass is $O(h)$. A fixed
multiple of $h$ is allowed by increasing $C$. If the new
correlation is at least $T^{-b}$ and the new data are bounded
by $T^b$, choose a lower-dimensional exponent $\eta'$ for
the enlarged fixed degree and length bounds. With
$\eta(b+1)<\eta'$ the new tests are covered and the estimate
$O(P^{-\eta'})$ contradicts the lower bound. Only finitely
many such choices are needed. In the common twist estimate the height bound can
be taken before the spectral savings, since (ii) bounds the
height by a polynomial in $T$ times $(Y')^{d+1}$ for fixed
$d$, and $T$ is subpolynomial in $X$. Decrease $\eta$ to
accommodate the finitely many polynomial losses, including
those required at smaller dimension. This proves
\eqref{eq:terminal}.
\end{proof}

\subsection{Why only one large divisor is needed}

\begin{proof}[Proof of Proposition~\ref{prop:local}]
We use the two changes of length E, (10.3) and (10.4),
proved there for arbitrary unit dilation phases. We recall
the test convention to specify the arithmetic input at every
level. In the pairing
\[
      \langle u,A\rangle=\sum_{n\ge1}u(n)\ov{A(n)}/n
\]
take aligned blocks of the current length and use, independently
on each, the closed convex hull of zero and the fixed list
of nilsequence waves cut to subintervals and multiplied by
unit constants. Cost $D$ allows multiplication of this hull
by $D$. Support of radius $v$ at $Z$ means
$I(Z,v)=\{n:|\log_2(n/Z)|\le v\}$. Write $b_u(Z,H,v)$ for
the supremum real pairing at cost one and block length $H$.

Suppose \eqref{eq:nil} has a fixed positive lower bound along
a subsequence. Write $L_0=\log Y$, $R_0=\log L_0$. We have
$L_0=L+O(R)$ and $R_0=R+o(1)$. Use the target lengths of V,
Section A.16. Start with $R_0^{12}$ and while the first target
$D$ exceeds $h_0$, prepend $(\log_2 D)^{15}$. If the resulting
list is $D_0,\ldots,D_b$, put
\[
 H_0=\fl{D_0},\quad l_i=\fl{\log_2(D_{i+1}/H_i)},\quad
 H_{i+1}=2^{l_i}H_i.
\]
Then $H_0\to\infty$, $H_0\le h_0$, $D_i/2<H_i\le D_i$,
and $H_i^{1/15}/2\le l_i\le3H_i^{1/15}$ for large $X$.
Cutting into aligned blocks gives $b_f(Z_0,H_0,1)\ge c_*>0$
for $Z_0=Y$ or $2Y$. Indeed each block occurs for at most
$2h_0$ starts, phases can be aligned independently, and
variation of the harmonic weight within a block is negligible.

For a length $D$ write
\[
      Z_*(D)=(\log\log\log D)^{c_0},\qquad
      \delta(D)=Z_*(D)^{-1/100}
\]
with the constant of E, Section 10.1. Put $H=H_b$,
$\delta_*=\delta(H)$, $\xi_*=\delta_*^{10}$.
Choose $0<a_0<\alpha/3$. In $[L_0^{a_0},L_0^{\alpha/3})$
take consecutive full bands of primes in $[P,P')$, starting
at the least even integer in range and taking $P'$ to be
the largest even integer at most $2^{\xi_*}P$. Omit the
incomplete last band. For the union $\cP_0$ put
\[
    m_0=\sum_{p\in\cP_0}1/p,\qquad
    \ov\nu(n)=m_0^{-1}\sum_{p\in\cP_0}\ind_{p\mid n}.
\]
We have $m_0\to\log(\alpha/(3a_0))$. Insert only this one
normalized count. On $I(Z_0,1)$ its difference from one has
squared norm $O(1/m_0)+o(1)$ by counting multiples and pairs.
As $|f|\le1$, taking $a_0$ sufficiently small keeps a real
pairing at least $c_*/2$ with $f\ov\nu$. At every $Z\ge1$,
\[
          \|\ind_{I(Z,4)}f\ov\nu\|^2
                \le (1+\log256)(1+1/m_0).
\]
Expand the square and sum reciprocal multiples of each least
common multiple. This is within the norm allowance of ten.

At $Z_i=Z_0H_i/H_0$, the dilations required for E, (10.4),
are by primes up to $\exp((\log\log Z_i)^{0.97})< L_0^{a_0}$.
Hence the count is invariant and $f$ has the exact phase $s$.
That estimate changes $(Z_i,H_i)$ to $(Z_{i+1},H_{i+1})$
at threshold $\delta(H_i)$ to $\delta(H_{i+1})$, with support
radius increase at most $10^5\delta(H_i)^2$.
The thresholds decrease by at least a factor two eventually
by the target recursion. Thus total increase is $o(1)$ and
$b_{f\ov\nu}(Z_b,H,2)\ge\delta_*$.
Convexity selects a band $\cP$ retaining at least $\delta_*/2$
with $f\nu_1$. Here
\[
       V_P\asymp \xi_*/\log P\gg R^{-2},\qquad
       L^{a_0/2}\le P,\qquad 2P\le L^{\alpha/2}.
\]
The prime number theorem with classical error gives this
mass uniformly, since $\xi_*^{-1}$ grows more slowly than
any positive power of $R$. The weights $1/(pV_P)$ are comparable
to uniform on the band and at most $\exp(Z_*(H))$ times the
uniform weights on the full dyadic interval. Also
$H^{1/20}\le\log P\le H^{1/10}$ and $P\le\sqrt{\log Z_b}$.

Choose a fixed $J\ge2$ with $(J-1)a_0\ge30(K+1)$.
At levels $0\le j\le J$ take
\[
        Y_j=Z_bP^{j-1},\qquad F_j=f\nu_j,\qquad
        \mathcal U A(m)=\sum_{p\in\cP}
                                 \frac{\ov s}{p V_P} A(pm).
\]
The length at $j\ge1$ is $h_j=HP^{j-1}$, with just a support
condition at zero. We have the exact recurrence
\begin{equation}\label{eq:levels}
             \langle F_j,A\rangle=\langle F_{j-1},\mathcal U A\rangle
                                               \qquad(j\ge1).
\end{equation}
Remove the last divisor from the ordered tuple in $\nu_j$.
This works even with repetitions. At level zero the pairing
on support of radius at most three costs at most $10\|A\|$.
At interior levels all the conditions just checked apply to
E, (10.3), since $j$ is bounded and $\log(Y_j/X)=O(R)$.

Only at level $J$ use \eqref{eq:sharing}. It gives exactly
\[
                F_J=\sum_{\cQ\subset\cQ_0}^{*} V_Q f_Q,
\]
where the star selects the retained dyadic intervals, with
$j=J$ in Lemma~\ref{lem:terminal}. We have
$\sum^{*}V_Q\ll_K1$, $h_J\ge Q^{20}$ for every retained $Q$
and $\log h_J=O(R)$. The pairing for cost at most
$\exp(\sqrt{Z_*(H)})$ and radius at most three is therefore
\[
             \ll \exp(\sqrt{Z_*(H)})P^{-\eta}
                        \ll \exp(-\sqrt{R_0}).
\]
For this use \eqref{eq:terminal} at length $3h_J$ in a bounded
dyadic cover of the support, counting each aligned block by
containment in $\gg h_J$ sliding intervals with bounded overlap
per start, then partial summation for the harmonic weight.
In particular no division by a small total mass of marked
primes has occurred.

Here are the precise remaining inputs to the finite iteration
at the end of E, Section 10.3. For tests $A$ of cost $D$
between one and $\exp(\sqrt{Z_*(H)})$ and radius $v\in[1,3]$
at an interior level, E, (10.3), supplies a test $C'$ one
level higher, of cost at most $2D$ and radius $v+2\xi_*$,
with $w=\|\mathcal U A\|$ and
\[
  \big|\|C'\|^2-w^2\big|+
  \big|\langle A,\mathcal U C'\rangle-w^2\big|+
     \big(\|\mathcal U C'\|^2-w^2\big)_+
                         \le \exp(-Z_*(H)/2).
\]
It also gives $w\le\|A\|+O(\exp(-Z_*(H)/4))$.
Lowering costs at most a factor three and increases radius
by at most $\xi_*$. These estimates, \eqref{eq:levels},
and the endpoint bounds are the only inputs to that iteration.

We give the iteration to track the support and cost at its
last step. Set
\[
 \lambda=1/(4J),\quad d_j=\delta_*^2(1-2\lambda)^{j-1},
 \quad D_j=\prod_{i=1}^j d_i,\quad D_0=1,\quad
 g=\lambda^2\delta_*^4/100 .
\]
In this calculation $D_j$ no longer denotes a target length.
At level $j$ keep a test of norm at most one and write
$S=\Re\langle F_j,A\rangle/D_j$. The starting test at level
one, divided by four, has norm at most one and
$S\ge1/(8\delta_*)$. Neither endpoint can support this value,
since $d_j\ge\delta_*^2/2$ and $J$ is fixed.

Use the three choices after E, (10.10). If
$w\le d_j/(1+g)$ then $(1+g)\mathcal U A/d_j$ one level
lower has norm at most one and normalized pairing $(1+g)S$.
Otherwise $w>\delta_*^2/3$. Put
$\epsilon_*=\exp(-Z_*(H)/4)$. One level higher,
$C'/(w+\epsilon_*)$ has norm at most one. Use it if its
normalized pairing reaches $(1+g)S$. If it does not,
\eqref{eq:levels} gives
\[
 \Re\langle F_j,\mathcal U C'\rangle
  \le (1+g)S D_j(1-2\lambda)d_j(w+\epsilon_*)
  \le (1-3\lambda/2)w^2 S D_j .
\]
Here $d_j<(1+g)w$, $\epsilon_*=o(w)$ and $\lambda$ is fixed.
Stay at the same level and take the test
\[
                   \frac{A-\lambda\mathcal U C'}
                        {1-\lambda(1-\lambda)w^2}.
\]
The denominator is at least $1/2$ since $w\le1+o(1)$.
The squared norm of the numerator is at most
$1-(2\lambda-\lambda^2)w^2+O(\epsilon_*^2)$, smaller than
the denominator squared by at least $\lambda^2 w^2/2$.
Thus the norm is at most one, and the last pairing inequality
gives a gain factor at least $1+\lambda^2 w^2/2\ge1+g$.

Each step adds at most $3\xi_*$ in radius and multiplies
the cost bound by at most $20/\delta_*^2$, since $C'$ costs
at most $2D$ and $\mathcal U C'$ at most $6D$. Thus
$\lceil\delta_*^{-5}\rceil$ steps stay below radius $5/2$
and cost $\exp(\sqrt{Z_*(H)}/2)$. Indeed the added radius
is $O(\delta_*^5)$ and the logarithmic cost is
$O(\delta_*^{-5}\log(1/\delta_*))=o(\sqrt{Z_*(H)})$.
There is still room to lower any such test at most $J$ times
without exceeding the original bounds of three and
$\exp(\sqrt{Z_*(H)})$. Each lowering adds $O(\epsilon_*)$
to the norm at most, and preserves the unnormalized pairing
by \eqref{eq:levels}. Level zero thus gives
$S\le20(2/\delta_*^2)^J$. The gain factor accumulated in
these steps is at least $\exp(c_J/\delta_*)$, a contradiction.
This proves \eqref{eq:nil}.
\end{proof}

%% file: moments.tex
\section{Removing the marked site}\label{sec:moments}

Two steps remain. The local estimate must give ordinary
mixed moments, including for complex conjugates. Then we
have to put back the cell means subtracted in
Section~\ref{sec:residual}. The mark helps in the second
step as well.

\subsection{From the local estimate to distinct shifts}

We use the implication proved in \cite[Section 11]{Pouly2026Elliott}
from the local estimate to \eqref{eq:shifts}. To make explicit
its scope for varying arrays, we check the hypotheses used in
that proof. It suffices that the arrays be disk valued, have
exact dilations by each fixed integer eventually with phases
coming from completely multiplicative functions, and satisfy
\eqref{eq:nil} for every fixed wave class on the indicated
moving bases. Here the phase is $s^{\Omega(d)}$. In particular
the bound on twisted means in (2.2) of that paper is not used
in the limit system.

Indeed form the rational extension
$f_\Q(a/b)=f(a)\ov{\xi(b)}$ in lowest terms for positive
rationals and use zero elsewhere. For any fixed integer $d>0$
we have $f_\Q(dt)=\xi(d)f_\Q(t)$ for all rationals $t$,
eventually. Cancellation with the denominator requires only
dilations by divisors of $d$. In a vague subsequential limit of
\[
      \sum_{n\ge1}\frac1n
        \delta_{(n/X,n,(f_\Q(n+i))_{i\in\Q})}
             \quad\text{on }(0,\infty)\times\bZ\times\D^\Q
\]
this gives exactly the slice identities (11.1)--(11.2)
of that paper. The shift translates the second and third
coordinates, and dilation by $d$ multiplies time and the
profinite integer by $d$ and replaces the letter at $i$
by $\xi(d)$ times the letter at $i/d$. The dilated measure
has density $d\ind_{d\mid z}$ for profinite coordinate $z$.
The exterior means and the common observation in Lemmas
11.1--11.2 there use only these identities and the disk
bound. All integer dilations in their constructions take
place after passage to the limit.

The remaining input to Lemma 11.3 there is the unweighted
local estimate (58) of \cite{Vhex}, uniform in the time
location of the limiting words. Here is why we included a
moving $Y$ in Proposition~\ref{prop:local}. If uniformity
failed for lengths $h_i\to\infty$ at times $B_i>0$, approximate
the limit separately at each $i$ by a sufficiently late
member $X_i$ of its defining sequence. At fixed length the
sliding maximum is continuous in the word since it is
uniformly Lipschitz. The time endpoints have zero mass.
With fixed support radius $v$ we can impose
\[
       |\log B_i|\le\log\log X_i,\qquad
       h_i\le 2^{-v-2}B_i X_i .
\]
Cover the time interval by a bounded number of dyadic
intervals at scale $B_i X_i$. Proposition~\ref{prop:local}
applies with the primes, cells and coefficients of the
original $X_i$. Comparison of the harmonic weights with
ordinary averages contradicts the failure. This works for
every fixed enlargement of the wave class.

Consequently the weighted estimate, deletion of the prime
condition and second moment in the prime step of
\cite[Sections 11.3--11.5]{Pouly2026Elliott} apply. In that
order, these give local uniformity of the common observation,
then cancellation of products at distinct shifts. The use of
the exterior means concerns first powers at distinct sites,
including conjugates, which is exactly \eqref{eq:shifts}.
The same verification applies to any fixed rescaling of the
time marginal since it only adds $O(1)$ to the logarithm of
the base. Thus the last conversion to arbitrary compact time
intervals, fixed residue classes and ordinary normalization
holds here too. This proves \eqref{eq:shifts} for $f$.

Since the difference $Hr-f$ is negligible in mean and all
fixed dilations hold eventually for $Hr$, the sampling
result of Section~\ref{sec:residual} allows $HF$ to be
replaced by $HG$ at a single site. That argument also permits
other copies of the same array or its conjugate at distinct
shifts.

\subsection{Smoothing from a single marked prime}

We evaluate products of the resulting $HG$ factors at
distinct shifts. By Lemma~\ref{lem:haar}, on an interval in
$[cX,CX]$ with $c>0$ fixed we can integrate in the real
variable and take profinite valuations for the erased
part. For fixed erased divisor $d$, the real factor
\[
      H(d)\xi(d)b\big(\log(t+h_i)-\log d\big)
\]
has variation $O_{c,C}(L^{1/4})$. This explains the need
for the subtraction. Fix $W$ containing below it the prime
divisors of the period and of all nonzero shift differences.
For larger primes separate the sites at total error $O(1/W)$
by the same lemma. The small valuations are left in place.

Let $D$ be the random product of the primes in $\cD$ above
$W$ with independent exponents $V_p$ satisfying
$\Pp(V_p\ge l)=p^{-l}$ for integers $l\ge0$. Put
\[
             J_W(u)=\E\big[H(D)\xi(D)b(u-\log D)\big].
\]
All marking primes exceed $W$ eventually. Replacing $H$
by $H_0$ costs $o(1)$ uniformly in $u$ by the reciprocal
squares. For each $q\in\cQ_0$ the conditional law of $D/q$
given $q\mid D$ is the law of $D$. The same division of
weights as in \eqref{eq:sharing} therefore gives
\begin{equation}\label{eq:smooth}
 J_W(u)=s\,\E\left[
    \frac{\xi(D)}{1+A(D)}
       \sum_{q\in\cQ_0}\frac{b(u-\log D-\log q)}q\right]+o(1).
\end{equation}

Uniformly for real $w$, the inner sum at $w=u-\log D$
equals
\[
              \int_{\mathcal J} b(w-v)\frac{\dd v}{v}+o(1),
 \qquad \mathcal J=\bigcup_i(B_i R,A_i R].
\]
First restore all primes in the original marking bands at
cost $o(1)$ by their omitted reciprocal mass. In a dyadic
interval the grid cuts at most $O(1+L^{1/4})$ pieces.
For each piece, \eqref{eq:prime} at height zero with ambient
parameter $Q^3$ and partial summation give an error at most
$O(Q^{-1/2}\log^3(2Q))$ for the reciprocal sum. These errors
are summable with total $o(1)$ since $\min_i B_i>1$.
The kernel $\ind_\mathcal J(v)/v$ has total variation
$O(1/R)$ for a fixed finite union. Its $L^1$ distance to
a translate by a bounded amount tends to zero. Hence
\begin{equation}\label{eq:translation}
     \sup_{u\in\R,\ |h|\le C'}|J_W(u+h)-J_W(u)|=o(1)
                           \quad\text{for each fixed }C'>0.
\end{equation}
No continuity of the cell values has been assumed.

If $s\ne1$, separate the fixed primes $W<p\le W'$,
all erased for sufficiently large $X$. Their logarithmic
shift can be dropped by \eqref{eq:translation} for $W'$
and truncation of a fixed probability law. The modulus of
their mean phase is
\[
       \prod_{W<p\le W'}\left|\frac{1-1/p}{1-s/p}\right|
       =\exp\left(-(1-\Re s)\sum_{W<p\le W'}\frac1p+O(1/W)\right).
\]
Letting $W'$ tend to infinity after the upper limit in $X$
gives $\sup_u|J_W(u)|=o(1)$.

If $s=1$, the shift from the primes up to $W$ can be
dropped by the same truncation. Also
$\log(t+h_i)-\log X=O_{c,C}(1)$. Each site therefore gives
$J_W(\log X)+o(1)$. Applying the calculation at a single
identity form on $[cX,X]$, then letting $c$ decrease to zero,
identifies this number with
\[
              \mu_X=\frac1X\sum_{n\le X}H(n) B(E(n))
\]
up to $o(1)$ for fixed $W$. Indeed the difference from the
cell mean in this last sum is negligible by
\eqref{eq:smallfreq} at height zero with multiplier $H$.
The single form uses no separation between sites.

\subsection{The second use of sampling}

It follows that $(HF-\ind_{s=1}\mu_X)/2$ satisfies
\eqref{eq:shifts}. Expand each product, replace $HF$ and
its conjugate one at a time by the cell versions, and apply
the calculation above. For $s=1$ the constant terms cancel
by centering, also on each residue class. For $s\ne1$ the
tail mean tends to zero. In both cases the part below $cX$
can be discarded at cost $O(c)$, and the separation error
vanishes as $W\to\infty$. The centered array still admits
fixed dilations, as the only nonzero centering is for phase
one. A second application of the sampling result now allows
the other sites to carry arbitrary arrays with fixed
dilations. This proves the replacement for finite unions
strictly above $\theta$.

For a bounded set of exponents in $[\theta,K]$ with boundary
of measure zero, approximate from within by a finite union
of intervals strictly above $\theta$. The difference of
the marks costs at most a constant times the reciprocal sum
of the omitted primes in both the correlation and the
normalizing mean. By Mertens and approximation by intervals
the limit of that sum is the integral of $\dd v/v$ on the
omitted set. It can be made arbitrarily small. Nothing else
about $\cD$ changes. This also treats the endpoint $\theta$
and the empty mark, and proves Lemma~\ref{lem:hit}.

%% file: boxes.tex
\section{Perfect boxes at three or more sites}\label{app:boxes}

We turn to the converse in Theorem~\ref{thm:allM}. Here
$k\ge3$. The arguments allow any $q$, including composite $q$.
We give a smaller optimization than \eqref{eq:boxes}, determine
the first extra cost when $q\nmid M$, and compute the example
of four signs. Write
\[
    c=u-1/q,\quad W=(1-u)\prod_i\beta_i,\qquad
            \Pi_h=\sum_{|J|=h}\pi_J .
\]

\subsection{A finite covering problem}

Consider a family of boxes on $n$ letters at each site, each
box $B$ given by $k$ sets $B_i$ of size $q$. A layer is the
alphabet at one site. Call a family \emph{admissible} if
\begin{enumerate}
\item two different boxes have letters in common in at most
one layer,
\item there are weights $x_B>0$ with
$\sum_{B:\,a\in B_i}x_B=1$ for every letter $a$ in every
layer $i$.
\end{enumerate}
In particular the boxes are disjoint as sets of tuples and
can all be made perfect for a single decoder. A box can share
more than one letter with a second box in the same layer.
The covering weights need not be the probabilities used in
\eqref{eq:boxes}.

For an admissible family with $b$ boxes, $q\sum_B x_B=n$.
The excess $qb-n$ counts, in any layer, the sum of the degrees
of the letters minus one per letter. For $0\le r<q$ let
$d_r$ be the smallest such excess with $n\equiv r\bmod q$.
Allow the empty family with $n=0$. For existence take
$n>2q^k$ in the given class and let each $s\in\Z/n\Z$
specify a box by the sets
\[
                    \{s+jq^{i-1}:0\le j<q\}\pmod n
                          \qquad (1\le i\le k).
\]
The nonzero differences possible in different layers are
disjoint by their absolute sizes before reduction. Take all
weights $1/q$. A box having a private letter has weight one,
so is isolated, sharing no letters with any other box.
Deleting such boxes one at a time preserves the excess and
the residue. Once there are none, every degree is at least two,
so $n\le qb-n$ and $b\le2(qb-n)/q$. This makes the minimum
computable by finite enumeration and linear feasibility.
We have $d_0=0$ and $d_r>0$ for $r\ne0$.

\begin{prop}\label{prop:packing}
Under the hypotheses of Theorem~\ref{thm:long}, for $k\ge3$
and all sufficiently large fixed $M$, the limit of $V_M(X)$
is $V-R_M$. With $r=M\bmod q$ the minimum in \eqref{eq:boxes}
can be taken on admissible families on $M$ letters of excess
$d_r$ with $A$ their union. Moreover
\begin{equation}\label{eq:extra}
      R_M=R_*+c(\Pi_{k-1}+\Pi_k)\frac{q^{k-1}d_r}{M^k}
                                      +o(M^{-k}).
\end{equation}
\end{prop}

To compute the cost on one of these families put
\[
      b_i(a)=q^{-1}\sum_{B:\,a\in B_i}p_B,\qquad
      t_i(B)=\sum_{a\in B_i} b_i(a).
\]
By the first covering property two surviving letters already
determine a unique original box. If at most one survives the
letters have the product law. Thus
\begin{equation}\label{eq:finitecost}
 P_J(p)=
 \begin{cases}
    \displaystyle\sum_B p_B\prod_{i\in J}t_i(B), &1\le |J|\le k-2,\\
    \displaystyle\sum_B\prod_{i=1}^k t_i(B), & |J|\ge k-1 .
 \end{cases}
\end{equation}
At fixed total mass on the isolated boxes use equal probabilities
there by convexity, since they contribute sums of powers
$p_B^{\min(|J|+1,k)}$. This leaves a bounded number of
parameters independently of $M$. Such families exist at
every large $M$ by adding isolated boxes to a minimizer for
$d_r$. Write $\mathcal R_M$ for the minimum over them.
The special choice $p_B=qx_B/M$ has $b_i(a)=1/M$ and gives
\begin{equation}\label{eq:initialboxes}
      R_M\le\mathcal R_M\le
          R_*+c(\Pi_{k-1}+\Pi_k)q^{k-1}d_r/M^k .
\end{equation}

\subsection{How much of the answer probability has been used?}

Work as in Section~\ref{sec:long} on a piece with limiting
parameter $C<\infty$, at a fixed residue and a fixed decoder.
In the limiting law given $w$, under common survival the
color-letter pairs are a mixture of products with independent
uniform colors in every component. This also holds with
any fixed finite partitions of the sizes in the input, each
component having the same input laws. Indeed the compact convex
hull obtained in Section~\ref{sec:finite} contains every
dyadic limit. Distance to it tends to zero uniformly in the
bases by extraction. Mixtures restricted to any interval
of origins thus remain in this set in the limit. Differentiate
in $w$ to obtain the assertion almost everywhere. It holds
simultaneously for countably many partitions. The mixture
can be chosen measurably. On the finite inputs take deterministic
local rules by sampling their values in advance, then use the
first feasible decomposition over an affinely independent
sublist of the finitely many product laws.

Write $\nu_{J,w}$ for the letter law given $w$ and hit set
$J$, and $D(w)=\Pp_0(F=1\mid w)$, so $D_0=\E_w D(w)$.
For $J\ne\varnothing$ remove $d=\min(|J|,k-1)$ hit sites
as in \eqref{eq:thinning}. Write $\omega(m)$ for the mass
of the tuple $m$ under common survival given $w$, weighted
by $G'$ of that proof. With the notation there put
\[
 T_{J,w}(m)=\frac{q^d\omega(m)}{\nu_{I_d}(m_{I_d})},
 \qquad E_J(w)=\sum_m(\ind_A(m)-T_{J,w}(m))\nu_{J,w}(m),
\]
using zero for $0/0$. Then $0\le T_{J,w}\le\ind_A$, and
for each fixed tuple on $I_d$ its sum on all completions
is at most $q^d$. We retain the cost of the unused mass
$E_J(w)$.

In fact the loss $R$ on the piece satisfies for fixed
$\epsilon,c_0>0$ sufficiently small and $M$ sufficiently large
\begin{equation}\label{eq:spare}
 R\ \ge\ R_*+c_0\left(D_0+\frac{\sum_i S_i'}M\right)
    +c\sum_{J\ne\varnothing}\pi_J e_J \E_w E_J(w)-O_M(1/C),
\end{equation}
where $e_J=1$ for $d\ge2$ and $e_J=\epsilon$ for $d=1$.
Indeed the estimate using truncated factors after
\eqref{eq:thinning} bounds the expectation of $T_{J,w}$
itself from below by
\[
           (q/M)^d\left(1-O\left(D_0+\sum_i S_i'\right)
                                            -O_M(1/C)\right)
\]
since $q^d\omega(m)$ is precisely the mass used in the
comparison after division by the remaining marginal.
This works also for $d=1$, with $G'=1-F$. Add the entire
unused term. For a single hit give this argument weight
$\epsilon$ and \eqref{eq:exactone} weight $1-\epsilon$.
All single-hit probabilities are strictly positive, so
choosing $\epsilon$ small and then $M$ large preserves the
positive terms as claimed, including part of $W D_0$.

\subsection{The form of a nearly optimal decoder}

We argue along a sequence $M\to\infty$. For each $M$ take
a limiting law on a piece as in Section~\ref{sub:chunks},
at a fixed residue, with
\[
                   R\le\mathcal R_M+o(M^{-k}).
\]
Here and in Appendix~\ref{app:pair} $R$ in a loss inequality
denotes the loss relative to $V$. Take the piece parameter
$C$ sufficiently large at each $M$ that the boundary errors
are $o(M^{-2k})$. Such pieces exist by the construction in
Section~\ref{sec:long}, using a minimizing admissible family.
If the claimed upper bound $V-\mathcal R_M$ for the upper
limit of the gain fails for arbitrarily large $M$, choose
that sequence instead. At each such $M$ the decomposition
into pieces gives, for arbitrarily large fixed $C$, a piece
and a residue with $R<\mathcal R_M$ by a margin bounded below
at this $M$. Indeed one can retain half the excess of the
upper limit over the bound by taking a subsequence and then
a piece of at least average gain. In this case require also
that the boundary errors be negligible compared with that margin.

By \eqref{eq:initialboxes} and \eqref{eq:spare} we have
$D_0=O(M^{-k})$, $\sum_i S_i'=O(M^{1-k})$ and
$\E_w E_J(w)=O(M^{-k})$. On a set of origins of probability
$1-o(1)$ we thus have
\begin{equation}\label{eq:typical}
   \max_{i,a,l}|Ma_{ia}^l(w)-1|=o(1),\qquad
                D(w), E_J(w)\le M^{-k+1/4}\quad(J\ne\varnothing).
\end{equation}
Indeed by \eqref{eq:div} the sum of $\phi(Ma_{ia}^l(w))$
over all letters, patterns at one site and sites has mean
$O(M^{2-k})=o(1)$. Use Markov's inequality and the unique
zero of $\phi$.

Fix such an origin. A deterministic component of the survival
mixture that is not perfect has probability of failure at
least $q^{-k}$. Hence the total weight of imperfect components
is at most $q^kD(w)$. In any perfect component all encodings
must be injective, since changing one color changes the target.
It gives the uniform law on a perfect box. By
\eqref{eq:typical}, every letter occurs in such a box.
In particular it has at least $q^{k-1}$ completions in $A$.
Let $E=|A|-Mq^{k-1}\ge0$.

If $|J|\ge k-1$, $\nu_{J,w}$ is a product law giving every
tuple at least $(1-o(1))/M^k$ on these origins. The sum of
$T_{J,w}$ is at most $Mq^{k-1}$. Thus $\E_w E_J(w)$ is at
least $(1-o(1))E/M^k$. Since $e_J=1$ on these patterns,
\eqref{eq:spare}, \eqref{eq:initialboxes} and integrality give
\begin{equation}\label{eq:excess}
                           E\le q^{k-1}d_r .
\end{equation}
Every letter has at most $q^{k-1}+E$ completions in $A$.
Hence only a bounded number of perfect boxes can contain a
given letter. The other layers must be chosen from projections
of its completions, then a letter in one of those layers
bounds the choices in the original layer.

At the chosen origin combine perfect components on the same
box, keeping boxes of mass $p_B\ge M^{-3/2}$. For each letter
$a$ in layer $i$ we have
\begin{equation}\label{eq:fractional}
              \sum_{B:\,a\in B_i}p_B=(q+o(1))/M
\end{equation}
on the retained boxes by the last bound and \eqref{eq:typical}.
In particular they cover every letter.

For a pair of letters in different layers of a retained box,
there are at least $q^{k-2}$ completions in $A$. There are
exactly that many. Indeed take the pattern $J$ leaving just
those two layers unhit. The pair has joint mass at least
$M^{-3/2}/q^2$ under survival. By \eqref{eq:typical} each
completion therefore has mass at least
$(1-o(1))M^{-k+1/2}/q^2$ under $\nu_{J,w}$. The sum of
$T_{J,w}$ on the completions is at most $q^{k-2}$. One extra
completion would contradict the bound on $E_J(w)$. Thus two
retained boxes sharing the pair coincide on the other layers.
Using one of these other layers and either of the first two
shows that the boxes coincide throughout.

The $b$ retained boxes are disjoint as products. By
\eqref{eq:excess}, $qb-M\le d_r$. At most $2kd_r$ of the
boxes share a letter with any other, by summing the degrees
of all letters of degree at least two. Remove all isolated
boxes. On passing to a subsequence with fixed residue $r$,
the rest have a fixed incidence structure up to renaming.
They use the same number $n\equiv r\bmod q$ of letters per
layer. Take limits of $M p_B/q$ in \eqref{eq:fractional}.
These give covering weights. Delete any boxes with zero
limiting weight. This leaves a family admissible for the
definition of $d_r$. Its excess is at most $d_r$, with strict
inequality if any box has just been deleted. Thus there are
no zero weights, $qb-M=d_r$, and the original retained boxes
are admissible, restoring the isolated boxes with weight one.
By \eqref{eq:excess} their union is exactly $A$.

In particular $E=q^{k-1}d_r$. The lower bound using $E_J(w)$
for $|J|\ge k-1$ now proves the lower bound of
\eqref{eq:extra} for $\mathcal R_M$ itself by applying it
to the first choice of pieces. We next prove the exact
assertion by excluding the second choice.

\subsection{Getting rid of the size variations}

Every perfect box in $A$ belongs to the family just found.
Indeed the test of two letters applies to any two letters
in different layers with a completion in $A$. They determine
one box of the family. Consequently for any $k-1$ letters
held fixed the last letter has either no possible completion
or exactly $q$ completions giving the $q$ different answers.

Given $w$ under common survival, the actual letter at site $i$
is therefore determined by the target and the other letters
except on failure. Use any value on an empty fiber. By
\eqref{eq:omit} the law of the determining function does not
change when $t_i$ is given. Write $a_i$ for the probability
vector with entries $a_{im}$. By coupling twice we get
\[
     \E_w\int\|a_i(w+t)-a_i^0(w)\|_1 f_{i,0}(t)\dd t\le4D_0,
   \qquad
     \E_w\|a_i^1(w)-a_i^0(w)\|_1\ll D_0+1/C .
\]
For the second inequality use the translation argument of
Lemma~\ref{lem:translate} in the sum norm. The first estimate
bounds the unweighted integral on $[0,1]$ since $f_{i,0}$
is bounded below there. With periodic extension, compare
$a_i(w)$ to $a_i(w+v)$ for $|v|\le1/2$ by inserting
$a_i^0(w-t)$ and integrating on $[0,1]\cap[-v,1-v]$.
The average distance is $O(D_0+1/C)$. Use $O(1+|v|)$ short
steps for general $v$ and average the comparison with
$a_i^0(w)$ on $[0,1]$ once more. Integration against
$f_{i,1}$ gives the claim. The boundary errors are $O(1/C)$
by the first moments since all distances are at most two.

Given $w$, replace imperfect components in the survival mixture
by a fixed perfect box, giving probabilities $p_B(w)$ on the
family. This changes the survival law in total variation by
at most $q^kD(w)$. For its new marginal letters $b_i$ put
\[
     \delta(w)=q^k D(w)+\sum_i\|b_i-a_i^1(w)\|_1,\qquad
     s=\max_{i,a} b_i(a).
\]
Then $\E_w\delta(w)\ll D_0+1/C$. For every nonempty hit set
we have
\begin{equation}\label{eq:factorerror}
       \nu_{J,w}(A)\ge P_J(p(w))-O(s\delta(w)).
\end{equation}
Indeed take the coordinatewise minima between the two laws
in each independent factor, one for each hit and one for the
joint law of the survivors. The mass removed from the ideal
factors totals at most $\delta(w)$. Decrease them to these
minima one at a time. When decreasing the survivor factor,
use one hit site. Given the other letters it has at most $q$
accepted letters, each of mass at most $s$. When decreasing
a hit marginal, use a second hit site if available. On a
single hit the imposed letter has at most $q^{k-1}+E$ accepted
completions among the survivors, each of mass at most $s$
by a marginal bound. This proves \eqref{eq:factorerror}.

The ideal weighted cost at $w$ is at least $\mathcal R_M$
and also at least $c_2s^2$ for a fixed $c_2>0$ since
$\sum_B p_B t_i(B)=q\sum_a b_i(a)^2$ on a single hit.
For $s\le K/\sqrt M$, \eqref{eq:factorerror} gives actual cost
from hits at least $\mathcal R_M-O_K(\delta(w)/\sqrt M)$.
For larger $s$, take $K$ large enough that
$c_2s^2>2\mathcal R_M$ by \eqref{eq:initialboxes}. The same
bound follows from \eqref{eq:factorerror} when $\delta(w)$
is smaller than a sufficiently small constant times $s$.
Otherwise $O(\delta(w)/\sqrt M)$ covers the whole
$\mathcal R_M$ and positivity suffices.

The deficit after integration is $O(D_0/\sqrt M)+O(1/C)$.
The failure cost $W D_0$ absorbs the first term. This rules
out pieces beating $\mathcal R_M$ by the prescribed margin,
and proves the upper bound on the gain for all sufficiently
large $M$. By attainability in Section~\ref{sec:long} and
\eqref{eq:initialboxes}, $R_M=\mathcal R_M$.
Together with the preceding asymptotic comparison this proves
Proposition~\ref{prop:packing}.

\subsection{Why nine letters for four signs?}

Take $q=2,k=4$. For $r=1$ the minimum excess is nine.
For the construction number nine boxes modulo nine. In layer
$i=1,2,3,4$ introduce a letter for each pair $\{s,s+i\}$
and use it at the two indicated boxes. Each box has two letters
in each layer, each pair occurs in exactly one layer, and all
covering weights are $1/2$.

To prove minimality and describe equality, delete isolated
boxes. We have odd $n\le 2b-n\le9$. For a box of weight $x$,
choose one of its letters in each layer. The other boxes using
one specified letter have weight $1-x$. These four collections
are disjoint. Hence $n/2-x\ge4(1-x)$. If $n\le5$, then
$x\ge1/2$ for every box, so $b\le n$. But $b\ge n$ by the
degree bound and $b\ge5$ from the four collections. Only
$b=n=5$ is possible in this range.

When $b=n$ each letter belongs to exactly two boxes. In each
layer form a multigraph on the boxes with one edge for each
letter, joining the two boxes using it. It is a union of
cycles where a two-cycle is a doubled pair. The simple edge
sets in different layers are disjoint. For $n=5$ each layer
requires at least four different pairs, exceeding the ten
available over the four layers.

If $n=b=7$, each layer requires at least five different pairs,
with only 21 available. Thus either every layer consists of a
triangle and two doubled pairs, or one consists of a five-cycle
and a doubled pair and the other three are as before.
Two triangles in different layers must meet in exactly one
vertex. Indeed they share no edge, and three vertices cannot
fit in the other layer's two pairs without sharing an edge.

In the first case the simple degree of a vertex across the
layers is four plus the number of triangles it belongs to,
at most six. The six intersections between triangles must use
six distinct vertices and exhaust the twelve triangle memberships.
These six vertices have degree six, leaving the last with
degree four, impossible. In the second case every simple edge
is used. The five vertices on the long cycle must belong to
one triangle each and the two others to two each. This gives
only two intersections for the three triangles.

It remains to exclude $n=7,b=8$. In a layer the seven letters
give subsets of the eight boxes with sizes at least two
totaling 16. One subset cannot properly contain another by
positivity of the covering weights. With sizes $4,2,2,2,2,2,2$
one would need at least $6+3$ different pairs since a pair
can be used at most twice. With sizes $3,3,2,2,2,2,2$ and
different triples one needs at least $5+3$ pairs. Equal
triples exhaust both places in the three boxes concerned.
On the other five boxes one needs at least four pairs by
the cycle argument. Thus every layer needs at least seven
pairs, and 28 available pairs force equality in each layer.

In every layer $i$ we must have a repeated triple $T_i$,
a triangle $C_i$, and a doubled pair. The boxes of $C_i$
have weight $1/2$ each. The three boxes of $T_i$ have total
weight one and cannot include two of weight $1/2$.
Each group of three in one layer meets each of the three
groups in another layer in exactly one box, by the restriction
on common letters. Hence the three $C_j$ with $j\ne i$ must
all meet $T_i$ in the same box. Taking $i=3$ and $i=4$ puts
the unique intersection of $C_1,C_2$ in both $T_3$ and $C_3$,
a contradiction.

We are left with $n=b=9$, proving $d_1=9$. Each letter has
degree two. The union of the four simple graphs has minimum
degree four and is connected on nine vertices. The union
with multiplicities is regular of degree eight. It cannot be
bipartite since both parts would have equal size.

\subsect{Optimizing a single probability}
Let $m=(M-9)/2$ and let $z$ be the total probability on the
nine nonisolated boxes. At the optimum their probabilities
are equal for $M$ sufficiently large. To see this, their
contribution on one-hit patterns is a positive definite
quadratic form in their probabilities. It is a sum with
positive coefficients of squares of sums at the ends of
the multigraph edges. Its kernel is zero by connectivity
and an odd cycle. There are only finitely many possible
incidence structures. At the optimum $z=O(M^{-1/2})$ by
\eqref{eq:initialboxes} and this quadratic form. On the
slice of that total mass the Hessians of the cubic and quartic
terms have norm $O(z)$. Hence the objective restricted to
the nine boxes is strictly convex on the slice for large $M$.
At the uniform distribution its gradient is constant across
the nine coordinates. Indeed for each $i$ the matrix with
entries $|B_i\cap B_i'|/2$ has row and column sums two,
giving $t_i(B)=2z/9$ and equal partial derivatives for
the sum of these $t_i(B)$. This proves the assertion.

Consequently for sufficiently large odd $M$, with
$c=u-1/2$, we have
\begin{equation}\label{eq:nine}
 \begin{aligned}
  R_M=c\min_{0\le z\le1}\Bigg\{&
    \Pi_1\left(\frac{(1-z)^2}{m}+\frac{2z^2}9\right)
   +\Pi_2\left(\frac{(1-z)^3}{m^2}+\frac{4z^3}{81}\right)\\
   &+(\Pi_3+\Pi_4)\left(\frac{(1-z)^4}{m^3}
                                   +\frac{16z^4}{729}\right)\Bigg\}.
 \end{aligned}
\end{equation}
At $z_0=9/M$ the three parentheses have respective derivatives
$0,0,32/M^3$. In \eqref{eq:longexample} we have $c=1/4$,
$\Pi_1=4/16$, $\Pi_2=6/16$, $\Pi_3+\Pi_4=5/16$. Including
$c$ the first and second derivatives at $z_0$ are $5/(2M^3)$
and $1/36+O(1/M)$. The second derivative is bounded away from
zero throughout the interval. Taylor expansion puts the
minimizer at $9/M-90/M^3+O(M^{-4})$. The loss decreases from
$R_*+45/(8M^4)$ at $z_0$ by $225/(2M^6)+O(M^{-7})$, giving
the correction in Section~\ref{sec:question}.

%% file: pair.tex
\section{Two sites and all large alphabets}\label{app:pair}

For two sites the balanced target \eqref{eq:balanced} is the
difference up to a unit. Fix a decoder, using $A$ now for its
zero-one matrix indicating an answer. A distribution $p$ on
perfect boxes gives marginal letter distributions $x,y$ by
first choosing the box, then drawing uniformly in it. Under
any nonempty hit set the letters in the finite experiment
have the product law. Write
\[
             P=x^\top A y,\qquad
       p_M=\min_{\text{decoder},\,p} P,\qquad
       R_M=c(1-\beta_1\beta_2)p_M,\quad c=u-1/q.
\]
Throughout the appendix $\|\cdot\|_2$ on letter vectors is
the Euclidean norm, without averaging. All constants may
depend on the fixed parameters, but not on $M$ or the piece
length $C$ unless indicated.

\begin{prop}\label{prop:pair}
In the setting of Theorem~\ref{thm:long} with $k=2$, for
every sufficiently large fixed $M$ the limiting value is
$V-R_M$. For $M=mq+r$, $0\le r<q$, $m\ge1$, $t=r/q$,
\begin{equation}\label{eq:pairbounds}
    \frac1{m+t^2}\le p_M\le
          \frac1{m+t^2/(2-t^2)} .
\end{equation}
There is equality in the upper bound if $m=1$ or $q=2$.
For fixed $q,r$ we have $1/p_M=m+\gamma_{q,r}$ for
sufficiently large $m$, with $\gamma_{q,r}$ rational.
\end{prop}

Together with Proposition~\ref{prop:packing} this gives
Theorem~\ref{thm:allM}. In particular \eqref{eq:pairbounds}
gives the order of the gap from $1/(m+t)$ at every nonzero
remainder. We start with the finite problem. Its structure
near a minimum will let us handle changes in the encoding with
the size, even when one letter admits several compatible
replacements.

\subsection{The two bounds}

For any mixture on perfect boxes one has
\begin{equation}\label{eq:basicpair}
       Ay\ge qx,\qquad A^\top x\ge qy,\qquad
       P\ge q\max(\|x\|_2^2,\|y\|_2^2)\ge q/M .
\end{equation}
Indeed the chosen box uses row $a$ with probability $qx_a$
and all its columns then give an answer at that row.
Disjoint sets of rows and columns for $m$ boxes give equality
when $r=0$. Otherwise use $m-1$ isolated boxes, then two boxes
on the remaining $q+r$ letters in each layer. On the $q-r$
common rows and $q-r$ common columns use the same assignments
of colors in both boxes. Answer precisely on the union.
For equal probabilities on this pair, the internal product
law gives an answer with probability $1-r^2/(2q^2)$, counting
the two omitted rectangles. Distribute mass between blocks
in proportion to the reciprocals of the internal costs.
This gives the upper bound of \eqref{eq:pairbounds}. In
particular $p_M\le q/M+O(M^{-2})$.

If $m=1$, ignore unused letters. At most $r$ entries of any
remaining row or column have no answer. Fixing one box, all
unanswered entries are covered by the at most $2r$ rows and
columns outside it. At each of the resulting at most $2r^2$
entries $(a,b)$, the events of membership of the chosen box
for the two letters are disjoint. Thus $qx_a+qy_b\le1$ and
$x_a y_b\le1/(4q^2)$. This proves equality.

For the general lower bound let $J$ be the joint law from
uniform sampling within the chosen box, with marginals $x,y$.
Remove unused letters. The matrix
\[
       T=\operatorname{diag}(x)^{-1/2} J\operatorname{diag}(y)^{-1/2}
\]
has operator norm at most one by Cauchy--Schwarz. Write
$T=U V^\top$ with columns of $U$ given by
$\sqrt{p_B}\operatorname{diag}(x)^{-1/2}u_B$ for the uniform
row laws $u_B$ in the boxes, and similarly for columns in $V$.
The squared Frobenius norm of $U$ equals the number of active
rows divided by $q$, since $u_B(a)^2=u_B(a)/q$. Similarly
for $V$. The sum of singular values of $T$ is at most
$M/q$ by Cauchy--Schwarz in singular bases. Hence the sum of
their squares is at most $m+t^2$ by convexity. Finally
\[
   1=\left(\sum_{A_{ab}=1}T_{ab}\sqrt{x_a y_b}\right)^2
                                \le (m+t^2)x^\top A y .
\]

\subsection{The exact cost for signs}

Take $q=2$. Choose an optimum with the smallest number of
positive box weights. Its cost is a symmetric quadratic
form in those weights with diagonal one. Between two boxes
the coefficient is the answer probability with the row
uniform from one and column uniform from the other, averaged
over the two orientations. It cannot be one. Otherwise the
cost is affine on transfers between the two weights and one
box can be dropped. In particular the row pairs of the
boxes are all different, and so are the column pairs.

Regard the row pairs as edges of a simple graph on $M$
vertices, and similarly for columns. Form a matrix for
rows with diagonal one and off-diagonal entries given by
\[
 \begin{cases}
      0   & \text{for disjoint row pairs},\\
      1   & \text{for intersecting row and disjoint column pairs},\\
      3/4 & \text{when both pairs intersect in their layers}.
 \end{cases}
\]
Form the corresponding matrix for columns by reversing the
roles. The original matrix dominates the average of these
two entrywise. A single overlap forces at least two entries
out of four in each crossed rectangle, a double overlap
at least three.

In every row triangle at least one coefficient of the row
matrix is one. Otherwise the three column pairs intersect
pairwise. If they have a common column, the decoder on that
column must give different answers on the ends of each edge
of a triangle, impossible with two colors. If the column
pairs form a triangle, the three boxes cover the full
three-by-three square. Indeed each row occurs twice and the
two sets of columns cover the three columns. The original
crossed coefficient between any two boxes would be one.

Minimize the row form alone on the simplex of these boxes,
again with minimal support. No pair with coefficient one
remains, so the remaining row graph is triangle-free.
The principal matrix on this support is positive semidefinite.
The first variation gives a constant vector on multiplying by
the weight vector, the second gives nonnegativity on the
zero-sum space. The line through the weights is orthogonal
to this space for the form and has positive cost at the
weights. A simple path of three edges would have principal
matrix tridiagonal with diagonal one and neighboring entries
$3/4$, of determinant $1-2(3/4)^2<0$. Each nontrivial
component is therefore a star.

On a star of $j$ edges the form at mass one is minimized
at equal weights, with reciprocal minimum $4j/(3j+1)$.
The reciprocals add on disjoint components. For $j\ge3$,
two isolated edges already give more on four letters.
For $j=2$ the reciprocal is $8/7$ on three letters, and
two such stars give less than three isolated edges.
On $2m+1$ letters the reciprocal is at most $m-1+8/7$.
The same proof works for the column form, so their average
gives the required lower bound $1/(m+1/7)$.

\subsection{Structure near the minimum}

\begin{lem}\label{lem:rigid}
There are constants $\eta>0,K$ depending only on $q$ such
that for all sufficiently large $M$, if $P\le p_M+\eta/M^2$,
then
\begin{enumerate}
\item all letter probabilities lie in $[1/(KM),K/M]$,
\item all row and column degrees in $A$ are at most $K$,
and each answer entry belongs to a box of weight at least
$1/(KM)$,
\item except for at most $K$ rows and $K$ columns the
bipartite graph of $A$ consists of isolated complete
$q$-by-$q$ components.
\end{enumerate}
\end{lem}

\begin{proof}
It suffices to treat any sequence $M\to\infty$ with
$P\le p_M+o(M^{-2})$, passing to subsequences. Otherwise take
exceptions with $\eta=1/j,K=j,M\ge j$. By \eqref{eq:basicpair}
and \eqref{eq:pairbounds},
\begin{align}
 \sum_a(Mx_a-1)^2+\sum_b(My_b-1)^2&=O(1),\notag\\
 \sum_a Mx_a\big(M(Ay)_a-qMx_a\big)&=O(1).\label{eq:starpair}
\end{align}
The second sum and its transpose have nonnegative terms.

Only boundedly many letters have probability below $1/(2M)$.
After extraction, if the lower bound in part 1 fails,
remove every letter of probability $o(1/M)$ and every box
using it. This removes mass $o(1/M)$ since box membership
has probability $q$ times the marginal. Renormalization
increases $P$ by at most $o(M^{-2})$ by positivity and
\eqref{eq:pairbounds}. Blank out the unused rows and columns.
The remaining normalized probabilities $Mx_a,My_b$ are bounded
above and away from zero since each marginal changed by
$o(1/M)$. Thus degrees are bounded by \eqref{eq:starpair}.
Only boundedly many boxes can use a given letter, by choosing
from its neighbors and then from the neighbors of one of these.

Suppose a row was freed. If a used row $a$ has more than
$q$ used neighbors, it belongs to a box of mass $\gg1/M$.
In this box alone replace $a$ by the free row. On the new
row allow answers only at the $q$ columns of the box, with
the same values. This keeps the column law and saves
$\gg M^{-2}$ since the difference in neighborhood masses
is at least the probability of one used column. This is
impossible. So every used row has exactly $q$ neighbors.
Group the boxes by their column sets. Different groups must
use disjoint rows, leaving at most $\lfloor(M-1)/q\rfloor$
groups. A row and a column drawn from the same group always
give an answer, so $P\ge1/\lfloor(M-1)/q\rfloor$. This exceeds
the upper bound of \eqref{eq:pairbounds} by $\gg_q M^{-2}$
for every remainder, including zero. Interchanging rows and
columns proves part 1 and the degree bound.

If an answer entry belonged only to boxes of mass $o(1/M)$,
remove all of these and blank out that entry. Renormalization
costs $o(M^{-2})$ while the entry saves $\gg M^{-2}$. This
proves part 2. For fixed small $\delta>0$ all normalized
probabilities except boundedly many are in $[1-\delta,1+\delta]$.
Outside these exceptions and their neighbors a degree exceeding
$q$ costs a positive constant in the second sum in
\eqref{eq:starpair} or its transpose if $(2q+1)\delta<1$.
Thus there are only boundedly many degrees above $q$. At
distance greater than two from these vertices a box through
a given letter has all degrees exactly $q$, so is an isolated
component. This proves part 3.
\end{proof}

The value $p_M$ is rational. On each face in the probability
simplex the equations for a stationary point in its relative
interior are linear with rational coefficients. The quadratic
form has the same value at all such points on a face by
restriction to a line. There are finitely many decoders and
faces. Removing the isolated components of an optimum leaves
two alphabets of some bounded common size $h$ congruent to
$M$ modulo $q$. Replacing the residual part by an optimum
of cost $p_h$ and optimizing the total masses adds
$(M-h)/q$ to $1/p_h$ to give $1/p_M$, using zero for the
residual reciprocal when $h=0$. Conversely each such finite
solution can be extended by isolated components. Taking the
best of the bounded list for a fixed remainder proves
the assertion on $\gamma_{q,r}$ in Proposition~\ref{prop:pair}.

Group rows according to their neighborhoods in $A$, ignoring
the values of answers. Do the same for columns. Let
$\bar x,\bar y$ be the vectors of total probabilities in
each class and $\bar A$ the zero-one matrix on classes.
Then $P=\bar x^\top\bar A\bar y$. Under the structure in
Lemma~\ref{lem:rigid} every class has bounded size and
$\bar A$ has bounded operator norm.

Suppose boxes $B,B'$ share their columns and differ by
replacing one row $a$ by $a'$ of different neighborhood.
Under the hypotheses of Lemma~\ref{lem:rigid},
\begin{equation}\label{eq:exchange}
                         \min(p_B,p_{B'})^2\ll P-p_M .
\end{equation}
Swapping the two if necessary, choose a neighbor of $a$
outside the neighborhood of $a'$. There is a third box $D$
of mass $\gg1/M$ covering that entry. For the unit vectors
of the box coordinates take $h=e_{B'}-e_B$, $l=e_D-e_B$.
Write $x_h,y_h$ for the linear extensions of the marginal
maps to signed weights. Then
\[
 y_h=0,\qquad x_h=(e_{a'}-e_a)/q,\qquad
          x_h^\top A y_l\le-1/q^2,\qquad |x_l^\top A y_l|\le4 .
\]
Indeed the columns of $B$ are neighbors of both rows, those
of $D$ are all neighbors of $a$, and at least one is not
a neighbor of $a'$. For $\delta=1/(8q^2)$ the cost form
on $h+\delta l$ is at most $-\delta/(2q^2)$. Both
$p\pm t(h+\delta l)$ are feasible with $t$ a sufficiently
small constant times $\min(p_B,p_{B'})$ since each box
has mass $O(1/M)$. Their average cost is at least $p_M$,
giving \eqref{eq:exchange}.

\subsection{Local variation with errors}

Now allow a mixture of arbitrary deterministic encodings
of two independent uniform colors, one color at each site.
Let $x,y$ denote the letter marginals and $d$ the probability
of failure, including abstention. For a sufficiently large
constant $K_0$ set
\[
                    e(x,y,d)=x^\top A y-p_M+K_0 d/M .
\]
The imperfect components have mass at most $q^2d$. Removing
them in both marginals and using positivity gives
\begin{equation}\label{eq:removebad}
             x^\top A y\ge (1-2q^2 d)p_M,\qquad e(x,y,d)\ge d/M
\end{equation}
by \eqref{eq:pairbounds}. This includes decoders with no
perfect box, when $q^2d\ge1$.

For the next lemma assume the \emph{matrix} $A$ has bounded
degree, all its answer entries are covered by perfect boxes,
and only boundedly many letters are outside isolated
$q$-by-$q$ components, as in Lemma~\ref{lem:rigid}. No such
bounds on the actual marginal probabilities are imposed.
Truncate each coordinate of the aggregated vectors at
$K_1/M$ from above for a sufficiently large fixed $K_1$,
obtaining $x^*,y^*$.

\begin{lem}\label{lem:oscill}
For this mixture
\begin{equation}\label{eq:costclip}
                  |(x^*)^\top\bar A y^*-p_M|\ll e(x,y,d).
\end{equation}
Suppose two choices of the row rule are available in the
same mixture with the same column rule, on the same input
colors. For the new row marginal $x'$ and failure probability
$d'$ we have
\begin{equation}\label{eq:clip}
       \|x^*-(x')^*\|_2^2\ll e(x,y,d)+e(x',y,d').
\end{equation}
The roles of rows and columns may be reversed.
\end{lem}

\begin{proof}
Abbreviate $e=e(x,y,d)$ and write $E=e+e(x',y,d')$.
First allow an additive error $O(M^{-2})$ in the conclusions.
Let $x_g,y_g$ denote the unnormalized marginals after removing
imperfect components, $\mathbf u$ the uniform vector.
By \eqref{eq:basicpair} on the perfect part,
$q\|x_g\|_2^2\le x^\top A y$ and similarly for $y_g$.
Since $\sum_a x_g(a)\ge1-q^2d$, \eqref{eq:pairbounds} gives
\[
       \|x_g-\mathbf u\|_2^2+\|y_g-\mathbf u\|_2^2
                                   \ll e+M^{-2}.
\]
Aggregation costs a bounded factor in this norm. Truncation
does not increase the distances to the corresponding aggregates
of $\mathbf u$. Restoring the imperfect part before truncation
costs $O(d/M)$ in squared norm since the increase after
truncation has mass at most $q^2d$ and maximum coordinate
at most $K_1/M$. This gives \eqref{eq:clip} with the extra
error by comparison to the same uniform reference.

The upper bound in \eqref{eq:costclip} follows by positivity.
Truncating the aggregated perfect parts removes at most
$O(e+M^{-2})$ from their cost. Indeed if an aggregated
coordinate $X$ exceeds $K_1/M$ it is at least twice its
reference value $X_0$. For a neighboring coordinate $Y$
with reference $Y_0$ we have
$XY\ll(X-X_0)^2+(Y-Y_0)^2$ as the class sizes are bounded.
Sum over the bounded degrees. The perfect parts alone had
cost at least $(1-2q^2d)p_M$, giving the required lower
bound with the extra error.

These arguments suffice for \eqref{eq:costclip} when
$e\ge\delta_0/M^2$ and for \eqref{eq:clip} when
$E\ge\delta_0/M^2$, for any fixed $\delta_0>0$. Take
$\delta_0$ sufficiently small. If $e<\delta_0/M^2$, then
$d\le Me$ and the normalized perfect part has cost at most
$(1-q^2d)^{-2}(p_M+e)\le p_M+O(e)$. Lemma~\ref{lem:rigid}
applies. The aggregated perfect parts suffer no truncation
for $K_1$ large enough, which proves \eqref{eq:costclip}.

Finally suppose $E<\delta_0/M^2$. Discard the components
in which either rule fails for at least one input pair,
of total mass at most $q^2(d+d')$. On each remaining
component choose, independently for each row color, the first
or second encoding with probability $1/2$ each. Every choice
still gives a perfect box since the column rule is fixed.
Before normalization the marginal laws of the resulting
box mixture are dominated by $(x+x')/2$ and $y$.
Its normalized cost is at most $p_M+O(E)$ as above.
Apply Lemma~\ref{lem:rigid} and \eqref{eq:exchange}.

Whenever one row color has two possible letters in different
classes, two choices give a pair of boxes as in
\eqref{eq:exchange}. Each occurs in this component with
probability at least $2^{-q}$. There are boundedly many
possible witness pairs since neither box can lie in an isolated
component and the remaining alphabet sizes are bounded.
Group components by a first witness pair. By \eqref{eq:exchange}
their total mass is $O(\sqrt E)$. All other retained components
give identical aggregated row marginals under the two rules.
The discarded ones cost $O(d+d')=O(\sqrt E)$ in sum norm,
since $d+d'\le ME$ and $M\sqrt E\le\sqrt{\delta_0}$.
This proves \eqref{eq:clip} by bounding the Euclidean norm
by the sum norm before truncation.
\end{proof}

\subsection{Using the size laws}

On a piece as in Appendix~\ref{app:boxes} write $x(w+t)$ and
$y(w+s)$ for the conditional letter marginals under common
survival at sizes $t,s$, given $w$, and $d(w,t,s)$ for the
failure probability there. Recall \eqref{eq:kernel} and
\eqref{eq:omit}. Write
\[
 P(w,t,s)=x(w+t)^\top A y(w+s),\qquad
 e(w,t,s)=P(w,t,s)-p_M+K_0d(w,t,s)/M .
\]

For almost all $w,t,s$, \eqref{eq:removebad} applies, and
so does \eqref{eq:costclip} when the matrix has the required
structure. In this case we also have \eqref{eq:clip} almost
everywhere for $w,t,t',s$, comparing $x(w+t)$ with $x(w+t')$
at column marginal $y(w+s)$. To justify this, take finite
partitions of the sizes into intervals. By the mixture
assertion in Appendix~\ref{app:boxes}, specifying the size
cells leaves the same mixing law and independent uniform
colors. The two row cells can be tested in the same component
with identical column rule. Apply the inequalities to the
cell averages, then refine along nested partitions generating
the Borel sets. Conditional expectation convergence and
continuity of all the expressions give the assertions.
Survival densities are strictly positive, so the exceptional
sets are Lebesgue null as well.

Let $f$ be the density of $t-s$ under common survival and
$g$ the mixture of the three other difference densities,
weighted by their pattern probabilities conditional on at
least one hit. These are the difference densities used in
Section~\ref{sec:long}. Both are continuous and strictly
positive on the line, with finite second moments by
\eqref{eq:densities}. Write
\[
      H(v)=\E_w x(w+v)^\top A y(w)
\]
using periodic extension from $[0,C)$. Changing $w$ by $s$
and extending costs $O((t+s)/C)$ in the averaged probability
at fixed $t,s$. Write $W=(1-u)\beta_1\beta_2$. As in the
proof of \eqref{eq:risk}, the loss satisfies
\begin{equation}\label{eq:piecepair}
       R\ge W D_0+c(1-\beta_1\beta_2)\int H g-O_M(1/C).
\end{equation}
For any bounded measurable $\psi\ge0$, under common survival
we have
\begin{equation}\label{eq:pieceerror}
 \begin{split}
  \int\psi(v)(H(v)-p_M)f(v)\dd v
   &\ge \E_0[\psi(t-s)e(w,t,s)]\\
   &\quad-\|\psi\|_\infty\big(K_0D_0/M+O_M(1/C)\big).
 \end{split}
\end{equation}
Here only the letter vectors need periodic extension.

\subsect{Obtaining the degree bound}
Suppose $R\le c(1-\beta_1\beta_2)p_M$. Apply
Lemma~\ref{lem:translate} with $f,g$ and the vectors
\[
               X=M x,\qquad Y=(M/q) A y .
\]
The coordinate mean of $(X(w+t)-Y(w+s))_+$ before extension
is at most $d(w,t,s)$ by \eqref{eq:success}. The mean over
coordinates and the periodic origin of $XY-2X+1$ at shift
$v$ is $MH(v)/q-1$. Thus for $S$ of that lemma, computed
with periodic extension,
\[
     \int H g\ge(q/M)(1+c_1 S-KD_0)-O_M(1/C).
\]
By \eqref{eq:piecepair} and \eqref{eq:pairbounds},
$S=O(1/M)+O_M(1/C)$. The proof of the translation lemma also
gives for every $v$
\[
                H(v)-q/M\ge -K(q/M)(1+|v|)S .
\]
Indeed that proof bounds the negative contribution by
the translated difference of the vectors truncated at four
and the mean excess over four. Consequently
\begin{equation}\label{eq:tailsmall}
   \int_{|v|>L'} (H-p_M)g
     \ge -\frac{K}{M^2}\int_{|v|>L'}(1+|v|)g(v)\dd v-O_M(1/C).
\end{equation}

If the decoder admitted no box mixture of cost at most
$p_M+\eta/M^2$, the proof of \eqref{eq:removebad} would
allow $p_M$ on the left of \eqref{eq:pieceerror} to be
replaced by that larger threshold, dropping the nonnegative
term on the right and increasing $K_0$ if needed. Take
$\psi=\ind_{[-L',L']}g/f$, bounded at each fixed $L'$.
Choose $L'$ large enough that \eqref{eq:tailsmall} costs
at most $\eta/(4M^2)$ apart from the boundary and the
central interval has $g$-mass at least $3/4$. Then
\[
          \int H g\ge p_M+\eta/(2M^2)-O_{L'}(D_0/M)-O_M(1/C).
\]
This contradicts \eqref{eq:piecepair} for sufficiently large
$M$ and $C$ sufficiently large at that $M$. Thus
Lemma~\ref{lem:rigid} supplies the required structure of
the matrix, and Lemma~\ref{lem:oscill} applies.

\subsection{Controlling all translations by second differences}

Let $G_0$ be the average of $e(w,t,s)$ for uniform $w$
and independent $t,s$ uniform on $[0,1]$. Put
\[
      Q(v)=\E_w (x^*(w+v))^\top\bar A y^*(w)-p_M,\qquad
      G_1=G_0+K_M'/C
\]
with the vectors extended periodically. Choose $K_M'>0$
larger than twice the supremum bounds of the integrands
in \eqref{eq:costclip} and \eqref{eq:clip} and their right
hand sides, including the implied constants. This suffices
for the boundary terms when $t,s,t'\in[0,1]$. Integrate
\eqref{eq:costclip} on the unit square and \eqref{eq:clip}
on the unit cube in $t,t',s$. The difference of two independent
uniforms on $[0,1]$ has density $1-|v|$ on $[-1,1]$, so
\[
  \int_{-1/2}^{1/2}
      \left(|Q(v)|+\E_w\|x^*(w+v)-x^*(w)\|_2^2\right)\dd v
          \ll G_1 .
\]
The same squared norm estimate holds for $y^*$. For the squared
norm term we also have the bound $O(G_1)$ at every $|v|\le1/2$.
Insert $x^*(w+z)$ between the vectors and average over
$z\in[-1/2,1/2]\cap[v-1/2,v+1/2]$, of length at least $1/2$.
Use translation invariance and the sum of two squares.

For $|a|,|b|\le1/2$ and any $v$ it follows that
\[
        |Q(v+a+b)-Q(v+a)-Q(v+b)+Q(v)|\ll G_1 .
\]
Indeed the difference inside the modulus is the mean product
via $\bar A$ of $x^*(w+v+a)-x^*(w+v)$ and $y^*(w-b)-y^*(w)$.
Use the operator norm bound and Cauchy--Schwarz. For
$|v|\le1/4$ set $a=b$ and average over $a\in[-1/8,1/8]$.
The terms at $v+a,v+2a$ are bounded on average by the integral
estimate. Hence $|Q(v)|\ll G_1$. For general $v$ subdivide
into $\max(1,\lceil4|v|\rceil)$ equal steps. Summing the
second differences twice from the first two values gives
\[
              H(v)-p_M\ge Q(v)\ge-K(1+v^2)G_1,
\]
using downward truncation in the first inequality.

Return to \eqref{eq:pieceerror} with
$\psi=\ind_{[-L',L']}g/f$ and $L'\ge1$. The positive term
on the right is at least $c_2G_0$ with $c_2>0$ independent
of $L'$, by restricting to $0\le t,s\le1$. Both survival
densities and the density ratio there are bounded below.
Use the last estimate in the tail to get
\[
 \int(H-p_M)g\ge c_2G_0-KG_0\int_{|v|>L'}(1+v^2)g(v)\dd v
                            -O_{L'}(D_0/M)-O_M(1/C).
\]
Choose $L'$ large enough by the second moment, then $M$
large enough to absorb the failure term in \eqref{eq:piecepair}.
The loss is at least $c(1-\beta_1\beta_2)p_M-O_M(1/C)$.
As in Section~\ref{sub:chunks}, let $C$ increase after
the arithmetic limit at each such $M$. This proves the
converse in Proposition~\ref{prop:pair} and completes
Theorem~\ref{thm:allM}.

%% file: references.tex
\par
\subsect{Assistance and verification}
OpenAI Codex (GPT-6) provided substantial assistance with
the mathematical exploration, the development and writing
of the proofs, literature searches, internal review and file
preparation. No part is claimed to have been verified and
understood by a human. The arguments concerning erasure and
prediction have not been formally verified.